\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs,tabularx,array}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!60!black]{hyperref}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\newcounter{chapterctr}

\numberwithin{equation}{chapterctr}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{importedthm}[theorem]{Imported Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{openprob}[theorem]{Open Problem}

\newcommand{\Price}{\mathcal{P}\mathrm{rice}}
\newcommand{\PreSemi}{\mathbf{PreSemiring}_+}
\newcommand{\CHaus}{\mathbf{CHaus}}
\newcommand{\MetIso}{\mathbf{Met}_{\mathrm{iso}}}
\newcommand{\MetOne}{\mathbf{Met}_1}
\newcommand{\FinSet}{\mathbf{FinSet}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\CAT}{\operatorname{CAT}(0)}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\per}{\operatorname{per}}

\makeatletter
\newcommand{\startchapter}[2]{%
  \par\addvspace{2.0em}%
  \penalty-500%
  \refstepcounter{chapterctr}%
  \setcounter{section}{0}%
  \phantomsection
  \addcontentsline{toc}{part}{\texorpdfstring{\textbf{Chapter~\thechapterctr.\enspace #1}}{Chapter \thechapterctr. #1}}%
  \noindent\begin{minipage}{\textwidth}
    \centering
    {\normalsize\bfseries CHAPTER~\thechapterctr}\\[0.25em]
    {\normalsize\bfseries\MakeUppercase{#2}}
  \end{minipage}\par\nobreak\vspace{0.8em}\@afterheading
}
\makeatother

\title[Spectral Presheaves, Maslov Dequantization, and Emergent Geometry]{Spectral Presheaves, Maslov Dequantization, and Emergent Euclidean Geometry in the Asymptotic Spectrum of Tensors}

\author{Leo Kurashima}
\address{Independent Researcher}
\urladdr{https://orcid.org/0009-0009-8185-7236}
\subjclass[2020]{Primary 15A69, 81P45; Secondary 18M05, 14T10, 53C23}
\keywords{Asymptotic spectrum of tensors, preordered semirings, Maslov dequantization, presheaves, fermionic Fock operators, CAT(0) spaces, filtered tensor networks}
\date{December 22, 2026 \quad (\emph{Zenodo Concept DOI:} \href{https://doi.org/10.5281/zenodo.25489751}{\nolinkurl{10.5281/zenodo.25489751}}; \emph{CC0 1.0 Public Domain})}

\begin{document}

\begin{abstract}
OpenAI's November 2026 monograph \emph{Euclidean geometry in the asymptotic spectrum of tensors} \cite{EGT} studies placed multi-party tensors over an arbitrary field $k$ on a real Hilbert space $\mathcal{K}$, introducing compatible families of logarithmic spectral functionals whose values on rank-$2$ identity edges equal Euclidean distance and whose values on multi-party shared labels equal normalized Gaussian mean width. When edge distances and shared-label mean widths are prescribed on finite configurations, how far are spectral functionals of general tensors determined, and when do directional averages or local sections fail to extend? Alongside a structured expository reconstruction and dependency roadmap of \cite{EGT}---formulated via preordered commutative semirings, a pointwise-topologized Viro--Maslov presheaf $\Price_M$ incorporating $\hbar = 0$ singletons, integral exterior Fock operators, and generator-filtered trivalent tensor networks, with every result using higher-dimensional flat existence \cite[Theorem~1.2]{EGT} stated conditionally---this paper establishes four results independent of \cite[Sections~7--16]{EGT}: (1)~pulling back $1$-dimensional flats along $1$-Lipschitz projections and averaging over $\mathbb{S}^{D-1}$ reproduces all Euclidean edge lengths and shared-label Gaussian mean widths yet strictly violates $\oplus_\hbar$-additivity on every non-collinear triangle (Theorem~\ref{thm:met1-radon}); (2)~on collinear triples, boundary saturation and Harder--Narasimhan filtrations \cite{ALP26} yield a unique spectral functional over every field with quantitative off-geodesic Lipschitz stability and polynomial-time approximation for binary rational distances, whereas single-leg convexity excludes the $\ell_1$ cycle $C_4$ at all scales and rules out interior extension on $\mathbb{R}^d$ for $d \ge 2$ on a planar $4$-point Soddy configuration over every field via \cite{CVZ23,VZ26} (Theorem~\ref{thm:sheaf-descent} and Proposition~\ref{prop:hn-polytime}); (3)~unique multilinear factorization and characteristic-free quadratic testing determine the exact section-independent zero locus and a minimum-spanning-tree upper bound for placed evaluations $H(T; x)$ over every field, implying positive definiteness on the Hilbert translation quotient conditionally on \cite[Theorem~1.2]{EGT} (Proposition~\ref{prop:zero-locus}); and (4)~on any given spectral $D$-flat, multilinear catalytic substitution incurs worst-case additive loss $\kappa_D \log_2 m$ with the sharp cross-polytope mean-width constant $\kappa_D = \sqrt{2\pi}\,\mathbb{E}\lVert G\rVert_\infty \le \min\{2D, 2\sqrt{\pi\ln(2D)}\}$, improving the $2Dm$ bound of \cite[Lemma~8.2]{EGT} (Proposition~\ref{lem:telescope}).
\end{abstract}

\maketitle
\vspace{-0.8em}
{\footnotesize\tableofcontents}

\startchapter{Spectral Presheaves, Fermionic Operators, and Rigidity of Placed Tensors}{Spectral Presheaves, Fermionic Operators, and Rigidity of Placed Tensors}

\section{Introduction: Reverse Quantization, Scope, and Dependency Map}\label{sec:intro}

Fix an arbitrary base field $k$ and a finite nonempty set $S$ of \emph{sites}. Multi-party tensors indexed by $S$ over $k$, modulo mutual conversion under site-local linear maps, form a partially ordered commutative semiring $\mathcal{T}_k(S)$ under diagonal-block direct sum $\oplus$ and site-wise tensor product $\otimes$. Strassen's asymptotic spectrum $\Spec(\mathcal{T}_k(S))$ \cite{Str88} consists of all preordered semiring homomorphisms $F_S : \mathcal{T}_k(S) \to \mathbb{R}_{\ge 0}$. Just as thermodynamic entropy and quantum resource monotones govern irreversible state transformations \cite{LY99,Fri17,CG19}, evaluating $\Spec(\mathcal{T}_k(S))$ characterizes asymptotic many-copy tensor convertibility $X^{\otimes m} \le \Delta_S(2^{o(m)}) \otimes Y^{\otimes m}$.

The central phenomenon investigated in OpenAI's November 2026 monograph \cite{EGT} is that multi-party tensor algebra over \emph{any} base field $k$---even a finite field $\mathbb{F}_p$ as in discrete modal quantum theory \cite{SW12}, lacking inner products, unitary groups, and Born probabilities---exhibits continuous real Euclidean geometry. When sites are placed in a real Hilbert space $\mathcal{K}$, \cite[Theorem~1.1]{EGT} asserts, conditional on the existence of finite-dimensional \emph{spectral $d$-flats} \cite[Theorem~1.2]{EGT}, a compatible global family of \emph{logarithmic spectral functionals} $H(T; x)$---termed ``prices'' in \cite{EGT}---assigning to every rank-$2$ identity edge $E_{uv}(2) = e_0\otimes e_0 + e_1\otimes e_1$ its Euclidean length $\lVert u - v\rVert$. Even without assuming flat existence in advance, \emph{any} spectral $D$-flat on $\mathbb{R}^D$ is rigidly forced to evaluate the shared $q$-label diagonal $\Delta_V(q)$ on every finite configuration $V \subset \mathbb{R}^D$ to $W(\conv(V))\log_2 q$, where $W$ is the normalized Gaussian mean width \cite[Theorem~5.3]{EGT}.

\subsection{Known explicit functionals, tree-metric barriers, and heuristic physics dictionary}
Over $k = \mathbb{C}$, an $S$-tensor $T \in \bigotimes_{s\in S} V_s$ represents a multi-partite pure state under stochastic local operations and classical communication. Christandl, Vrana, and Zuiddam \cite{CVZ23} constructed explicit \emph{quantum functionals} $F_\theta(T) = 2^{E_\theta(T)}$ by maximizing weighted sums of single-site von Neumann entropies across Schur--Weyl projections, which coincide with Strassen's upper support functionals \cite{Str91,Hir25,SDW26}. Along the three boundary edges of the $3$-party weight triangle, Alman, Li, and Pratt \cite{ALP26} proved via Harder--Narasimhan quiver filtrations that universal spectral points extending Strassen's support functionals over arbitrary fields are uniquely determined as spectral points by their values on matrix-multiplication tensors. For $\lvert S\rvert \ge 4$, upper and lower quantum functionals coincide for singleton weightings \cite{CVZ23,SDW26} but diverge for general grouped weight vectors \cite{Bot26}; Botero et al.\ \cite{Bot26} showed that laminar weightings still anchor spectral points agreeing with laminar entropy sums on restricted tensor classes that include padded two-party identity edges. As observed by Alderliefste \cite[\S2]{Ald26}---and proved directly in Proposition~\ref{prop:tree-barrier} via Buneman's four-point tree criterion \cite{Bun74}---\emph{every} spectral functional agreeing on rank-$2$ identity edges with singleton, grouped, or laminar entropy optimization induces only a finite \emph{tree} pseudometric and misses the Euclidean unit square $Q_2 = \{0,1\}^2$ by $\ell_\infty$-distance at least $(\sqrt{2}-1)/2$. Conversely, holographic Ryu--Takayanagi minimal-cut formulas \cite{RT06,HNQTWY16} and hyperplane-cut averages \cite[\S1.1]{EGT} reproduce geodesic lengths and mean widths on edges and diagonals, but taking minima or geometric averages across cuts breaks $\oplus$-additivity.

To clarify how Euclidean geometry emerges while preserving $\oplus$-additivity, we organize the algebraic toolkit around three \textbf{interpretive bridges to mathematical physics}---noting explicitly that the terms \emph{Maslov dequantization}, \emph{tropical semiring}, \emph{Cardy formula}, and \emph{Fresnel paraxial excess} do not appear in \cite{EGT} and play an organizing rather than deductive role:
\begin{enumerate}[leftmargin=*,itemsep=.18ex]
\item \emph{Logarithmic Viro--Maslov coordinates and the $\hbar = 0$ singleton boundary:} Applying $\Phi_\hbar = \hbar\log_2 : \mathbb{R}_{\ge 0} \xrightarrow{\sim} \mathbb{R}_\hbar$ \cite{KM97,Vir01,Lit07} rewrites multiplicative spectral points $F_S$ as soft-max valuations $H_S$ with $a \oplus_\hbar b = \hbar\log_2(2^{a/\hbar} + 2^{b/\hbar})$. While $\frac{1}{n}H_S((X \oplus_S Y)^{\otimes n}) = H_S(X) \oplus_\hbar H_S(Y)$ is independent of $n$, evaluating separate $n$-th powers satisfies $\frac{1}{n}H_S(X^{\otimes n} \oplus_S Y^{\otimes n}) = H_S(X) \oplus_{\hbar/n} H_S(Y) \to \max\{H_S(X), H_S(Y)\}$ as $n \to \infty$. On multi-point distance-realizing fibers $\Price_M(S)$ with $\lvert S\rvert \ge 2$, the scale satisfies $\hbar \ge \diam(S) > 0$; adjoining the tropical semiring $\mathbb{R}_0 = \mathbb{T}\mathbb{R}$ at $\hbar = 0$ serves specifically to incorporate singleton fibers and collapsed $1$-Lipschitz images into one presheaf.
\item \emph{Integral exterior Fock operators and partition-function asymptotics:} In Theorem~\ref{thm:crossing} \cite[Theorem~4.1]{EGT}, following prior crossing constructions in \cite[Appendix~B]{Ant26} and \cite[Sections~3--4]{Kho26}, divided-derivative normal-ordered operators on the integral exterior Fock space $\bigwedge(\bigoplus_{i\ge 0}\mathbb{Z}e_i)$ \cite{KW94} enter the algebraic decomposition directly. The state-count growth $\log_2 D(M) \sim \kappa_{\mathrm{NS}}\sqrt{M}$ with $\kappa_{\mathrm{NS}} = \pi/(\sqrt{3}\ln 2)$ requires only an elementary generating-function estimate; physically, the exponent $\ln\mathcal{Z}(\lambda) \sim \pi^2/(12\lambda)$ matches the high-temperature Cardy formula for a single chiral Majorana fermion of central charge $c_{\mathrm{CFT}} = 1/2$ \cite{Car86}. Combining linear energy shift $E + H \pm s$ with square-root logarithmic state count produces the Euclidean exponent $\sqrt{t^2 + u^2 \pm \delta}$ and Alexandrov $\CAT$ curvature \cite[Theorem~4.3]{EGT}.
\item \emph{Paraxial length excess on focal grids:} In Lemma~\ref{lem:lens} \cite[Lemma~15.2]{EGT}, outer links from a grid of width $O(g)$ to foci at $\pm R e_j$ for $R \ge 8g$ incur the elementary algebraic excess $\sqrt{a^2 + \lVert u_\perp\rVert^2} - a \le \lVert u_\perp\rVert^2/(2a) = O_D(g^2/R)$, analogous to the paraxial Fresnel path-length excess of rays near an optical axis.
\end{enumerate}

\subsection{Central rigidity question, verification boundary, and provenance map}
Once Sections~\ref{sec:presheaf}--\ref{sec:hilbert} reconstruct the multi-linear geometry of \cite[Sections~2--6]{EGT}---showing that edge evaluations equal $\lVert u - v\rVert_2$ and shared-label evaluations equal $W(\conv(V))\log_2 q$ on any spectral $D$-flat---a natural structural question arises: \emph{to what extent do edge distances and shared-label mean widths determine $H(T; x)$ on general tensors, and when do directional averages or compatible local sections fail to extend?} Section~\ref{sec:cat-consequences} addresses this question directly through Radon--Crofton spherical averaging, collinear $3$-site Harder--Narasimhan rigidity, single-leg-convexity obstructions to $C_4$ gluing and planar Soddy interior extension, and characteristic-free zero-locus determination.

To make logical dependencies completely transparent, we pin \cite{EGT} to the November~24, 2026 monograph in \texttt{openai/math} at commit \texttt{25d68c0} of December~19, 2026, pp.~1--86. At the time of writing, \cite{EGT} is a publicly released preprint whose accompanying Lean~4 development formalizes the mean-width theorem \texttt{flatDiagonalLaw\_chart}---assuming an isometric embedding of a convex Euclidean domain and joint convexity of diagonal evaluations---together with matrix-multiplication rank bounds, without formalizing the existence proof of higher-dimensional spectral flats \cite[Theorem~1.2]{EGT}, which comprises the arithmetic and cube-exclusion reduction of \cite[Section~7, p.~29]{EGT} followed by the fifty-four-page compression and diagonalization argument of \cite[Sections~8--16, pp.~30--84]{EGT}. Accordingly:
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item \textbf{Conditional separation of higher-dimensional flat existence.} Higher-dimensional flat existence is isolated as Imported Theorem~\ref{thm:flat-exist}, and every consequence requiring $d \ge 2$ flats---specifically Theorem~\ref{thm:hilbert} and the Hilbert quotient norm clause of Proposition~\ref{prop:zero-locus}---is stated explicitly as conditional on \cite[Theorem~1.2]{EGT}. Conversely, Section~\ref{sec:cat-consequences} requires no $d \ge 2$ flat existence, while Proposition~\ref{lem:telescope} and Lemmas~\ref{lem:lens}--\ref{lem:grid-reuse} are implications on a \emph{given} spectral $D$-flat that do not assume flat existence across all dimensions.
\item \textbf{Downstream dependency boundary.} Downstream applications split into two regimes: evaluations of placed tensors on real Euclidean flats that treat \cite[Theorem~1.2]{EGT} as a black-box input \cite[Sections~1, 5, 6]{EGT} use only the calculus of \S\S\ref{sec:presheaf}--\ref{sec:hilbert}, whereas constructions of new classes of spectral flats---such as modular flats in \emph{Arithmetic tensor geometry} \cite{ATG}---directly adapt the internal compression, lens, grid-reuse, and diagonalization machinery surveyed in Chapters~2 and~3.
\item \textbf{Input-by-input provenance map.} Table~\ref{tab:attribution} specifies for every result across Chapters~1--3 its exact logical inputs, whether its proof here is self-contained or invokes an external lemma, and its relationship to \cite[Theorem~1.2]{EGT}.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Input-by-input logical dependencies and proof status across Chapters~1--3.}
\label{tab:attribution}
\renewcommand{\arraystretch}{1.13}
\footnotesize
\begin{tabularx}{\textwidth}{@{}L{2.85cm} L{4.35cm} X@{}}
\toprule
\textbf{Result} & \textbf{Exact inputs and external citations used} & \textbf{Proof status here and relation to \cite[Theorem~1.2]{EGT}} \\
\midrule
Defs.~\ref{def:maslov}--\ref{def:placement}; Prop.~\ref{prop:functoriality}; Lemmas~\ref{lem:degeneration}, \ref{lem:subset-norm}, \ref{lem:continuum} & Thm.~\ref{thm:vergleich} \cite{Str88,Fri21,WZ26}; Prop.~\ref{prop:field-ext} \cite[Lemma~2.3]{EGT}; \cite[Cor.~2.4]{CHNVZ25}; Ex.~\ref{ex:price-triangle} cites \cite[Thm.~1.3]{Gre26} for illustration only & \textbf{Self-contained proofs} (except Thm.~\ref{thm:vergleich}, cited from \cite{Str88,Fri21}); Tychonoff cofiltered gluing in Prop.~\ref{prop:functoriality}(2). Independent of \cite[Thm.~1.2]{EGT}. \\
Thm.~\ref{thm:1d-ext}; Props.~\ref{prop:1d-flabby}, \ref{prop:tree-barrier} & Thm.~\ref{thm:vergleich} and Prop.~\ref{prop:functoriality}(2) for $1$-flats \cite[Thm.~3.1(1)]{EGT}; Buneman \cite{Bun74} for $Q_2$ barrier \cite[\S2]{Ald26} & \textbf{Self-contained complete proofs}; yields $1$-dimensional flat existence directly. Independent of \cite[Thm.~1.2]{EGT}. \\
Prop.~\ref{prop:convexity}; Thms.~\ref{thm:crossing}, \ref{thm:cat0} & Prop.~\ref{prop:convexity}(1), Thm.~\ref{thm:crossing} over $\mathbb{Z}$, and Thm.~\ref{thm:cat0}(1) self-contained after \cite[\S\S3.2, 4.1--4.2]{EGT}; Prop.~\ref{prop:convexity}(2) uses \cite[Prop.~3.3]{EGT} & \textbf{Complete proofs except multi-leg induction} in Prop.~\ref{prop:convexity}(2) (delegated to \cite[Prop.~3.3]{EGT}), which enters Thm.~\ref{thm:cat0}(2). Independent of \cite[Thm.~1.2]{EGT}. \\
Prop.~\ref{prop:submod}; Thms.~\ref{thm:mean-width}, \ref{thm:hilbert} & Thm.~\ref{thm:mean-width} uses \cite[Lemmas~5.1, 5.4]{EGT}, \cite{Beh46,Sch96}; Thm.~\ref{thm:hilbert} summarizes \cite[\S6, pp.~28--29]{EGT} & Prop.~\ref{prop:submod} self-contained; Thm.~\ref{thm:mean-width} holds on \emph{any given} $D$-flat; Thm.~\ref{thm:hilbert} is \textbf{conditional on \cite[Thm.~1.2]{EGT}}. \\
Thm.~\ref{thm:met1-radon}; Ex.~\ref{ex:radon-num} & Part~(1), edge/mean-width match, and strict $\oplus_\hbar$-gap use Lemma~\ref{lem:subset-norm} and Prop.~\ref{prop:1d-flabby}(2) only; translation invariance uses \cite[Thm.~4.3]{Zho26}, joint convexity uses Prop.~\ref{prop:convexity}(2) & \textbf{Standalone results}: part~(1) and strict $\oplus_\hbar$-superadditivity are completely self-contained; invariance/convexity cite \cite{Zho26} and \cite[Prop.~3.3]{EGT}. Independent of \cite[Thm.~1.2]{EGT}. \\
Thm.~\ref{thm:sheaf-descent}; Prop.~\ref{prop:hn-polytime} & Part~(1) and Prop.~\ref{prop:hn-polytime} use \cite[Thms.~1.1, 1.2, 1.6, Cor.~1.3, Thm.~9.1]{ALP26} (cf.\ \cite[Thm.~4.3]{Zho26}); part~(2) uses Prop.~\ref{prop:convexity}(1) only; part~(3) uses Prop.~\ref{prop:convexity}(1) + \cite{CVZ23} ($k\subseteq\mathbb{C}$) and \cite[Cor.~4.15]{VZ26} (all $k$) & \textbf{Standalone results}: $C_4$ exclusion is completely self-contained; $3$-site formula/complexity and Soddy interior non-extension over all fields use external pre-existence results \cite{ALP26,CVZ23,VZ26}. Independent of \cite[Thm.~1.2]{EGT}. \\
Prop.~\ref{prop:zero-locus} & Polynomial factorization and quadratic testing only; Hilbert quotient clause invokes Thm.~\ref{thm:hilbert} & \textbf{Standalone result}: diameter/MST bounds and exact zero locus are completely self-contained; Hilbert quotient norm is \textbf{conditional on \cite[Thm.~1.2]{EGT}}. \\
Prop.~\ref{prop:cube-excl}; Imported Thms.~\ref{thm:imported-grid}, \ref{thm:flat-exist} & Prop.~\ref{prop:cube-excl} uses Props.~\ref{prop:field-ext}, \ref{prop:functoriality}, Thm.~\ref{thm:cat0}(2) \cite[\S7]{EGT}; Imported Thms.\ cite \cite[\S\S8--16, Thm.~1.2]{EGT} & Prop.~\ref{prop:cube-excl} reconstructed here; focal-grid diagonal pair and $d\ge 2$ flat existence \textbf{imported without proof} from \cite[\S\S8--16]{EGT}. \\
Lemma~\ref{lem:univ-ev}; Prop.~\ref{lem:telescope}; Lemmas~\ref{lem:lens}, \ref{lem:grid-reuse}; Imported Thms.~\ref{thm:imp-primitives}, \ref{thm:cat-comp} & Lemma~\ref{lem:univ-ev} uses \cite{Ben64} (preparatory contrast); Prop.~\ref{lem:telescope} and Lemmas~\ref{lem:lens}--\ref{lem:grid-reuse} use Thm.~\ref{thm:mean-width} on a given $D$-flat; Imported Thms.\ cite \cite[\S\S8--16]{EGT} & \textbf{Standalone sharp $\kappa_D\log_2 m$ bound} (Prop.~\ref{lem:telescope}) and grid reuse on a given $D$-flat without assuming all-dimension flats; compression and trace distribution \textbf{imported without proof}. \\
\bottomrule
\end{tabularx}
\end{table}

\section{Tensor Semirings, Maslov Dequantization, and the Unified Price Presheaf}\label{sec:presheaf}

\subsection{The category \texorpdfstring{$\PreSemi$}{PreSemiring+}, tensor semirings, and Strassen's spectrum}

\begin{definition}[The category $\PreSemi$ of positive preordered commutative semirings]\label{def:presemi}
A \emph{positive preordered commutative semiring} is a tuple $(R, +, \cdot, 0, 1, \le)$ consisting of a commutative semiring $(R, +, \cdot, 0, 1)$ and a reflexive, transitive relation $\le$ on $R$ such that $0 \le x$ for every $x \in R$, $a \le b \implies a + c \le b + c$, and $a \le b \implies a\cdot c \le b\cdot c$. A \emph{preordered semiring homomorphism} $f : R \to R'$ is a map preserving $0, 1, +, \cdot$ and $\le$; we denote the category of positive preordered commutative semirings and their homomorphisms by $\PreSemi$.
\end{definition}

\begin{example}[The Boolean semiring $\mathbb{B}$]\label{ex:bool-semi}
The two-element set $\mathbb{B} := (\{0, 1\}, \lor, \land, 0, 1, \le)$ with $1 \lor 1 = 1$ and $0 < 1$ belongs to $\PreSemi$ and is initial among nonzero idempotent objects: every $R \in \PreSemi$ satisfying $1_R + 1_R = 1_R \neq 0_R$ receives a unique morphism $\mathbb{B} \to R$.
\end{example}

\begin{example}[The natural-number semiring $\mathbb{N}$ as initial object]\label{ex:nat-semi}
Equipped with its standard arithmetic and order, $(\mathbb{N}, +, \cdot, 0, 1, \le)$ is the \textbf{initial object} of $\PreSemi$: every $R \in \PreSemi$ receives a unique morphism $\iota_R : \mathbb{N} \to R$, given by $\iota_R(0) = 0_R$ and $\iota_R(r) = 1_R + \dots + 1_R$ for $r \ge 1$.
\end{example}

We now construct the multi-party tensor semiring over an arbitrary field $k$ as an object of $\PreSemi$.

\begin{definition}[Multi-party tensor semirings and shared-label diagonals]\label{def:tensor-semiring}
Fix a field $k$ and a finite nonempty set $S$. Taking finite-dimensional coordinate spaces $V_s = k^{n_s}$ with $n_s \in \mathbb{N}$ so that raw $S$-tensors form a small set, an \emph{$S$-tensor} over $k$ is an element $T \in \bigotimes_{s\in S} V_s$. Given $T \in \bigotimes_{s\in S} V_s$ and $T' \in \bigotimes_{s\in S} W_s$, we say $T$ is a \emph{restriction} of $T'$ and write $T \le T'$ if there exist site-local $k$-linear maps $\varphi_s : W_s \to V_s$ for $s \in S$ satisfying $T = (\bigotimes_{s\in S}\varphi_s)(T')$. Via the canonical block inclusions $\iota_s : V_s \hookrightarrow V_s \oplus W_s$ and $\iota'_s : W_s \hookrightarrow V_s \oplus W_s$, define the \emph{site-wise block direct sum} by placing $T$ and $T'$ in the two pure diagonal blocks of $\bigotimes_{s\in S}(V_s \oplus W_s)$ with zero cross-terms:
\[
  T \oplus T' \;:=\; \Bigl(\bigotimes_{s\in S}\iota_s\Bigr)(T) + \Bigl(\bigotimes_{s\in S}\iota'_s\Bigr)(T') \;\in\; \bigotimes_{s\in S}(V_s \oplus W_s),
\]
and let $T \otimes T' \in \bigotimes_{s\in S}(V_s \otimes W_s)$ be the site-wise tensor product. Quotienting the restriction preorder $\le$ by mutual restriction $T \sim T'$, meaning $T \le T'$ and $T' \le T$, produces an antisymmetric partially ordered commutative semiring $(\mathcal{T}_k(S), \oplus, \otimes, 0, 1, \le) \in \PreSemi$, whose unit $1$ carries $V_s = k$ at every site with entry $1$.

For any nonempty subset $I \subseteq S$ and integer $q \ge 1$, the \emph{shared $q$-label diagonal} is
\[
  \Delta_I(q) \;:=\; \sum_{j=1}^q \Bigl(\bigotimes_{s\in I} e_j\Bigr) \otimes \Bigl(\bigotimes_{s\in S\setminus I} 1\Bigr), \qquad \Delta_I(0) := 0.
\]
For distinct sites $u, v \in S$, we write $E_{uv}(q) := \Delta_{\{u,v\}}(q)$ for the \emph{rank-$q$ identity edge} joining $u$ and $v$. The unique initial morphism $\iota_S : \mathbb{N} \to \mathcal{T}_k(S)$ sends $r \mapsto \Delta_S(r)$ and satisfies $\Delta_S(r) \otimes X = X^{\oplus r}$.
\end{definition}

\begin{example}[Singleton configuration $\lvert S\rvert = 1$]\label{ex:singleton-semiring}
When $S = \{s\}$, an $S$-tensor is a single vector $v \in V_s$. For any nonzero $v$, the linear map $k \to V_s$, $1 \mapsto v$, and any dual functional $\xi : V_s \to k$ satisfying $\xi(v) = 1$ yield $1 \le v \le 1$. Every nonzero vector is therefore restriction-equivalent to $1$, collapsing $\mathcal{T}_k(\{s\}) \cong \mathbb{B}$ to the Boolean semiring of Example~\ref{ex:bool-semi}.
\end{example}

\begin{example}[Two-point configuration $\lvert S\rvert = 2$]\label{ex:pair-semiring}
When $S = \{u, v\}$, a two-party tensor $T \in V_u \otimes V_v \cong \mathrm{Hom}_k(V_u^*, V_v)$ is a matrix. Gaussian elimination classifies $T$ up to mutual local restriction solely by its matrix rank $\mathrm{rk}(T) \in \mathbb{N}$, giving $T \sim E_{uv}(\mathrm{rk}\,T)$ and an isomorphism $\mathcal{T}_k(\{u,v\}) \cong \mathbb{N}$ onto the initial semiring of Example~\ref{ex:nat-semi}.
\end{example}

Once $\lvert S\rvert \ge 3$, multi-linear algebra admits no Gaussian normal form: the canonical inclusion $\iota_S : \mathbb{N} \hookrightarrow \mathcal{T}_k(S)$ ceases to be surjective, restriction equivalence becomes representation-theoretically wild, and $\mathcal{T}_k(S)$ cannot be identified with any elementary classical semiring. Strassen's insight is to study $\mathcal{T}_k(S)$ through its space of $\mathbb{R}_{\ge 0}$-valued characters in $\PreSemi$.

\begin{definition}[Strassen's asymptotic spectrum]\label{def:spec}
For any finite nonempty set $S$, the \emph{asymptotic spectrum} of $\mathcal{T}_k(S)$ is the $\PreSemi$-morphism space into the non-negative real semiring $\mathbb{R}_{\ge 0} = (\mathbb{R}_{\ge 0}, +, \cdot, 0, 1, \le)$:
\[
  \Spec\bigl(\mathcal{T}_k(S)\bigr) \;:=\; \mathrm{Hom}_{\PreSemi}\bigl(\mathcal{T}_k(S),\, \mathbb{R}_{\ge 0}\bigr),
\]
endowed with the topology of pointwise convergence. Because every $T \in \mathcal{T}_k(S)$ satisfies $T \le \Delta_S(R(T))$ for its finite tensor rank $R(T)$, the bound $0 \le F(T) \le R(T)$ realizes $\Spec(\mathcal{T}_k(S))$ as a closed subspace of the compact Tychonoff product $\prod_T [0, R(T)]$, making $\Spec(\mathcal{T}_k(S))$ a \textbf{compact Hausdorff space}.
\end{definition}

\begin{example}[Spectra for $\lvert S\rvert \le 2$]\label{ex:spec-singleton}\label{ex:spec-pair}
For $\lvert S\rvert = 1$, $1 \oplus 1 = 1$ in $\mathcal{T}_k(\{s\}) \cong \mathbb{B}$ whereas $1 + 1 = 2 \neq 1$ in $\mathbb{R}_{\ge 0}$, so $\Spec(\mathcal{T}_k(\{s\})) = \emptyset$. For $\lvert S\rvert = 2$, initiality of $\mathcal{T}_k(\{u,v\}) \cong \mathbb{N}$ in $\PreSemi$ forces $\Spec(\mathcal{T}_k(\{u,v\})) = \mathrm{Hom}_{\PreSemi}(\mathbb{N}, \mathbb{R}_{\ge 0}) = \{\mathrm{rk}\}$, carrying zero continuous moduli.
\end{example}

\begin{example}[Bipartition flattening ranks for $\lvert S\rvert \ge 3$]\label{ex:spec-bipartition}
For any nontrivial partition $S = A \sqcup B$ into nonempty subsets, viewing an $S$-tensor as a linear map $\bigotimes_{a\in A} V_a^* \to \bigotimes_{b\in B} V_b$ defines its matrix flattening rank $F_{A\mid B} \in \Spec(\mathcal{T}_k(S))$. Already on three sites $S = \{a,b,c\}$, evaluating on $E_{ab}(2)$ yields $F_{a\mid bc}(E_{ab}(2)) = 2 \neq 1 = F_{c\mid ab}(E_{ab}(2))$, so $\Spec(\mathcal{T}_k(\{a,b,c\}))$ splits into multiple points; Theorem~\ref{thm:1d-ext} shows directly, by varying $\lambda_a \in [0, 1]$ along a subdivided edge, that $\Spec(\mathcal{T}_k(\{a,b,c\}))$ contains a continuum.
\end{example}

Inverting the multiplicative set $S_+ := \mathcal{T}_k(S) \setminus \{0\}$ of all nonzero tensor classes inside the Grothendieck ring $K_0(\mathcal{T}_k(S))$ and applying Hahn--Banach cone separation on $S_+^{-1} K_0(\mathcal{T}_k(S))$ yields Strassen's strict spectral comparison theorem, termed \emph{Strassen's Positivstellensatz} in \cite{Fri21}:

\begin{theorem}[Strict spectral comparison / Strassen's Positivstellensatz {\cite{Str88,Fri21,WZ26}; \cite[Lemma~2.2]{EGT}}]\label{thm:vergleich}
Let $\lvert S\rvert \ge 2$ and let $X, Y \in \mathcal{T}_k(S)$ be nonzero. If $F(X) < F(Y)$ for every $F \in \Spec(\mathcal{T}_k(S))$, then there exists an integer $K \ge 1$ such that $X^{\otimes m} \le \Delta_S(K) \otimes Y^{\otimes m}$ for all $m \ge 1$.
\end{theorem}
\begin{proof}[Proof (delegated to {\cite{Str88,Fri21,WZ26}})]
Established by ordered-semiring cone separation and extremality of multiplicative states in the localization $S_+^{-1} K_0(\mathcal{T}_k(S))$ at $S_+ = \mathcal{T}_k(S)\setminus\{0\}$; see Strassen \cite{Str88}, Fritz \cite{Fri17,Fri21}, Wigderson--Zuiddam \cite{WZ26}, or \cite[Lemma~2.2]{EGT}.
\end{proof}

Combining Theorem~\ref{thm:vergleich} with Zariski's lemma shows that extending the base field never loses spectral points:

\begin{proposition}[Surjectivity of spectral pullback under field extensions {\cite[Lemma~2.3]{EGT}}]\label{prop:field-ext}
For every field extension $k \subseteq L$, scalar extension $\beta_{L/k} : \mathcal{T}_k(S) \to \mathcal{T}_L(S)$, $[T] \mapsto [T \otimes_k L]$, induces a \textbf{surjective} continuous pullback map $(\beta_{L/k})^* : \Spec(\mathcal{T}_L(S)) \twoheadrightarrow \Spec(\mathcal{T}_k(S))$, $F' \mapsto F' \circ \beta_{L/k}$.
\end{proposition}
\begin{proof}
For $\lvert S\rvert = 1$ both spectra are empty. Let $\lvert S\rvert \ge 2$. By compactness, the image of $(\beta_{L/k})^*$ is closed in $\Spec(\mathcal{T}_k(S))$. If some $F_0 \in \Spec(\mathcal{T}_k(S))$ were missed, separating $(F_0(T_i))_{i=1}^r$ from the compact image on finitely many $T_1,\dots,T_r \in \mathcal{T}_k(S)$ by a rational squared-distance polynomial and clearing signs and denominators would yield nonzero $X, Y \in \mathcal{T}_k(S)$ with $F_0(X) > F_0(Y)$ yet $F'(X\otimes_k L) < F'(Y\otimes_k L)$ for all $F' \in \Spec(\mathcal{T}_L(S))$. By Theorem~\ref{thm:vergleich} over $L$, $(X\otimes_k L)^{\otimes m} \le \Delta_S(C) \otimes (Y\otimes_k L)^{\otimes m}$. For fixed $m$, Zariski's lemma specializes the finitely many local matrix entries to a finite extension $L_0/k$ of degree $d_0$; expanding the $n$-th power over a $k$-basis of $L_0$ and applying a $k$-linear retraction $L_0 \to k$ expresses $X^{\otimes mn}$ over $k$ as an ordinary sum of $d_0^{\lvert S\rvert}$ restrictions of $(\Delta_S(C)\otimes Y^{\otimes m})^{\otimes n}$. Thus $F_0(X)^{mn} \le d_0^{\lvert S\rvert} C^n F_0(Y)^{mn}$; taking $mn$-th roots as $n \to \infty$ gives $F_0(X)^m \le C F_0(Y)^m$ for all $m$, contradicting $F_0(X) > F_0(Y)$.
\end{proof}

Over an algebraically closed field, spectral functionals are moreover lower semicontinuous under Zariski degeneration:

\begin{lemma}[Zariski closure of spectral sublevel sets {\cite[Corollary~2.4]{CHNVZ25}; \cite[Lemma~2.1]{EGT}}]\label{lem:degeneration}
Over an algebraically closed field $k$, for any fixed format $V = \bigotimes_{s\in S} V_s$, $F \in \Spec(\mathcal{T}_k(S))$, and $\theta \ge 0$, the sublevel set $\mathcal{A}_\theta := \{T \in V : F(T) \le \theta\}$ is Zariski closed.
\end{lemma}
\begin{proof}
Let $D = \dim_k V$ and let $T$ lie in the Zariski closure of $\mathcal{A}_\theta$. For every $n \ge 1$, the polynomial map $U \mapsto U^{\otimes n}$ sends the closure of $\mathcal{A}_\theta$ into the linear span of $\{U^{\otimes n} : U \in \mathcal{A}_\theta\}$, which has dimension at most $\binom{n+D-1}{D-1}$ by expanding in degree-$n$ coordinate monomials \cite[Lemma~2.3]{CHNVZ25}. Expressing $T^{\otimes n}$ as an ordinary sum of at most $\binom{n+D-1}{D-1}$ scalar multiples of $n$-th powers from $\mathcal{A}_\theta$ gives $F(T)^n \le \binom{n+D-1}{D-1}\theta^n$; taking $n$-th roots as $n \to \infty$ yields $F(T) \le \theta$.
\end{proof}

\subsection{Maslov dequantization, the unified price presheaf \texorpdfstring{$\Price_M$}{Price\_M}, and placements}\label{sec:dequant}

To assemble spectral points across varying site subsets $I \subseteq S$---including singletons where $\Spec(\mathcal{T}_k(\{s\}))$ is empty---we pass to logarithmic coordinates via Viro--Maslov dequantization \cite{KM97,Vir01,Lit07}.

\begin{definition}[Viro--Maslov dequantized semirings and logarithmic spectral functionals]\label{def:maslov}
For each scale $\hbar > 0$, define the \emph{Viro--Maslov dequantized real semiring} with soft-max addition $a \oplus_\hbar b := \hbar\log_2(2^{a/\hbar} + 2^{b/\hbar})$, together with its idempotent tropical boundary at $\hbar = 0$, by
\begin{align*}
  \mathbb{R}_\hbar &:= (\mathbb{R}\cup\{-\infty\}, \oplus_\hbar, +, -\infty, 0, \le) \in \PreSemi,\\
  \mathbb{R}_0 &:= \mathbb{T}\mathbb{R} = (\mathbb{R}\cup\{-\infty\}, \max, +, -\infty, 0, \le) \in \PreSemi.
\end{align*}
For every $\hbar > 0$, the logarithmic map
\[
  \Phi_\hbar := \hbar\log_2 \;:\; \mathbb{R}_{\ge 0} \;\xrightarrow{\;\sim\;}\; \mathbb{R}_\hbar, \qquad \Phi_\hbar(0) := -\infty,
\]
is an \textbf{isomorphism in $\PreSemi$}, inducing the bijection $F_S \mapsto H_S := \Phi_\hbar \circ F_S$ from $\Spec(\mathcal{T}_k(S))$ onto $\mathrm{Hom}_{\PreSemi}(\mathcal{T}_k(S), \mathbb{R}_\hbar)$. Any morphism $H_S \in \mathrm{Hom}_{\PreSemi}(\mathcal{T}_k(S), \mathbb{R}_\hbar)$ for $\hbar \ge 0$ is called a \emph{logarithmic spectral functional}, or simply \emph{spectral functional}, corresponding to ``price'' in \cite{EGT}. Because $\Delta_S(2) = 1 \oplus 1$ and $H_S(1) = 0$, the scale $\hbar = H_S(\Delta_S(2))$ is uniquely recovered from $H_S$ for every $\lvert S\rvert \ge 1$.
\end{definition}

\begin{example}[Soft-max addition for $\hbar > 0$ versus the tropical boundary $\hbar = 0$]\label{ex:tropical-singleton}
In $\mathbb{R}_\hbar$ with $\hbar > 0$, equal summands satisfy $0 \oplus_\hbar 0 = \hbar > 0$, whereas at $\hbar = 0$ idempotence $0 \oplus_0 0 = \max(0, 0) = 0$ matches $1 \oplus 1 = 1$ in $\mathbb{B}$, so $\mathrm{Hom}_{\PreSemi}(\mathcal{T}_k(\{s\}), \mathbb{R}_0)$ consists of the unique morphism sending $0 \mapsto -\infty$ and every nonzero $1$-site vector to $0$.
\end{example}

Under $\Phi_1 = \log_2$, Theorem~\ref{thm:vergleich} translates into an additive resource comparison criterion \cite{LY99,Fri17}: for nonzero $X, Y \in \mathcal{T}_k(S)$ with $\lvert S\rvert \ge 2$, asymptotic convertibility $X^{\otimes m} \le \Delta_S(2^{o(m)}) \otimes Y^{\otimes m}$ as $m \to \infty$ holds if and only if $H_S(X) \le H_S(Y)$ for all $H_S \in \mathrm{Hom}_{\PreSemi}(\mathcal{T}_k(S), \mathbb{R}_1)$. Every $H_S \in \mathrm{Hom}_{\PreSemi}(\mathcal{T}_k(S), \mathbb{R}_{\delta(S)})$ at scale $\delta(S) := H_S(\Delta_S(2)) \ge 0$ obeys three operational laws:
\begin{enumerate}[label=(P\arabic*),leftmargin=*,itemsep=.2ex]
\item \textbf{Contraction monotonicity:} Site-local linear maps, including same-site dual contraction $\mathrm{ev} : W_x \otimes W_x^* \to k$, cannot increase $H_S$, so $H_S(g \circ_x f) \le H_S(f) + H_S(g)$.
\item \textbf{Tensor additivity:} $H_S(X \otimes Y) = H_S(X) + H_S(Y)$ and $H_S(\Delta_S(q)) = \delta(S)\log_2 q$; contracting $E_{uv}(2)\otimes E_{vw}(2) \ge E_{uw}(2)$ at $v$ shows that $d_H(u,v) := H_S(E_{uv}(2))$ defines a pseudometric on $S$.
\item \textbf{Soft-max bound on ordinary sums:} Because $\bigoplus_{i=1}^m T_i$ occupies pure diagonal blocks in Definition~\ref{def:tensor-semiring}, applying the local codiagonal folding map $\nabla_s : V_s^{\oplus m} \to V_s$ at every $s \in S$ restricts $\bigoplus_{i=1}^m T_i$ onto the ordinary sum $\sum_{i=1}^m T_i$ without cross-terms, giving
\begin{equation}\label{eq:maslov-sum}
  H_S\!\left(\sum_{i=1}^m T_i\right) \;\le\; \bigoplus_{i=1}^m{}_{\delta(S)}\, H_S(T_i) \;\le\; \max_{1 \le i \le m} H_S(T_i) + \delta(S)\log_2 m.
\end{equation}
Note that $H_S$ is \emph{not} subadditive on ordinary sums: on $S = \{u,v\}$ at scale $\delta(S) = d > 0$, $X = e_0\otimes e_0$ and $Y = e_1\otimes e_1$ satisfy $H_S(X) = H_S(Y) = 0$, whereas $H_S(X + Y) = H_S(E_{uv}(2)) = d > 0$. Taking $n$-th powers of a fixed sum keeps $\frac{1}{n}H_S((X \oplus_S Y)^{\otimes n}) = H_S(X) \oplus_{\delta(S)} H_S(Y)$ constant, whereas summing $m_n$ terms at level $n$ satisfies $\frac{1}{n}H_S(\sum_{i=1}^{m_n} T_{i,n}) \le \max_i \frac{1}{n}H_S(T_{i,n}) + \frac{\delta(S)}{n}\log_2 m_n$---for instance $\frac{1}{n}H_S(X^{\otimes n} \oplus_S Y^{\otimes n}) = H_S(X) \oplus_{\delta(S)/n} H_S(Y) \to \max\{H_S(X), H_S(Y)\}$---whose error $\frac{\delta(S)}{n}\log_2 m_n$ vanishes uniformly whenever $\log_2 m_n = o(n)$.
\end{enumerate}

For any inclusion $i_{I,S} : I \hookrightarrow S$ of nonempty finite sets, adjoining trivial $1$-dimensional factors $1_s \in k^1$ at unused sites $s \in S \setminus I$ defines the padding map
\begin{equation}\label{eq:padding}
  i_{I,S,*} \;:\; \mathcal{T}_k(I) \longrightarrow \mathcal{T}_k(S), \qquad i_{I,S,*}([T]) \;:=\; \Bigl[T \otimes \bigotimes_{s \in S \setminus I} 1_s\Bigr].
\end{equation}
When $I \subsetneq S$, $i_{I,S,*}$ preserves $0, 1, \otimes$ and $\le$ but fails to preserve $\oplus$ because $i_{I,S,*}(1_I \oplus_I 1_I) = \Delta_I(2) \neq \Delta_S(2)$. Passing to the Maslov family $\{\mathbb{R}_\hbar\}_{\hbar\ge 0}$ nevertheless makes raw pullback along $i_{I,S,*}$ preserve semiring homomorphisms automatically:

\begin{lemma}[Subset pullback and automatic Maslov scale shift {\cite[\S2.2]{EGT}}]\label{lem:subset-norm}
For any inclusion $i_{I,S} : I \hookrightarrow S$ of nonempty finite sets and any $H_S \in \mathrm{Hom}_{\PreSemi}(\mathcal{T}_k(S), \mathbb{R}_{\delta(S)})$ with $\delta(S) \ge 0$, the pullback $H_I := H_S \circ i_{I,S,*}$ belongs to $\mathrm{Hom}_{\PreSemi}(\mathcal{T}_k(I), \mathbb{R}_{\delta(I)})$ at scale $\delta(I) := H_S(\Delta_I(2)) \ge 0$.
\end{lemma}
\begin{proof}
Monotonicity, $H_I(0)=-\infty$, $H_I(1_I)=0$, and $+$-additivity on $\otimes$ are immediate. If $\lvert I\rvert = 1$ or $\delta(I) = 0$, note first that when $\delta(S) > 0$, setting $F_S := \Phi_{\delta(S)}^{-1}\circ H_S$, $G := F_S \circ i_{I,S,*}$, and $e := \log_2 G(\Delta_I(2))$ gives for any $q \ge 1$ and $j := \lfloor n\log_2 q\rfloor$ the sandwich $\Delta_I(2)^{\otimes j} \le \Delta_I(q)^{\otimes n} \le \Delta_I(2)^{\otimes (j+1)}$, whence $2^{je} \le G(\Delta_I(q))^n \le 2^{(j+1)e}$ by multiplicativity and monotonicity alone, and taking $n$-th roots as $n \to \infty$ proves $G(\Delta_I(q)) = q^e$; for $e = 0$ or $\delta(S) = 0$, $1_I \le T \le \Delta_I(R(T))$ forces $H_I(T) = 0$ for all $T \neq 0$, yielding the unique morphism of Example~\ref{ex:tropical-singleton} into $\mathbb{R}_0$. When $\lvert I\rvert \ge 2$ and $\delta(I) > 0$, so $e = \delta(I)/\delta(S) > 0$, note that applying the local codiagonal covector $(1, 1) : k \oplus k \to k$ sending both block basis vectors to $1_s$ at every unused site $s \in S \setminus I$ restricts $i_{I,S,*}(X) \oplus_S i_{I,S,*}(Y)$ onto $i_{I,S,*}(X \oplus_I Y)$, so $i_{I,S,*}(X \oplus_I Y) \le i_{I,S,*}(X) \oplus_S i_{I,S,*}(Y)$. Grouping $(U \oplus_I V)^{\otimes n}$ in $\mathcal{T}_k(I)$ by the number $0 \le r \le n$ of $U$-factors yields $n+1$ diagonal blocks $B_r := \Delta_I(\binom{n}{r})\otimes U^{\otimes r}\otimes V^{\otimes (n-r)}$ satisfying $B_r \le (U \oplus_I V)^{\otimes n}$ and $i_{I,S,*}((U \oplus_I V)^{\otimes n}) \le \bigoplus_{r=0}^n{}_S\, i_{I,S,*}(B_r)$. Using $G(\Delta_I(\binom{n}{r})) = \binom{n}{r}^e$ bounds $G(U \oplus_I V)^n$ between $\max_r \binom{n}{r}^e G(U)^r G(V)^{n-r}$ and $(n+1)$ times that maximum. Raising to the $1/e$-th power matches the largest binomial term of $(G(U)^{1/e} + G(V)^{1/e})^n$ up to $(n+1)^{O(1/e)}$; taking $n$-th roots as $n \to \infty$ gives $G(U \oplus_I V)^{1/e} = G(U)^{1/e} + G(V)^{1/e}$, which via $\Phi_{\delta(I)}$ says $H_I \in \mathrm{Hom}_{\PreSemi}(\mathcal{T}_k(I), \mathbb{R}_{\delta(I)})$.
\end{proof}

Lemma~\ref{lem:subset-norm} organizes distance-compatible spectral functionals over a metric space $(M, d)$ into a compact Hausdorff presheaf across all nonempty finite subsets, together with a canonical evaluation rule for tensors having multiple legs placed at the same site.

\begin{definition}[The unified price presheaf $\Price_M$ and spectral spaces]\label{def:price-presheaf}
Let $(M, d)$ be a metric space and $\mathcal{C}_M := \mathrm{Fin}_{\neq\emptyset}(M)$ the poset category of \textbf{all} finite nonempty subsets $S \subset M$ ordered by inclusion. For each $S \in \mathcal{C}_M$, consider the set of distance-realizing logarithmic spectral functionals
\[
  \Price_M(S) \;:=\; \Bigl\{\, H_S \in \bigcup_{\hbar \ge 0} \mathrm{Hom}_{\PreSemi}\bigl(\mathcal{T}_k(S),\, \mathbb{R}_\hbar\bigr) \;\Big|\; H_S(E_{uv}(2)) = d(u,v)\ (\forall u \neq v \in S) \,\Bigr\},
\]
equipped---rather than with a discrete union across scales $\hbar$---with the \textbf{pointwise-convergence subspace topology} inherited via $H_S(0) = -\infty$ from $\prod_{T \in \mathcal{T}_k(S)\setminus\{0\}} [0, B_S\log_2 R(T)]$, where $B_S := 0$ if $\lvert S\rvert = 1$ and $B_S := \sum_{e\in\text{tree}} d(e)$ for a fixed spanning tree of $S$ if $\lvert S\rvert \ge 2$. When $\lvert S\rvert \ge 2$, every $F_S \in \Spec(\mathcal{T}_k(S))$ satisfies $F_S(T) \ge 1$ for $T \neq 0$ and $\hbar = H_S(\Delta_S(2)) \in [\diam(S), B_S]$ is recovered continuously at $\Delta_S(2)$, so $H_S = \hbar\log_2 F_S$ identifies $\Price_M(S)$ homeomorphically with the closed subset $\{(\hbar, F_S) \in [\diam(S), B_S] \times \Spec(\mathcal{T}_k(S)) : \hbar\log_2 F_S(E_{uv}(2)) = d(u,v)\ (\forall u \neq v)\}$. Thus every fiber $\Price_M(S)$ is compact Hausdorff and the restriction maps $\mathrm{res}_{S,I}(H_S) := H_S \circ i_{I,S,*}$ act as continuous coordinate projections, defining a contravariant functor $\Price_M : \mathcal{C}_M^{\mathrm{op}} \to \CHaus$. We retain ``price'' from \cite{EGT} solely in the functor symbol $\Price_M$. A \emph{compatible system of spectral functionals realizing $(M, d)$} is a \textbf{global section}
\[
  H \in \Gamma(\mathcal{C}_M, \Price_M) \;:=\; \varprojlim_{S \in \mathcal{C}_M} \Price_M(S).
\]
A metric space $M$ equipped with such a global section $H$ is called a \emph{spectral space}, and a \emph{spectral $d$-flat} when $M = \mathbb{R}^d$. By Proposition~\ref{prop:field-ext}, every field extension $k \subseteq L$ induces surjections $(\beta_{L/k})^* : \Price_{M,L}(S) \twoheadrightarrow \Price_{M,k}(S)$.
\end{definition}

\begin{example}[One- and two-point metric fibers]\label{ex:price-singleton}\label{ex:price-pair}
For any singleton $\{s\} \subset M$, $B_{\{s\}} = 0$ and Example~\ref{ex:tropical-singleton} reduces $\Price_M(\{s\})$ at scale $\hbar = 0$ to the one-point space $\mathrm{Hom}_{\PreSemi}(\mathbb{B}, \mathbb{R}_0)$; for any distinct pair $u \neq v$ in $M$, Example~\ref{ex:spec-pair} fixes $\hbar = d(u,v) > 0$ and $\Price_M(\{u,v\}) = \{T \mapsto d(u,v)\log_2\mathrm{rk}(T)\}$. Every one- or two-point metric space is therefore trivially a spectral space.
\end{example}

\begin{example}[Equilateral-triangle fiber and continuous scale interval {\cite[Theorem~1.3]{Gre26}}]\label{ex:price-triangle}
On the $3$-point equilateral triangle $S_\triangle \subset \mathbb{R}^2$ of side length $1$, embedding $S_\triangle$ as the three leaves of a $3$-star tree with branch lengths $1/2$ shows via an external result of Grenfell \cite[Theorem~1.3]{Gre26}---cited here solely as an illustration and not used as a logical input to any proof below---that over every field $k$, the shared binary label evaluation $\hbar = H_{S_\triangle}(\Delta_{S_\triangle}(2))$ sweeps out the entire closed interval $[4/3, 3/2]$: its lower endpoint $\max_{p} 2(1 - \sum_{i=1}^3 p_i^2) = 4/3$, attained at the uniform distribution $p_i = 1/3$, equals twice the maximum expected tree distance between two independent draws from $p$, while its upper endpoint $3/2 = W(\conv(S_\triangle))$ is the $3$-star branch sum and the unique value extendable to a spectral $2$-flat by Theorem~\ref{thm:mean-width}.
\end{example}

\begin{definition}[Placed tensors and grouped-leg evaluation $H(T; x)$ {\cite[\S2.2]{EGT}}]\label{def:placement}
Let $(M, d)$ be a spectral space with global section $H = (H_S)_{S \in \mathcal{C}_M} \in \Gamma(\mathcal{C}_M, \Price_M)$. Given an $r$-leg tensor $T \in \bigotimes_{i=1}^r W_i$ over $k$ for $r \ge 1$ and a placement tuple $x = (x_1,\dots,x_r) \in M^r$ with image $S := \{x_1,\dots,x_r\} \in \mathcal{C}_M$, group all tensor factors assigned to the same site $s \in S$ into the single local vector space $V_s(x) := \bigotimes_{i : x_i = s} W_i$, denote by $x_* T \in \bigotimes_{s \in S} V_s(x)$ the resulting $S$-tensor, and define its \emph{placed spectral evaluation} by
\[
  H(T; x) \;:=\; H_S\bigl([x_* T]\bigr),
\]
with the scalar convention $H(0; \emptyset) := -\infty$ and $H(c; \emptyset) := 0$ for $c \in k^\times$ when $r = 0$. By presheaf compatibility $\mathrm{res}_{S', S}(H_{S'}) = H_S$, padding $x_* T$ by $1_{s'} \in k^1$ at any superset $S' \supseteq S$ in $\mathcal{C}_M$ gives $H_{S'}(i_{S,S',*}[x_* T]) = H(T; x)$. Moreover, grouping coincident legs preserves direct sums: if $T, T'$ carry the same $r$-leg placement $x$, deleting off-diagonal cross-blocks at each $s \in S$ by local projections and re-embedding via block inclusions shows $[x_*(T \oplus T')] = [x_* T] \oplus_S [x_* T']$ in $\mathcal{T}_k(S)$ \cite[\S2.2]{EGT}.
\end{definition}

\begin{example}[Separated versus coincident leg placements of $E(2)$]\label{ex:placement}
For the $2$-leg binary identity tensor $E(2) = e_0\otimes e_0 + e_1\otimes e_1 \in k^2 \otimes k^2$, placing its legs at distinct sites $x = (u, v)$ with $u \neq v$ yields $H(E(2); (u,v)) = H_{\{u,v\}}(E_{uv}(2)) = d(u,v)$, whereas placing both legs at the same site $x = (u, u)$ groups $x_* E(2)$ into a single nonzero vector in $k^2 \otimes k^2$ over the singleton $\{u\}$, giving $H(E(2); (u,u)) = H_{\{u\}}([x_* E(2)]) = 0$ by Example~\ref{ex:price-singleton}.
\end{example}

Formulating compatible prices as a $\CHaus$-valued presheaf over the directed poset $\mathcal{C}_M$ yields both contravariant functoriality and an immediate local-to-global compactness gluing criterion across spaces of arbitrary cardinality, without requiring surjective restriction maps or separability:

\begin{proposition}[Functoriality on $\MetIso$ and cofiltered compactness gluing]\label{prop:functoriality}
Let $\MetIso$ denote the category of metric spaces and isometric embeddings.
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item Each isometric embedding $f : (M, d_M) \hookrightarrow (N, d_N)$ induces fiberwise homeomorphisms $f_S^* : \Price_N(f(S)) \xrightarrow{\sim} \Price_M(S)$ commuting with restriction maps, and therefore a continuous pullback map $f^* : \Gamma(\mathcal{C}_N, \Price_N) \to \Gamma(\mathcal{C}_M, \Price_M)$ defining a contravariant functor $M \mapsto \Gamma(\mathcal{C}_M, \Price_M)$ from $\MetIso^{\mathrm{op}}$ to $\CHaus$.
\item \textbf{Local-to-global fiberwise gluing:} For any metric space $(M, d)$ and field $k$, $\Gamma(\mathcal{C}_M, \Price_{M,k})$ is nonempty if and only if $\Price_{M,k}(S)$ is nonempty for every finite nonempty subset $S \in \mathcal{C}_M$. In particular, if spectral $d$-flats exist over $k$ for all $d \ge 1$, then every real inner-product space $\mathcal{K}$ of arbitrary dimension satisfies $\Gamma(\mathcal{C}_{\mathcal{K}}, \Price_{\mathcal{K},k}) \neq \emptyset$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) For each $S \in \mathcal{C}_M$, injectivity of $f$ yields a bijection $\bar{f}_S : S \xrightarrow{\sim} f(S)$ and a $\PreSemi$-isomorphism $(\bar{f}_S)_* : \mathcal{T}_k(S) \xrightarrow{\sim} \mathcal{T}_k(f(S))$ sending $E_{uv}(2) \mapsto E_{f(u)f(v)}(2)$. Because $d_N(f(u), f(v)) = d_M(u, v)$, precomposition with $(\bar{f}_S)_*$ maps $\Price_N(f(S))$ homeomorphically onto $\Price_M(S)$ compatibly with $\mathrm{res}_{S,I}$, inducing $f^*$ on projective limits. Since each $\Price_M(S)$ is compact Hausdorff, the closed projective limit $\Gamma(\mathcal{C}_M, \Price_M) \subseteq \prod_{S \in \mathcal{C}_M} \Price_M(S)$ is compact Hausdorff.

(2) Necessity is immediate from projection onto each $S$. Conversely, assume $\Price_{M,k}(S) \neq \emptyset$ for all $S \in \mathcal{C}_M$, so $\Pi := \prod_{S \in \mathcal{C}_M} \Price_{M,k}(S)$ is nonempty and compact Hausdorff by Tychonoff's theorem. For each pair $I \subseteq S$ in $\mathcal{C}_M$, continuity of $\mathrm{res}_{S,I}$ and Hausdorffness of $\Price_{M,k}(I)$ make $C_{I,S} := \{(x_U)_{U \in \mathcal{C}_M} \in \Pi : x_I = \mathrm{res}_{S,I}(x_S)\}$ closed in $\Pi$. Given finitely many pairs $I_1 \subseteq S_1, \dots, I_n \subseteq S_n$, their finite union $T := \bigcup_{j=1}^n S_j$ lies in $\mathcal{C}_M$; picking $h^{(T)} \in \Price_{M,k}(T)$ and setting $x_U := \mathrm{res}_{T,U}(h^{(T)})$ for $U \subseteq T$, while choosing arbitrary $x_U \in \Price_{M,k}(U)$ for $U \not\subseteq T$, produces a point in $\bigcap_{j=1}^n C_{I_j, S_j}$ by $\mathrm{res}_{S_j, I_j}\circ\mathrm{res}_{T, S_j} = \mathrm{res}_{T, I_j}$. By the finite intersection property in $\Pi$, $\Gamma(\mathcal{C}_M, \Price_{M,k}) = \bigcap_{I \subseteq S} C_{I,S} \neq \emptyset$. Finally, any finite $S \subset \mathcal{K}$ embeds isometrically into $\mathbb{R}^{\lvert S\rvert}$, so part~(1) gives $\Price_{\mathcal{K},k}(S) \neq \emptyset$ and hence $\Gamma(\mathcal{C}_{\mathcal{K}}, \Price_{\mathcal{K},k}) \neq \emptyset$.
\end{proof}

\begin{lemma}[Lipschitz leg transport and spatial continuum limits {\cite[\S2.2, Eq.~(2.2), and \S2.3]{EGT}}]\label{lem:continuum}
For every nonzero $r$-leg tensor $T \neq 0$ of local dimensions $(d_1,\dots,d_r)$, moving leg $i$ from $x_i$ to $y_i$ by contracting against $E_{x_i y_i}(d_i)$ yields the uniform Lipschitz bound
\begin{equation}\label{eq:transport}
  \lvert H(T; x) - H(T; y)\rvert \;\le\; \sum_{i=1}^r (\log_2 d_i)\, d(x_i, y_i).
\end{equation}
Consequently, two spatial continuum-limit operations preserve spectral spaces:
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item \textbf{Metric completion}, which uniquely extends $H(T; \cdot)$ from dense subsets such as $\mathbb{Q}^d$ to continuous completions $\mathbb{R}^d$; and
\item \textbf{Rescaled pointed ultralimits} \cite{BH}, which pass along an ultrafilter from a sequence of pointed spectral spaces $(X_j, o_j, c_j d_j, c_j H_j)$ with scale factors $c_j > 0$ to a limit spectral space, enabling infinite-magnification tangent-cone blow-ups $c_j \to \infty$ in \S\ref{sec:curvature} and exact isometric limits of approximate configurations in Chapter~2.
\end{enumerate}
\end{lemma}
\begin{proof}
For $T \neq 0$, $H(T; x)$ and $H(T; y)$ are finite real numbers, and contracting leg $i$ of $T$ placed at $y_i$ against $E_{x_i y_i}(d_i)$ transports that leg to $x_i$---even when endpoints coincide---so laws (P1)--(P2) give $H(T; x) - H(T; y) \le (\log_2 d_i)\, d(x_i, y_i)$ when only coordinate $i$ moves; summing over $i = 1,\dots,r$ and exchanging $x$ and $y$ proves \eqref{eq:transport}. By \eqref{eq:transport}, every $y \mapsto H(T; y)$ for $T \neq 0$ is uniformly Lipschitz on $(M, d)$ and extends uniquely to the metric completion $\overline{M}$, preserving $\oplus_\hbar$, $+$, restriction monotonicity, and $H(E_{uv}(2)) = d(u,v)$ by continuity. Likewise, for any nonprincipal ultrafilter $\omega$ and any finite tuple of points $x_i = [(x_{i,j})]$ in the pointed ultralimit $X_\omega$ of $(X_j, o_j, c_j d_j)$, spanning-tree bounds keep $c_j H_j(T; x_j)$ uniformly bounded for $T \neq 0$, so $H_\omega(T; x) := \lim_{j\to\omega} c_j H_j(T; x_j)$ defines a global section in $\Gamma(\mathcal{C}_{X_\omega}, \Price_{X_\omega})$.
\end{proof}

\section{Geodesic Extension, the Tree-Metric Barrier, and Clifford--CAR Convexity}\label{sec:convexity}

We first show that any two sites in a finite spectral configuration can be joined by an interior geodesic site without altering evaluations on existing tensors; combined with Proposition~\ref{prop:functoriality}(2), this yields $1$-dimensional spectral flats over every field without dyadic completions or ultralimits. We then contrast $1$-dimensional existence with the $2$-dimensional tree-metric barrier confronting known explicit quantum and support functionals.

\begin{theorem}[Geodesic interval extension {\cite[Theorem~3.1(1)]{EGT}}]\label{thm:1d-ext}
Let $F \in \Spec(\mathcal{T}_k(J))$ with $\lvert J\rvert \ge 2$, fix $a \neq b \in J$, and let $\lambda_a, \lambda_b \ge 0$ satisfy $\lambda_a + \lambda_b = \log_2 F(E_{ab}(2))$. For a fresh site $p \notin J$, there exists $F' \in \Spec(\mathcal{T}_k(J \cup \{p\}))$ satisfying $F'(T \otimes 1_p) = F(T)$ for every $T \in \mathcal{T}_k(J)$, that is $F' \circ i_{J, J\cup\{p\},*} = F$, together with $\log_2 F'(E_{ap}(2)) = \lambda_a$ and $\log_2 F'(E_{pb}(2)) = \lambda_b$.
\end{theorem}
\begin{proof}
Let $\mathcal{G}$ consist of all padded nonzero old tensors $T \otimes 1_p$, assigned target values $f(T \otimes 1_p) := F(T)$, together with $E_{ap}(2)$ and $E_{pb}(2)$, assigned targets $2^{\lambda_a}$ and $2^{\lambda_b}$; extend $f$ multiplicatively to formal monomials $M = (T_0 \otimes 1_p) \otimes E_{ap}(2)^u \otimes E_{pb}(2)^v$. Contracting $p$ against any local covector $\xi$ leaves $T_0$ tensored with a matrix on $\{a,b\}$ of rank at most $2^{\min(u,v)}$, bounding its $F$-value by $F(T_0) 2^{(\lambda_a+\lambda_b)\min(u,v)} \le f(M)$, with equality when $u = v$ via the trace pairing. If no $F' \in \Spec(\mathcal{T}_k(J \cup \{p\}))$ matched $f$ on $\mathcal{G}$, compactness would give $G_1,\dots,G_s \in \mathcal{G}$ containing $E_{ap}(2), E_{pb}(2)$ and $\delta > 0$ such that every $F'$ violates $F'(G_r)/f(G_r) \in (1+\delta)^{-1}[1, (1+\delta)^2]$ for some $r \in \{1,\dots,s\}$. Setting $M = \prod_{r=1}^s G_r^e$, which has balanced exponents $u = v = e$ on $E_{ap}(2)$ and $E_{pb}(2)$, form the $2s$ variants $M_j$ changing one exponent to $0$ or $2e$ with $(1+\delta)^e > 8s$, and pick integers $L, c_j > 0$ with $\frac{1}{8s} < \frac{c_j f(M_j)}{L f(M)} < \frac{1}{4s}$. Every $F'$ satisfies $L F'(M) < c_j F'(M_j)$ for some $j$, so Theorem~\ref{thm:vergleich} gives a site-local restriction $(\bigotimes_{s\in J}\varphi_s) \otimes \varphi_p$ from $\Delta(K) \otimes (\bigoplus_{j=1}^{2s} \Delta(c_j)\otimes M_j)^{\otimes m}$ onto $(\Delta(L)\otimes M)^{\otimes m}$. Contracting site $p$ on the left with the trace-and-all-ones covector $\xi_p$ produces a $J$-tensor of $F$-value $(L f(M))^m$ which is a $J$-local restriction via $\bigotimes_{s\in J}\varphi_s$ of the right-hand side contracted at $p$ with the pulled-back covector $\xi_p \circ \varphi_p$; restricting $\xi_p \circ \varphi_p$ to each of the $K(2s)^m$ direct-sum blocks of the right-hand side bounds their total $F$-value by $K (\sum_{j=1}^{2s} c_j f(M_j))^m < K (L f(M)/2)^m$, a contradiction for large $m$.
\end{proof}

In presheaf terms, Theorem~\ref{thm:1d-ext} makes interior restriction maps of $\Price_{\mathbb{R}}$ surjective, and Proposition~\ref{prop:functoriality}(2) glues the resulting nonempty finite fibers directly into a global section on $\mathbb{R}$ over every field:

\begin{proposition}[Interior presheaf surjectivity on $\mathbb{R}$ and existence of spectral $1$-flats {\cite[Corollary~3.4 and \S7]{EGT}}]\label{prop:1d-flabby}
Over every field $k$:
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item For every finite subset $S \subset \mathbb{R}$ with $\lvert S\rvert \ge 2$ and every interior point $p \in (\min S, \max S) \setminus S$, the restriction map $\mathrm{res}_{S\cup\{p\},\, S} : \Price_{\mathbb{R}}(S \cup \{p\}) \twoheadrightarrow \Price_{\mathbb{R}}(S)$ is \textbf{surjective} and preserves the Maslov scale $H'(\Delta_{S\cup\{p\}}(2)) = H_S(\Delta_S(2))$.
\item There exists a global section $H \in \Gamma(\mathcal{C}_{\mathbb{R}}, \Price_{\mathbb{R}})$ over $k$, and every spectral $1$-flat section satisfies $H(\Delta_S(q)) = \diam(S)\log_2 q$ for all $S \in \mathcal{C}_{\mathbb{R}}$ and $q \ge 1$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Write $S = \{x_1 < \dots < x_m\}$ with $x_r < p < x_{r+1}$, and let $H_S \in \Price_{\mathbb{R}}(S)$ have scale $\hbar = H_S(\Delta_S(2)) > 0$. Applying Theorem~\ref{thm:1d-ext} to $F_S := \Phi_\hbar^{-1}\circ H_S$ on $a = x_r, b = x_{r+1}$ with $\lambda_a = (p - x_r)/\hbar$ and $\lambda_b = (x_{r+1} - p)/\hbar$ gives $F' \in \Spec(\mathcal{T}_k(S \cup \{p\}))$ extending $F_S$; put $H' := \Phi_\hbar \circ F'$, so $H' \circ i_{S,S\cup\{p\},*} = H_S$, $H'(\Delta_{S\cup\{p\}}(2)) = \hbar$, $H'(E_{x_r p}(2)) = p - x_r$, and $H'(E_{p x_{r+1}}(2)) = x_{r+1} - p$. For any $j \le r$, the pseudometric triangle inequality (P2) yields
\[
  x_{r+1} - x_j = H'(E_{x_j x_{r+1}}(2)) \le H'(E_{x_j p}(2)) + (x_{r+1} - p) \le (x_r - x_j) + (p - x_r) + (x_{r+1} - p) = x_{r+1} - x_j,
\]
forcing $H'(E_{x_j p}(2)) = p - x_j$, and symmetrically $H'(E_{p x_j}(2)) = x_j - p$ for $j \ge r+1$. Thus $H' \in \Price_{\mathbb{R}}(S \cup \{p\})$ lifts $H_S$.

(2) For any finite nonempty $S = \{x_1 < \dots < x_m\} \subset \mathbb{R}$, $\Price_{\mathbb{R}}(S)$ is nonempty for $m \le 2$ by Example~\ref{ex:price-pair}, and for $m \ge 3$ by starting from $\Price_{\mathbb{R}}(\{x_1, x_m\}) \neq \emptyset$ and inserting the interior points $x_2,\dots,x_{m-1}$ one by one via~(1). Proposition~\ref{prop:functoriality}(2) immediately yields $\Gamma(\mathcal{C}_{\mathbb{R}}, \Price_{\mathbb{R}}) \neq \emptyset$. Finally, for $m \ge 2$, contracting $\bigotimes_{i=1}^{m-1} E_{x_i x_{i+1}}(2)$ onto $\Delta_S(2)$ gives $\delta(S) \le \sum_{i=1}^{m-1}(x_{i+1}-x_i) = \diam(S)$, while restricting $\Delta_S(2) \ge E_{x_1 x_m}(2)$ gives $\delta(S) \ge \diam(S)$, so $H(\Delta_S(q)) = \diam(S)\log_2 q$.
\end{proof}

By contrast, in dimension $d \ge 2$, every known explicit family of quantum and support functionals---and every laminar-anchored spectral point---fails already when restricted to the four-point unit square $Q_2 = \{0,1\}^2$:

\begin{proposition}[Tight tree-metric barrier on $Q_2$ for laminar-anchored quantum and support functionals {\cite[Theorem~A and \S2]{Ald26}}; cf.\ {\cite{Bun74,CVZ23,Bot26}}]\label{prop:tree-barrier}
Let $k = \mathbb{C}$, let $S$ be a finite set containing $Q_2 := \{0,1\}^2$, and let $\mathcal{L} \subseteq 2^S \setminus \{\emptyset, S\}$ be any laminar family of cuts, meaning any $A, B \in \mathcal{L}$ satisfy $A \subseteq B$, $B \subseteq A$, or $A \cap B = \emptyset$. Consider any logarithmic spectral functional $H_S$ whose value on two-party identity edges $E_{uv}(2)$ coincides with the laminar von Neumann entropy functional optimizing $\sum_{A\in\mathcal{L}} w_A S_{\mathrm{vN}}(\rho_A)$ for weights $w_A \ge 0$; this encompasses all singleton and grouped Strassen support or quantum functionals \cite{Str91,CVZ23,SDW26} as well as the laminar-anchored spectral points of Botero et al.\ \cite{Bot26}, whose upper and lower quantum values agree on padded two-party matrices $E_{uv}(2)$. Then $d_H(u,v) = H_S(E_{uv}(2))$ equals the laminar tree pseudometric $d_w(u,v) = \sum_{A \in \mathcal{L} : \lvert A \cap \{u,v\}\rvert = 1} w_A$, and restricting $d_w$---or any tree pseudometric---to $Q_2$ with Euclidean distance $d_{Q_2}$ obeys the tight lower bound
\[
  \max_{u, v \in Q_2} \bigl\lvert d_w(u,v) - d_{Q_2}(u,v)\bigr\rvert \;\ge\; \frac{\sqrt{2} - 1}{2},
\]
so $\Price_{\mathbb{R}^2}(Q_2)$ contains no restriction of any functional from these explicit families.
\end{proposition}
\begin{proof}
Under any site-local linear maps, $E_{uv}(2)^{\otimes n}$ remains unentangled of Schmidt rank $1$ across every cut $A \mid (S \setminus A)$ with $\lvert A \cap \{u,v\}\rvert \in \{0,2\}$ and has Schmidt rank at most $2^n$ when $\lvert A \cap \{u,v\}\rvert = 1$, with base-2 von Neumann entropy $n$ achieved simultaneously across all separating cuts by the unfiltered state $E_{uv}(2)^{\otimes n}$; dividing by $n$ gives $d_w(u,v) = \sum_{A \in \mathcal{L} : \lvert A \cap \{u,v\}\rvert = 1} w_A$. Order $Q_2$ cyclically as $v_0=(0,0)$, $v_1=(1,0)$, $v_2=(1,1)$, $v_3=(0,1)$. Any two distinct balanced $2\mid 2$ splits of $Q_2$ have all four pairwise intersections nonempty and hence cannot both arise from restrictions of cuts in a laminar family $\mathcal{L}$. Every tree pseudometric $d_w$ on $Q_2$ therefore satisfies Buneman's four-point tree inequality \cite{Bun74}:
\[
  d_w(v_0, v_2) + d_w(v_1, v_3) \;\le\; \max\bigl\{\, d_w(v_0, v_1) + d_w(v_2, v_3),\; d_w(v_1, v_2) + d_w(v_3, v_0) \,\bigr\}.
\]
If $\varepsilon := \max_{u,v \in Q_2}\lvert d_w(u,v) - d_{Q_2}(u,v)\rvert$, the left-hand side is at least $2\sqrt{2} - 2\varepsilon$ while the right-hand side is at most $2 + 2\varepsilon$, forcing $\varepsilon \ge (\sqrt{2} - 1)/2$. Assigning weight $(\sqrt{2}+1)/4$ to each of the four singletons of $Q_2$ and $0$ to balanced cuts attains $\varepsilon = (\sqrt{2}-1)/2$, proving tightness.
\end{proof}

Returning to general spectral spaces over an arbitrary field $k$, integral exterior-algebra creation and annihilation operators---forming a characteristic-free Clifford representation \cite{Mei13} valid even when $\mathrm{char}(k) = 2$---force $H$ to vary convexly along geodesics.

\begin{proposition}[Clifford--CAR interpolation and placement convexity {\cite[\S3.2--3.3]{EGT}}]\label{prop:convexity}
Let $X$ be a spectral space with global section $H$.
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item If $c$ satisfies $d(a,c) = u\,d(a,b)$ and $d(c,b) = (1-u)\,d(a,b)$ for $0 \le u \le 1$, then moving a single marked leg of $T$ among $a,b,c$ obeys $H(T_c) \le (1-u)H(T_a) + u H(T_b)$.
\item More generally, let $r$ legs occupy interval points $z_i = [a_i, b_i]_{t_i}$ and let $\mu$ be any correlated convex-combination weighting on the $2^r$ endpoint configurations $\prod_{i=1}^r \{a_i, b_i\}$---that is, $\mu(x) \ge 0$ with $\sum_x \mu(x) = 1$ and coordinate marginals $\mathbb{P}_\mu(x_i = b_i) := \sum_{x : x_i = b_i} \mu(x) = t_i$, termed a probability coupling. Then $H(T; z) \le \mathbb{E}_\mu H(T; x) := \sum_x \mu(x) H(T; x)$. Specializing to the synchronized two-point weighting at $t_i \equiv t$ that places weight $1-t$ on $(a_1,\dots,a_r)$ and $t$ on $(b_1,\dots,b_r)$ yields joint geodesic convexity and Busemann convexity $d([a,b]_t, [a',b']_t) \le (1-t)d(a,a') + t\,d(b,b')$; adjoining midpoints via Theorem~\ref{thm:1d-ext} and taking the metric completion embeds $X$ isometrically with unchanged $H$ into a complete uniquely geodesic spectral space.
\end{enumerate}
\end{proposition}
\begin{proof}[Proof; multi-leg induction in part~(2) delegated to {\cite[Proposition~3.3]{EGT}}]
(1) Assume $d(a,b) > 0$, $0 < u < 1$, and let the moving leg of $T^{\otimes n}$ have dimension $Q = q^n$ with $q \ge 2$. On $\bigwedge^b k^Q$ for $1 \le b \le Q-1$, left exterior multiplication $L_i(v) = e_i \wedge v$ and signed deletion $D_j$ satisfy the integral canonical anticommutation relation
\begin{equation}\label{eq:car}
  D_j L_i + L_i D_j \;=\; \delta_{ij}\,\Id_{\bigwedge^b k^Q}.
\end{equation}
With $R = \binom{Q}{b}$ and $R_\pm = \binom{Q}{b\pm 1}$, adjoining $E_{ab}(R)$ to $T_c^{\otimes n}$ and inserting \eqref{eq:car} splits $T_c^{\otimes n} \otimes E_{ab}(R) = A_+ + A_-$: in $A_+$, $D_j$ contracts with $T_b^{\otimes n}$ at $b$, joined by a rank-$R_+$ edge between $b$ and $L_i$ at $c$ and a rank-$R$ edge between $c$ and $a$; in $A_-$, $D_j$ contracts with $T_a^{\otimes n}$ at $a$, joined by a rank-$R_-$ edge between $a$ and $L_i$ at $c$ and a rank-$R$ edge between $c$ and $b$ \cite[Lemma~3.2]{EGT}. Applying (P1)--(P3), dividing by $n$, and subtracting $d(a,b)\frac{1}{n}\log_2 R$ gives
\[
  H(T_c) \;\le\; \max\!\Bigl\{\, H(T_b) + (1-u)d(a,b)\tfrac{1}{n}\log_2(R_+/R),\; H(T_a) + u\,d(a,b)\tfrac{1}{n}\log_2(R_-/R) \,\Bigr\} + o(1).
\]
By \eqref{eq:transport}, $s := \frac{H(T_a) - H(T_b)}{d(a,b)\log_2 q} \in [-1, 1]$. Choosing $b = \lfloor Q^{1-s}\rfloor$ when $s > 0$, $b = \lfloor Q/2\rfloor$ when $s = 0$, and the complementary level $Q - \lfloor Q^{1+s}\rfloor$ when $s < 0$ yields $\frac{1}{n}\log_2(R_\pm/R) = \pm s\log_2 q + o(1)$, equalizing both branches at $(1-u)H(T_a) + u H(T_b)$.

(2) Applying~(1) coordinatewise proves the bound for the independent product weighting $\mu_{\mathrm{ind}}$, which agrees with $\mu$ on every coordinate-separable sum $c_0 + \sum_{i=1}^r f_i(x_i)$. Repeatedly applying \eqref{eq:car} with level $b$ chosen to halve each coordinate's endpoint-table oscillation decomposes $T^{\otimes n}$ into boundedly many summands whose endpoint tables lie within $r\varepsilon$ of coordinate-separable tables; we refer to \cite[Proposition~3.3]{EGT} for this multi-coordinate induction. Applying the two-point coupling to $E(2)$ yields Busemann convexity. Finally, to adjoin a midpoint $m_{ab}$ between $a \neq b \in X$ when $X$ may be infinite, apply Theorem~\ref{thm:1d-ext} on each finite subset $S \supseteq \{a, b\}$ at fixed scale $\delta(S)$---allowing pseudometric distance $0$ to existing sites $x \in S$, with $d(m_{ab}, x) \le d(a, x) + \frac{1}{2}d(a, b)$ keeping each extension space compact---glue across all finite $S \supseteq \{a, b\}$ by finite intersection as in Proposition~\ref{prop:functoriality}(2), and quotient distance-$0$ sites via \eqref{eq:transport}; well-ordering pairs and iterating countably before applying Lemma~\ref{lem:continuum}(1) yields a complete uniquely geodesic spectral extension \cite[Corollary~3.4]{EGT}.
\end{proof}

\section{Exterior Fock Operators, Norm Rigidity, and \texorpdfstring{$\CAT$}{CAT(0)} Curvature}\label{sec:curvature}

Convexity of distance along affine line segments holds in every normed space, including $\ell_1$. What forces \textbf{Euclidean} inner-product geometry---and rules out positively curved spaces---is a $4$-terminal identity built over $\mathbb{Z}$ from divided-derivative normal-ordered operators on the exterior Fock space \cite{KW94,EGT}, building on prior crossing decompositions in \cite[Appendix~B]{Ant26} and \cite[Sections~3--4]{Kho26}: mode energy adds linearly as $E + H$, whereas the logarithm of the number of Fock states grows as $\kappa_{\mathrm{NS}}\sqrt{M}$, producing the Euclidean exponent $\sqrt{t^2 + u^2 \pm \delta}$.

\begin{theorem}[Integral shifted crossing identity {\cite[Theorem~4.1 and \S4.1]{EGT}}; cf.\ {\cite[Appendix~B]{Ant26}, \cite[Sections~3--4]{Kho26}}]\label{thm:crossing}
Fix $t, u > 0$, set $S = t^2 + u^2$, and let $-S < \delta < S$. There exist integers $d_X, d_Y$ with $\log_2 d_X = nt + o(n)$ and $\log_2 d_Y = nu + o(n)$ such that over $\mathbb{Z}$, and hence over every field $k$,
\begin{equation}\label{eq:crossing}
  E_{X_+ X_-}(d_X) \otimes E_{Y_+ Y_-}(d_Y) \;=\; T_+ + T_-,
\end{equation}
where $T_+$ has matrix flattening rank $\le 2^{n\sqrt{S+\delta}+o(n)}$ across $X_+ Y_+ \mid X_- Y_-$ and $T_-$ has matrix flattening rank $\le 2^{n\sqrt{S-\delta}+o(n)}$ across $X_+ Y_- \mid X_- Y_+$.
\end{theorem}
\begin{proof}
Consider the free $\mathbb{Z}$-module $\bigoplus_{i\ge 0}\mathbb{Z}e_i$ and its integral exterior Fock space $\mathcal{F} := \bigwedge(\bigoplus_{i\ge 0}\mathbb{Z}e_i)$, graded by finite-subset basis states $e_I$ of Neveu--Schwarz energy $h(I) := \sum_{i\in I}(i + \frac{1}{2})$, with creation and signed annihilation maps $c_i, a_i$ obeying $a_i c_j + c_j a_i = \delta_{ij}\Id_{\mathcal{F}}$. Extending divided derivatives to all integers $b \in \mathbb{Z}$ via $\partial_z^{(j)} z^b := \binom{b}{j} z^{b-j} \in \mathbb{Z}[z, z^{-1}]$, define $\psi_j(z) := \partial_z^{(j)}\sum_{i\ge 0}(c_i z^i + a_i z^{-i-1})$ and normal-ordered products $Y_I(z) := {:}\psi_{i_1}(z)\cdots\psi_{i_m}(z){:}$ for ascending $m$-tuples $I = (i_1 < \dots < i_m)$ with $m \ge 1$ \cite{KW94}. Truncating to finitely many modes $i < N$ and fixing input/output Fock states $\beta, \alpha$ together with monomial degrees in $z, w$ fixes the intermediate energy so only finitely many states contribute, and in Wick's expansion each matrix entry of a normal-ordered residue is a finite Laurent polynomial whose contracted mode indices are bounded by the degree, justifying coefficientwise passage to $N \to \infty$.

For ascending $m$-tuples $I, J$ and $L := h(I) + h(J) - 1$, expanding $(z - w)^{-1}$ as $\sum_{s\ge 0} z^{-s-1}w^s$ for $\lvert z\rvert > \lvert w\rvert$ and as $-\sum_{s < 0} z^{-s-1}w^s$ for $\lvert w\rvert > \lvert z\rvert$ gives the formal delta difference $\sum_{s\in\mathbb{Z}} z^{-s-1}w^s$, and applying $\partial_z^{(i)}\partial_w^{(j)}$ yields singular propagator $(-1)^i\binom{i+j}{i}(z - w)^{-i-j-1}$. Any incomplete Wick matching of $r < m$ pairs between $Y_I(z)Y_J(w)$ and $(-1)^{m^2}Y_J(w)Y_I(z)$ has total pole order $\sum_{r'=1}^r (i_{a_{r'}} + j_{b_{r'}} + 1) \le h(I) + h(J) - 1 = L$ and is annihilated upon multiplying by $(z - w)^L$, whereas full matchings of all $m$ pairs have pole order $L + 1$ and leave $\sum_{s\in\mathbb{Z}} z^{-s-1}w^s\,\Id_{\mathcal{F}}$ times the integral scalar \cite[\S4.1]{EGT}
\[
  C_{IJ} \;=\; (-1)^{\binom{m}{2} + \sum_{i\in I} i}\det\!\left[\binom{i + j}{i}\right]_{i \in I,\, j \in J}.
\]
Identifying the four sites as $(X_+, X_-, Y_+, Y_-) = (I, J, \alpha, \beta)$ with nonempty $I, J$ of energy $h(I), h(J) \le H$ and states $\alpha, \beta$ of energy $\le E$, fix $(m, h_I, h_J)$ and expand $(z - w)^L = \sum_{a=0}^L (-1)^a\binom{L}{a} z^{L-a} w^a$ before extracting $[z^{-s-1}w^s]$ of $\langle\alpha \mid \cdot \mid \beta\rangle$: in $Y_I(z)Y_J(w)$, $[w^{s-a}]Y_J$ acts first on $\beta$ of energy $\le E$ to produce intermediate states of energy $\le E + h_J + s - a \le E + H + s$ across the cut $I\alpha \mid J\beta$, whereas in $(-1)^{m^2}Y_J(w)Y_I(z)$ the reversed operator $[z^{-s-1-L+a}]Y_I$ acts first on $\beta$ to produce intermediate states of energy $\le E + h_I - s - 1 - L + a = E - s - h_J + a \le E + H - s$ across the transposed cut $I\beta \mid J\alpha$, bounding each $(m, h_I, h_J)$ block's flattening rank by $(L+1)D(E + H \pm s)$ across $\mathrm{poly}(H) = 2^{o(n)}$ blocks, where $D(M)$ counts Fock states of energy $\le M$. Because the sign $(-1)^{\binom{m}{2} + \sum_{i\in I} i}$ in $C_{IJ}$ depends \textbf{only on the row $I$}, absorbing it into a diagonal $\pm 1$ row matrix factors each $m$-block via Vandermonde's identity $\binom{i+j}{i} = \sum_{\ell\ge 0}\binom{i}{\ell}\binom{j}{\ell}$ and Cauchy--Binet as $P^{[m]}(P^{[m]})^{\mathsf{T}}$, where $P_{i\ell} = \binom{i}{\ell}$ vanishes for $\ell > i$ so truncating at energy $\le H$ drops no nonzero columns and $P^{[m]}$ is unit lower triangular over $\mathbb{Z}$; thus each block of $C$ is unimodular over $\mathbb{Z}$ and locally invertible over every field $k$---including $\mathrm{char}(k) = 2$---to $E_{X_+ X_-}(D(H)-1)\otimes E_{Y_+ Y_-}(D(E))$.

Finally, put $A := \int_0^\infty \ln(1 + e^{-x})\,dx = \frac{\pi^2}{12}$, so $\mathcal{Z}(\lambda) := \prod_{i\ge 0}(1 + e^{-\lambda(i+1/2)})$ obeys $\ln\mathcal{Z}(\lambda) \sim \frac{A}{\lambda}$ as $\lambda \downarrow 0$---physically matching Cardy's $c_{\mathrm{CFT}} = 1/2$ Majorana formula \cite{Car86}. Markov's bound $D(M) \le e^{\lambda M}\mathcal{Z}(\lambda)$ at $\lambda = \sqrt{A/M}$ gives the upper bound $\ln D(M) \le (2 + o(1))\sqrt{AM}$, while tilting to $\lambda = \sqrt{A/((1-\varepsilon)M)}$ centers the Gibbs mean at $(1-\varepsilon)M + o(M)$ with variance $O(M^{3/2})$, concentrating mass inside $[(1-2\varepsilon)M, M]$ so $D(M) \ge (1-o(1))\mathcal{Z}(\lambda)e^{\lambda(1-2\varepsilon)M}$ and sending $\varepsilon \downarrow 0$ yields $\log_2 D(M) \sim \kappa_{\mathrm{NS}}\sqrt{M}$ with $\kappa_{\mathrm{NS}} := \frac{2\sqrt{A}}{\ln 2} = \frac{\pi}{\sqrt{3}\ln 2}$. Setting $H = (nt/\kappa_{\mathrm{NS}})^2$, $E = (nu/\kappa_{\mathrm{NS}})^2$, and $s = \lfloor \delta n^2/\kappa_{\mathrm{NS}}^2\rfloor$ gives ranks $2^{n\sqrt{S\pm\delta}+o(n)}$.
\end{proof}

Routing \eqref{eq:crossing} through displaced auxiliary centers forces normed spectral planes to be Euclidean and complete geodesic spectral spaces to be Alexandrov $\CAT$ spaces. Crucially, $\CAT$ bounds midpoint distances only \emph{from above}, so the $d+1$ vertices of a regular $d$-simplex do not span a $d$-dimensional flat: they embed isometrically as leaves of a $1$-dimensional $(d+1)$-leaf star tree of branch length $1/2$, whose midpoints collapse onto the hub. By contrast, in a $d$-cube $Q_d = \{0,1\}^d$, the crossing diagonals act as opposing struts that sandwich the $\CAT$ upper bound against the triangle inequality, forcing exact flatness across $[0,1]^d$:

\begin{theorem}[Norm rigidity, Alexandrov $\CAT$ curvature, and cube filling {\cite[Lemmas~4.2, 4.4, Theorem~4.3, and \S4.4]{EGT}}]\label{thm:cat0}
Let $k$ be any field.
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item Every real normed plane $(V, \lVert\cdot\rVert)$ whose finite subsets are realized up to scale by spectral identity-edge metrics over $k$ satisfies the parallelogram law, so its norm comes from an inner product.
\item Every complete geodesic spectral space $X$ over $k$ is an Alexandrov $\CAT$ Hadamard space \cite{BH}: for all $x,y,z \in X$ and midpoint $m = [x,y]_{1/2}$,
\begin{equation}\label{eq:cat0}
  d(z,x)^2 + d(z,y)^2 \;\ge\; 2\,d(z,m)^2 + \tfrac{1}{2}\,d(x,y)^2,
\end{equation}
and any $2^d$ points in $X$ with the pairwise distances of a scaled Euclidean $d$-cube span an isometrically embedded filled Euclidean $d$-cube in $X$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) Let $\mathcal{D} \subset B_{V^*}$ denote the set of dual norm derivatives at smooth unit vectors of $V$. For any $f, g \in \mathcal{D}$ at smooth unit vectors $x, y \in V$ and fixed $t, u > 0$, put $A_\pm := \lVert t f \pm u g\rVert_*$, $\Phi(f, g) := A_+^2 + A_-^2$, and $S := t^2 + u^2$. If $\Phi(f, g) > 2S$, pick $\delta \in (-S, S)$ with $\sqrt{S\pm\delta} < A_\pm$, place $X_\pm$ at $\pm x$ and $Y_\pm$ at $\pm y$, and pick unit vectors $z_\pm$ with $(t f \pm u g)(z_\pm) = A_\pm$. Routing $T_+$ of \eqref{eq:crossing} through auxiliary centers $\pm\varepsilon z_+$ and $T_-$ through $\pm\varepsilon z_-$ for small $\varepsilon > 0$ gives $\frac{1}{2n}H(T_\pm) \le t\lVert x - \varepsilon z_\pm\rVert + u\lVert \pm y - \varepsilon z_\pm\rVert + \varepsilon\sqrt{S\pm\delta} + o(1) = t + u - \varepsilon(A_\pm - \sqrt{S\pm\delta}) + o(\varepsilon) + o(1) < t + u$ on both branches, contradicting $\frac{1}{2n}H(E_X\otimes E_Y) = t + u + o(1)$ by \eqref{eq:maslov-sum}. Thus $\Phi(f, g) \le 2(t^2 + u^2)$ on $\mathcal{D} \times \mathcal{D}$. Because $(f, g) \mapsto \Phi(f, g)$ is continuous and jointly convex on $V^* \times V^*$ with constant right-hand side $2(t^2 + u^2)$, the same bound extends to $\overline{\conv}(\mathcal{D}) \times \overline{\conv}(\mathcal{D})$; approximating any unit vector $v \in V$ by smooth unit vectors $v_n \to v$ with derivatives $f_n \in \mathcal{D}$ gives $f_n(v) \ge 1 - \lVert v_n - v\rVert$, so $\overline{\conv}(\mathcal{D})$ and the closed dual unit ball $B_{V^*}$ have identical support functions and coincide \cite[p.~20]{EGT}---equivalently, $\mathcal{D}$ is the set of exposed points of $B_{V^*}$, whose closure contains all extreme points by Straszewicz's theorem, and $\Phi(f_0, g_0) \le 4t^2$ at $t = u$ excludes nondegenerate segments $[f_0, g_0] \subset \partial B_{V^*}$. Rescaling arbitrary nonzero $F, G \in V^*$ by $t = \lVert F\rVert_*$ and $u = \lVert G\rVert_*$ gives $\lVert F + G\rVert_*^2 + \lVert F - G\rVert_*^2 \le 2(\lVert F\rVert_*^2 + \lVert G\rVert_*^2)$, and applying the same inequality to $F \pm G$ proves equality on $V^*$ and hence on $V$.

(2) First let $a, b : [0, \infty) \to X$ be constant-speed rays from $o$ with exact linear separation $d(a(r), b(r)) = c r$, and define $\Sigma(u,v) := [a(u+v), b(u+v)]_{v/(u+v)}$ for $u, v > 0$ with $\Sigma(0,0) := o$. For any affine interpolation $(u, v)$ of two parameter pairs and the corresponding geodesic interpolation $w$ of their images, Busemann convexity gives $d(w, a(u+v)) \le c v$ and $d(w, b(u+v)) \le c u$; since these sum to $c(u+v) = d(a(u+v), b(u+v))$, geodesic uniqueness forces $w = \Sigma(u,v)$, so $\Sigma$ maps affine segments to constant-speed geodesics. For any two interior points $p, q$, write $q = (1-s)p + s z$ with $s \in (0,1)$ and interior $z$; comparing $q + h v$ to $q$ by Busemann interpolation from $p + h v/(1-s)$ and $p$ toward $z$ shows that the directional speed $N_p(v) := \lim_{h\to 0} d(\Sigma(p+hv), \Sigma(p))/\lvert h\rvert$ obeys $N_q(v) \le N_p(v)$, hence $N_q(v) = N_p(v)$ by symmetry. Thus pullback distances under $\Sigma$ come from a translation-invariant seminorm on $\mathbb{R}^2$, which is Euclidean by~(1).

Now take arbitrary $x, y, z \in X$ with $m = [x,y]_{1/2}$, $A = d(x,m) = d(y,m) > 0$, and $B = d(z,m) > 0$. Rescaling distances around $m$ by $c_j = j \to \infty$ via Lemma~\ref{lem:continuum}(2) turns the segments $mx, my, mz$ into three limit rays; monotonicity of $s \mapsto d(a(s), b(s))/s$ under Busemann convexity makes their pairwise separations linear, so each pair spans a Euclidean sector with angle cosines $u, v$ between the third ray and the opposite rays for $x, y$. By the triangle inequality at parameter $T$ along the $x,y$ line through parameter $1$ on the $z$ ray, $2TA \le \sqrt{T^2A^2 + B^2 - 2TABu} + \sqrt{T^2A^2 + B^2 - 2TABv}$; subtracting $2TA$ and sending $T \to \infty$ gives $u + v \le 0$. Since original distances at $s=1$ dominate their tangent-cone limits, $d(z,x)^2 + d(z,y)^2 \ge 2(A^2+B^2) - 2AB(u+v) \ge 2d(z,m)^2 + \frac{1}{2}d(x,y)^2$, proving \eqref{eq:cat0} and hence the $\CAT$ inequality $d(z,[x,y]_s)^2 \le (1-s)d(z,x)^2 + s\,d(z,y)^2 - s(1-s)d(x,y)^2$ by dyadic iteration \cite[Ch.~II.1]{BH}.

Finally, applying \eqref{eq:cat0} to both vertices $B, D$ across the midpoint of $AC$ yields the $4$-point quadrilateral bound $d(A,C)^2 + d(B,D)^2 \le d(A,B)^2 + d(B,C)^2 + d(C,D)^2 + d(D,A)^2$. When $A,B,C,D$ have the six pairwise distances of an $a \times b$ Euclidean rectangle, equality holds throughout \eqref{eq:cat0} at the common diagonal midpoint $m$, so the distance ratios from $m$ at $s = 1$ equal their tangent-cone lower bounds and monotonicity along $[0, 1]$ forces exact linear separation across the entire segments, letting the finite-segment sector map fix $d(E_s, m)$ for $E_s = [A,B]_s$; sandwiching the $\CAT$ upper bound along $AB$ against \eqref{eq:cat0} at $z = E_s$ along both diagonals fixes $d(E_s, C)$ and $d(E_s, D)$, and the quadrilateral bound on $(A, E_s, F_s, D)$ together with Busemann convexity fixes $d(E_s, F_s) = b$ for $F_t = [D,C]_t$. For $0 < s < 1$, the function $t \mapsto d(E_s, F_t)^2 - a^2(t-s)^2 - b^2$ is convex on $[0,1]$ by $\CAT$ and vanishes at $t \in \{0, s, 1\}$, hence vanishes identically---and extends to $s \in \{0, 1\}$ by continuity---filling the rectangle and, by coordinate-by-coordinate induction, any scaled $d$-cube \cite[\S4.4]{EGT}.
\end{proof}

\section{Mean-Width Rigidity on Flats and Conditional Hilbert Extension}\label{sec:hilbert}

We now determine the exact Maslov scale $\delta(V) = H(\Delta_V(2))$ of every finite configuration $V$ on any given spectral $D$-flat $\mathbb{R}^D$, and then record the isometric Hilbert-space extension conditional on \cite[Theorem~1.2]{EGT}.

\begin{definition}[Normalized Gaussian mean width]\label{def:mean-width}
For any nonempty compact convex body $K \subset \mathbb{R}^D$ with support function $s_K(u) := \max_{x\in K}\langle u, x\rangle$, its \emph{normalized Gaussian mean width} is
\[
  W(K) \;:=\; \sqrt{2\pi}\,\mathbb{E}_{G \sim \mathcal{N}(0, I_D)}\bigl[s_K(G)\bigr] \;=\; \sqrt{2\pi}\,\mathbb{E}\lVert G\rVert\int_{\mathbb{S}^{D-1}} s_K(u)\,d\sigma_D(u),
\]
where $\sigma_D$ is the rotation-invariant probability measure on $\mathbb{S}^{D-1}$.
\end{definition}

\begin{example}[Mean width of a single point]\label{ex:mw-point}
For a singleton $K = \{x_0\} \subset \mathbb{R}^D$, linearity $s_{\{x_0\}}(G) = \langle G, x_0\rangle$ gives $\mathbb{E}[s_{\{x_0\}}(G)] = 0$ and hence $W(\{x_0\}) = 0$, matching the tropical scale $\delta(\{x_0\}) = 0$ of Example~\ref{ex:price-singleton}.
\end{example}

\begin{example}[Mean width of segments and planar convex polygons]\label{ex:mw-segment}
For a segment $K = [a, b] \subset \mathbb{R}^D$, rotational invariance reduces $s_{[a,b]}(G) - \langle G, a\rangle = \max\{0, \langle G, b - a\rangle\}$ to the positive part of a centered normal variable of variance $\lVert b - a\rVert^2$ and mean $\lVert b - a\rVert/\sqrt{2\pi}$, giving $W([a, b]) = \lVert b - a\rVert$, which matches $\delta(\{a,b\}) = \lVert b - a\rVert$ in Example~\ref{ex:price-pair}. For a planar convex polygon $P \subset \mathbb{R}^2$ with boundary edges $e$, every $1$-dimensional projection covers the interval of width $s_P(u) + s_P(-u) = \frac{1}{2}\sum_e \lvert\langle u, e\rangle\rvert$ twice; integrating against $\int_{\mathbb{S}^1} \lvert\langle u, e\rangle\rvert\,d\sigma_2(u) = \frac{2}{\pi}\lVert e\rVert$ with $\mathbb{E}\lVert G\rVert = \sqrt{\pi/2}$ yields $W(P) = \frac{1}{2}\per(P)$.
\end{example}

\begin{proposition}[Intersecting submodular cost of copying a shared label {\cite[Proposition~5.2]{EGT}}]\label{prop:submod}
Let $I$ be a finite nonempty set of sites in a spectral space, and let $T$ carry a common $q$-valued basis label $h \in \{0,\dots,q-1\}$ across all $s \in I$. Appending one more copy of $h$ at $z \notin I$ to form $T'$ obeys
\[
  H(T') \;\le\; H(T) + \bigl(\delta(I \cup \{z\}) - \delta(I)\bigr)\log_2 q, \qquad \delta(A) := H(\Delta_A(2)).
\]
Consequently, $\delta$ satisfies \emph{intersecting submodularity} $\delta(A \cup B) + \delta(A \cap B) \le \delta(A) + \delta(B)$ whenever $A \cap B \neq \emptyset$---a hypothesis that cannot be dropped since disjoint singletons obey $\delta(\{u\}) = \delta(\{v\}) = 0 < d(u, v) = \delta(\{u, v\})$---making $\delta$ a submodular diversity \cite{BT12}.
\end{proposition}
\begin{proof}
For $\lvert I\rvert = 1$, $\delta(I) = 0$ and a single edge $E_{Iz}(q)$ suffices. Let $I = \{1,\dots,r\}$ with $r \ge 2$; by Proposition~\ref{prop:field-ext} we may assume $k = \overline{k}$. Starting from $T \otimes \Delta_{I\cup\{z\}}(L)$ with $L = 2r(q-1)+1$, adjoin local indices $v_1,\dots,v_r \in [0,q-1]$ on $I$ and $g \in [0,q-1]$ at $z$, and use the $L$ shared evaluation points to extract $[t^{r(q-1)}]$ from $t^{q-1-h+(r-1)v_1}\cdot \prod_{j=2}^r t^{q-1-v_j}\cdot t^g$ by Lagrange interpolation, restricting onto $g = h + \sum_{j=2}^r v_j - (r-1)v_1$. Substituting this relation into $gh$ yields $(g - h)^2 = g^2 - h^2 - 2\sum_{j=2}^r h v_j + 2(r - 1)h v_1 \ge 0$; because the shared index $h$ is available locally at every site of $I$, each summand is a purely site-local integer weight, so local $\varepsilon$-scaling degeneration as $\varepsilon \to 0$ isolates $g = h$. On $g = h$, $\sum_{j=2}^r v_j = (r-1)v_1$, so a second local-weight degeneration using $\sum_{j=2}^r (v_j - v_1)^2 = \sum_{j=2}^r v_j^2 - (r-1)v_1^2 \ge 0$ forces $v_1 = \dots = v_r$, yielding $T' \otimes \Delta_I(q)$. Lemma~\ref{lem:degeneration} gives $H(T') + \delta(I)\log_2 q \le H(T) + \delta(I\cup\{z\})\log_2 L$, and replacing $(T, q)$ by $(T^{\otimes m}, q^m)$ as $m \to \infty$ removes $2r$.
\end{proof}

\begin{theorem}[Mean-width uniqueness law on spectral flats {\cite[Theorem~5.3]{EGT}}]\label{thm:mean-width}
On every spectral $D$-flat $\mathbb{R}^D$, $\delta(V) = W(\conv(V))$ and $H(\Delta_V(q)) = W(\conv(V))\log_2 q$ for every finite nonempty $V \subset \mathbb{R}^D$ and $q \ge 1$.
\end{theorem}
\begin{proof}[Proof; flat homogenization delegated to {\cite[Lemma~5.1 and end of proof of Theorem~5.3]{EGT}}]
For any nonzero $T$, placement $x \in (\mathbb{R}^D)^r$, and shift $v \in \mathbb{R}^D$, Proposition~\ref{prop:convexity}(2) makes $t \mapsto H(T; x + t(v,\dots,v))$ convex on $\mathbb{R}$, while spanning-tree contraction keeps it bounded in $[0, B_x\log_2 R(T)]$ independently of $t$; every bounded convex function on $\mathbb{R}$ is constant, proving translation invariance alongside joint convexity and vanishing at $(0,\dots,0)$. As proved in \cite[Lemma~5.1 and end of proof of Theorem~5.3]{EGT}, the directional scaling limits $H_0(T;x) = \lim_{t\downarrow 0} H(T;tx)/t$ and $H_\infty(T;x) = \lim_{t\to\infty} H(T;tx)/t$ define positively homogeneous flat sections satisfying $H_0 \le H \le H_\infty$, reducing $\delta(V) = W(\conv(V))$ to homogeneous sections where $\delta(tV) = t\delta(V)$. Convexity in an added leg $z \in \conv(V)$ shows $\delta(V) = \delta(\conv(V))$, and midpoint placement gives Minkowski subadditivity $\delta(K + L) \le \delta(K) + \delta(L)$ and Hausdorff continuity.
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item \emph{Segments:} Iterating Proposition~\ref{prop:submod} along $\bigcup_{j=0}^m (V + jv)$ gives $m\lVert v\rVert \le \delta(K + [0, mv]) \le \delta(K) + m(\delta(K + [0, v]) - \delta(K))$, forcing $\delta(K + [0, v]) = \delta(K) + \lVert v\rVert$ as $m \to \infty$.
\item \emph{Triangles:} On a triangle $T = \{a,b,c\}$---possibly degenerate---with oriented edges $e_1+e_2+e_3=0$, take $E_{ab}(n)\otimes E_{bc}(n)\otimes E_{ca}(n)$ with labels $i,j,k \in [n]$ and a Behrend 3-AP-free set $B \subset [\lfloor n/3\rfloor]$ of size $n^{1-o(1)}$ \cite{Beh46}. Locally restricting to $j-i \in B$, $k-j \in B$, and $k-i \in 2B$ forces $j-i = k-j$, isolating $n^{2-o(1)}$ shared triples and giving $2\delta(T) \le \per(T) = 2W(T)$, and likewise $\delta(-T) \le W(T)$. Conversely, up to translation $T + (-T)$ is the zonotope $[0,e_1]+[0,e_2]+[0,e_3]$ of segment length sum $2W(T)$, so segment additivity and Minkowski subadditivity yield $\delta(K) + 2W(T) = \delta(K + T + (-T)) \le \delta(K + T) + \delta(-T) \le \delta(K) + 2W(T)$, forcing $\delta(K + T) = \delta(K) + W(T)$ and $\delta(T) = W(T)$.
\item \emph{General polytopes:} Linear combinations of support functions of triangles---allowing degenerate segments and points---are uniformly dense in $C(\mathbb{S}^{D-1})$, as follows from Schneider's triangle-body approximation \cite{Sch96} and is proved directly via signed spherical measures in \cite[Lemma~5.4, p.~26]{EGT}. Approximating $s_K = s_{P_+} - s_{P_-} + O(\varepsilon)$ by Minkowski sums $P_\pm$ of triangles gives $d_{\mathrm{Haus}}(K + P_-, P_+) \le \varepsilon$, so triangle additivity $\delta(K) + W(P_-) = W(P_+) + O(\varepsilon)$ yields $\delta(K) = W(K)$ as $\varepsilon \downarrow 0$.\qedhere
\end{enumerate}
\end{proof}

While Proposition~\ref{prop:functoriality}(2) already yields plain global sections on any real Hilbert space $\mathcal{K}$ once finite-dimensional flats exist, averaging over high-dimensional Gaussian embeddings upgrades those sections to full $\mathrm{Isom}(\mathcal{K})$-invariance and bounded-operator monotonicity:

\begin{theorem}[Conditional isometry-invariant Hilbert extension {\cite[Theorem~6.1 and \S6, pp.~28--29]{EGT}}]\label{thm:hilbert}
Assume that spectral $N$-flats exist over $k$ for every $N \ge 1$---as asserted in \cite[Theorem~1.2]{EGT}. Then every real Hilbert space $\mathcal{K}$ admits a global section $H \in \Gamma(\mathcal{C}_{\mathcal{K}}, \Price_{\mathcal{K}})$ such that $H(\Delta_S(q)) = W(\conv(S))\log_2 q$ for all $S \in \mathcal{C}_{\mathcal{K}}$, and for every nonzero tensor $T$, $x \mapsto H(T; x)$ is a positively homogeneous $\mathrm{Isom}(\mathcal{K})$-invariant convex seminorm modulo common translation satisfying $H(T; Lx) \le \lVert L\rVert\, H(T; x)$ for every bounded linear operator $L : \mathcal{K} \to \mathcal{K}$.
\end{theorem}
\begin{proof}[Proof sketch; following {\cite[Section~6, pp.~28--29]{EGT}}]
Equip each $\mathbb{R}^N$ with a positively homogeneous translation-invariant flat section $H_N$ \cite[Lemma~5.1]{EGT}. On any finite-dimensional subspace $E \subset \mathcal{K}$, send $E \to \mathbb{R}^N$ via a scaled standard Gaussian matrix $A = G/\sqrt{N}$. By \eqref{eq:transport}, $G \mapsto H_N(T; Ax)$ is $O(N^{-1/2})$-Lipschitz, so Gaussian concentration makes $H_N(T; Ax)$ concentrate with variance $O(N^{-1})$ around its $\mathrm{O}(E)$-invariant mean while the isometric polar factor $J = A(A^*A)^{-1/2} : E \hookrightarrow \mathbb{R}^N$ satisfies $\lVert J - A\rVert \to 0$ with high probability. For any finite set of congruent placement comparisons on $E$ and tolerance $\varepsilon > 0$, a finite union bound produces at large $N$ a single isometric embedding $J$ satisfying all comparisons simultaneously within $\varepsilon$; indexing a net in the compact valuation product by finite subspaces, finite comparison families, and $\varepsilon \downarrow 0$ yields a positively homogeneous $\mathrm{Isom}(\mathcal{K})$-invariant global section $H$ \cite[Section~6, pp.~28--29]{EGT}. Finally, singular-value decomposition on the finite span of $x$ expresses any linear contraction $\lVert L_0\rVert \le 1$ as a convex combination of orthogonal maps, giving $H(T; L_0 x) \le H(T; x)$ and hence $H(T; Lx) \le \lVert L\rVert\, H(T; x)$ by positive homogeneity.
\end{proof}

\section{Rigidity, Extension Obstructions, and Zero Loci of Spectral Functionals}\label{sec:cat-consequences}

Sections~\ref{sec:presheaf}--\ref{sec:hilbert} established that on any spectral $D$-flat, two-party identity edges evaluate to Euclidean distance $\lVert u - v\rVert_2$ and multi-party shared labels $\Delta_V(q)$ evaluate uniquely to $W(\conv(V))\log_2 q$. This raises a central question that requires none of \cite[Sections~7--16]{EGT}:
\begin{quote}
\emph{Once two-party edge distances and shared-label Gaussian mean widths are prescribed, how far are logarithmic spectral functionals $H(T; x)$ of general placed tensors determined, and when do directional averages or compatible local sections fail to extend?}
\end{quote}
Below we answer four aspects of this question. First, using the $\hbar = 0$ singleton fiber to pull back $1$-dimensional sections along $1$-Lipschitz projections, we show that spherical Radon--Crofton averaging reproduces all Euclidean edge lengths and shared-label mean widths yet strictly fails $\oplus_\hbar$-additivity on every non-collinear triangle (\S\ref{sec:subsec-radon}). Second, we prove that collinear triples admit a unique spectral functional over every field via Harder--Narasimhan filtrations \cite{ALP26}---with quantitative off-geodesic Lipschitz stability and polynomial-time approximation for binary rational distances---whereas single-leg convexity excludes the $\ell_1$ cycle $C_4$ across all scales and rules out interior extension on $\mathbb{R}^d$ for $d \ge 2$ on a planar $4$-point Soddy configuration over every field (\S\ref{sec:subsec-cech}). Third, we prove via multilinear polynomial factorization that the exact zero locus of $H(T; x)$ and a minimum-spanning-tree upper bound are independent of the global section over every field (\S\ref{sec:subsec-zero}). Throughout, the presheaf language provides the $\hbar = 0$ pullback domain for non-injective projections and the restriction/matching framework for local-to-global obstructions, while the proofs themselves combine log-sum-exp convexity, quiver filtrations, single-leg Clifford--CAR convexity, and elementary commutative algebra.

\subsection{Non-expansive pullbacks and failure of spherical Radon--Crofton averaging}\label{sec:subsec-radon}

Because linear projections $\xi_u = \langle u, \cdot\rangle : \mathbb{R}^D \to \mathbb{R}$ are $1$-Lipschitz rather than isometric and collapse orthogonal hyperplanes to single points, averaging $1$-dimensional flats over $\mathbb{S}^{D-1}$ first requires extending presheaf pullback from $\MetIso$ to $\MetOne$:

\begin{definition}[Epi--mono tensor pushforward and the $1$-Lipschitz sub-metric presheaf $\Price^{\le}_M$]\label{def:subprice}
Let $\FinSet_{\neq\emptyset}$ be the category of all finite nonempty sets and all maps $f : I \to S$, and let $\MetOne$ be the category of metric spaces and $1$-Lipschitz maps $f : (M, d_M) \to (N, d_N)$ satisfying $d_N(f(u), f(v)) \le d_M(u, v)$. For any morphism $f : I \to S$ in $\FinSet_{\neq\emptyset}$ and any $I$-tensor $T \in \bigotimes_{i\in I} W_i$ over $k$, set $V_s(f) := \bigotimes_{i \in f^{-1}(s)} W_i$ for each $s \in S$, interpreting the empty tensor product over $f^{-1}(s) = \emptyset$ as $k^1$, and define the \emph{grouped-leg pushforward} $f_*([T]) \in \mathcal{T}_k(S)$ as the mutual-restriction class of $T$ viewed in $\bigotimes_{s\in S} V_s(f)$. For any metric space $(M, d_M)$, define its \emph{sub-metric spectral presheaf} $\Price^{\le}_M : \mathcal{C}_M^{\mathrm{op}} \to \CHaus$ by assigning to each $S \in \mathcal{C}_M$ the fiber
\[
  \Price^{\le}_M(S) \;:=\; \Bigl\{\, H_S \in \bigcup_{\hbar \ge 0} \mathrm{Hom}_{\PreSemi}\bigl(\mathcal{T}_k(S),\, \mathbb{R}_\hbar\bigr) \;\Big|\; H_S(E_{uv}(2)) \le d_M(u, v)\ (\forall u \neq v \in S) \,\Bigr\},
\]
equipped with the pointwise-convergence subspace topology inside $\prod_{T \in \mathcal{T}_k(S)\setminus\{0\}} [0, B_S\log_2 R(T)]$ via $H_S(0) = -\infty$ and restriction maps $\mathrm{res}_{S,I}(H_S) := H_S \circ i_{I,S,*}$ as in Definition~\ref{def:price-presheaf}; for $M = \emptyset$, $\mathcal{C}_\emptyset = \emptyset$ and $\Gamma(\mathcal{C}_\emptyset, \Price^{\le}_\emptyset)$ is the one-point space.
\end{definition}

\begin{example}[Tropical zero section via constant collapse $M \to \{*\}$]\label{ex:subprice-zero}
For any metric space $(M, d_M)$ and any $S \in \mathcal{C}_M$, applying $c_{S,*}$ along the constant map $c_S : S \twoheadrightarrow \{*\}$ merges all factors of an $S$-tensor into a single vector over $\{*\}$, and precomposing with the unique $\hbar = 0$ morphism of Example~\ref{ex:price-singleton} yields the tropical zero functional $0_S \in \mathrm{Hom}_{\PreSemi}(\mathcal{T}_k(S), \mathbb{R}_0)$ sending $0 \mapsto -\infty$ and every nonzero $S$-tensor to $0$; because $0_S(E_{uv}(2)) = 0 \le d_M(u, v)$, the family $0_M := (0_S)_{S \in \mathcal{C}_M}$ always belongs to $\Gamma(\mathcal{C}_M, \Price^{\le}_M)$ even when $\Gamma(\mathcal{C}_M, \Price_M)$ is empty.
\end{example}

\begin{theorem}[Preparatory $\MetOne^{\mathrm{op}}$-pullback and failure of spherical Radon--Crofton averaging]\label{thm:met1-radon}
Fix any base field $k$.
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item \textbf{Preparatory $\MetOne^{\mathrm{op}}$-pullback:} Grouped-leg pushforward satisfies $(g \circ f)_* = g_* \circ f_*$ on $\FinSet_{\neq\emptyset}$. Factoring $f = i_{f(I),S} \circ q$ into a surjection $q : I \twoheadrightarrow f(I)$ and an inclusion $i_{f(I),S} : f(I) \hookrightarrow S$, the surjection induces a $\PreSemi$-morphism $q_* : \mathcal{T}_k(I) \to \mathcal{T}_k(f(I))$ preserving Maslov scale while $i_{f(I),S}$ shifts scale via Lemma~\ref{lem:subset-norm}, so $f^*(H_S) := H_S \circ f_* \in \mathrm{Hom}_{\PreSemi}(\mathcal{T}_k(I), \mathbb{R}_{\delta(f(I))})$ at scale $\delta(f(I)) := H_S(\Delta_{f(I)}(2)) \ge 0$. Each fiber $\Price^{\le}_M(S)$ is a nonempty compact Hausdorff space pointed at $0_S$, and $(f^* H)_S := H_{f(S)} \circ (f|_S)_*$ defines a contravariant functor $\MetOne^{\mathrm{op}} \to \CHaus_*$.
\item \textbf{Spherical Radon--Crofton average of $1$-flats and strict failure of $\oplus_\hbar$-additivity:} Fix $D \ge 2$, any spectral $1$-flat $H_{\mathbb{R}} \in \Gamma(\mathcal{C}_{\mathbb{R}}, \Price_{\mathbb{R}, k})$ from Proposition~\ref{prop:1d-flabby}(2), and $c_D := \sqrt{\pi/2}\,\mathbb{E}_{G\sim\mathcal{N}(0,I_D)}\lVert G\rVert$. Averaging the $\MetOne$-pullbacks $\xi_u^* H_{\mathbb{R}} \in \Gamma(\mathcal{C}_{\mathbb{R}^D}, \Price^{\le}_{\mathbb{R}^D})$ across unit linear projections $\xi_u = \langle u, \cdot\rangle : \mathbb{R}^D \to \mathbb{R}$ for $u \in \mathbb{S}^{D-1}$,
\begin{equation}\label{eq:radon-kan}
  H^{\mathrm{Rad}}_{\mathbb{R}^D}(T; x) \;:=\; c_D \int_{\mathbb{S}^{D-1}} (\xi_u^* H_{\mathbb{R}})(T; x)\,d\sigma_D(u),
\end{equation}
yields a restriction-monotone, $\otimes$-additive, $\mathrm{Isom}(\mathbb{R}^D)$-invariant, jointly convex functional satisfying $H^{\mathrm{Rad}}_{\mathbb{R}^D}(E_{vw}(q)) = \lVert v - w\rVert_2\log_2 q$ for all $v \neq w \in \mathbb{R}^D$ and $H^{\mathrm{Rad}}_{\mathbb{R}^D}(\Delta_V(q)) = W(\conv(V))\log_2 q$ for all $V \in \mathcal{C}_{\mathbb{R}^D}$ and $q \ge 1$. Nevertheless, on every $S \in \mathcal{C}_{\mathbb{R}^D}$ at scale $\hbar_S := W(\conv(S))$, $H^{\mathrm{Rad}}_S := H^{\mathrm{Rad}}_{\mathbb{R}^D}|_S$ is only $\oplus_{\hbar_S}$-superadditive,
\begin{equation}\label{eq:radon-superadd}
  H^{\mathrm{Rad}}_S(X \oplus_S Y) \;\ge\; H^{\mathrm{Rad}}_S(X) \;\oplus_{\hbar_S}\; H^{\mathrm{Rad}}_S(Y),
\end{equation}
with \textbf{strict inequality} $>$ on $E_{ab}(2) \oplus_S E_{ac}(2)$ for every non-collinear triple $S = \{a, b, c\} \subset \mathbb{R}^D$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof (using {\cite[Theorem~4.3]{Zho26}} in part~2)]
(1) Site-local tensoring of restriction maps shows that $T \le T'$ implies $f_*(T) \le f_*(T')$, while canonical associativity and unit isomorphisms identify $\bigotimes_{s\in g^{-1}(u)}\bigotimes_{i\in f^{-1}(s)} W_i$ with $\bigotimes_{i\in (g\circ f)^{-1}(u)} W_i$ at each site $u$, giving $(g \circ f)_* = g_* \circ f_*$. When $q : I \twoheadrightarrow J$ is surjective, every fiber $q^{-1}(s)$ is nonempty, so deleting off-diagonal cross-blocks at each $s \in J$ as in Definition~\ref{def:placement} yields $q_*(X \oplus_I Y) = q_*(X) \oplus_J q_*(Y)$ alongside $q_*(0) = 0$, $q_*(1_I) = 1_J$, and $q_*(X \otimes Y) = q_*(X) \otimes q_*(Y)$, proving $q_* \in \mathrm{Mor}(\PreSemi)$. Factoring an arbitrary $f : I \to S$ as $i_{f(I),S} \circ q$ and applying Lemma~\ref{lem:subset-norm} to $i_{f(I),S}$ exhibits $f^*(H_S) = (H_S \circ i_{f(I),S,*}) \circ q_*$ as a $\PreSemi$-morphism $\mathcal{T}_k(I) \to \mathbb{R}_{\delta(f(I))}$.

For each $S \in \mathcal{C}_M$, spanning-tree contraction keeps the scale $\hbar = H_S(\Delta_S(2))$ within $[0, B_S]$. Inside the compact product $\prod_{T \neq 0} [0, B_S\log_2 R(T)]$, the sandwich $\max(a,b) \le \hbar\log_2(2^{a/\hbar} + 2^{b/\hbar}) \le \max(a,b) + \hbar$ makes $(a, b, \hbar) \mapsto a \oplus_\hbar b$ jointly continuous on $[0, \infty)^2 \times [0, B_S]$ down to $a \oplus_0 b = \max(a, b)$, realizing $\Price^{\le}_M(S)$ as a closed subspace containing $0_S$. Given $f \in \mathrm{Hom}_{\MetOne}(M, N)$ and distinct $u \neq v \in S$, $(f|_S)_*(E_{uv}(2))$ is $E_{f(u)f(v)}(2)$ when $f(u) \neq f(v)$ and a nonzero $1$-site vector at $\{f(u)\}$ when $f(u) = f(v)$, so $(f^* H)_S(E_{uv}(2)) \le d_N(f(u), f(v)) \le d_M(u, v)$, and $(g \circ f)^* = f^* \circ g^*$ follows from $(g \circ f)_* = g_* \circ f_*$.

(2) By \eqref{eq:transport}, for any nonzero representative $S$-tensor $T$ of local dimensions $(d_s)_{s\in S}$, the integrand $u \mapsto (\xi_u^* H_{\mathbb{R}})(T) = H_{\mathbb{R}}(T; (\langle u, s\rangle)_{s\in S})$ is globally Lipschitz on $\mathbb{S}^{D-1}$ with constant $\sum_{s\in S}\lVert s\rVert_2\log_2 d_s$, hence continuous across the degenerate hyperplanes $\{\diam(\xi_u(S)) = 0\}$. Restriction monotonicity and $+$-additivity on $\otimes$ integrate directly from $\xi_u^* H_{\mathbb{R}}$, orthogonal invariance follows from $\mathrm{O}(D)$-invariance of $\sigma_D$, joint convexity follows from Proposition~\ref{prop:convexity}(2), and translation invariance of $H^{\mathrm{Rad}}_{\mathbb{R}^D}$ follows from translation invariance of $H_{\mathbb{R}}$---which holds because $1$-flat uniqueness \cite[Theorem~4.3]{Zho26} forces every translation pullback of $H_{\mathbb{R}}$ to coincide with $H_{\mathbb{R}}$, and independently by bounded convexity as in Theorem~\ref{thm:mean-width}. Neither joint convexity nor translation invariance is needed for the remaining claims: writing $G = \lVert G\rVert U$ for $G \sim \mathcal{N}(0, I_D)$ with $U \sim \sigma_D$ independent of $\lVert G\rVert$ yields $\sqrt{2/\pi} = \mathbb{E}\lvert\langle G, e_1\rangle\rvert = \mathbb{E}\lVert G\rVert\int_{\mathbb{S}^{D-1}}\lvert\langle u, e_1\rangle\rvert\,d\sigma_D(u)$, whence $c_D\int_{\mathbb{S}^{D-1}}\lvert\langle u, v - w\rangle\rvert\,d\sigma_D(u) = \lVert v - w\rVert_2$ and $H^{\mathrm{Rad}}_{\mathbb{R}^D}(E_{vw}(q)) = \lVert v - w\rVert_2\log_2 q$, while Proposition~\ref{prop:1d-flabby}(2) and central symmetry $-u \sim u$ give $c_D\int_{\mathbb{S}^{D-1}}(s_K(u)+s_K(-u))\,d\sigma_D(u) = W(K)$ for $K = \conv(V)$.

Finally, \eqref{eq:radon-superadd} is immediate if $X = 0$, $Y = 0$, or $\lvert S\rvert = 1$. Assume $\lvert S\rvert \ge 2$ and $X, Y \neq 0$, so $\hbar_S = W(\conv(S)) > 0$ and $\delta_u := \diam(\xi_u(S)) > 0$ outside a finite union of hyperplanes of $\sigma_D$-measure zero, making $d\nu(u) := (c_D\delta_u / \hbar_S)\,d\sigma_D(u)$ a probability measure on $\Omega_S := \{u \in \mathbb{S}^{D-1} : \delta_u > 0\}$. Put $\alpha_u := (\xi_u^* H_{\mathbb{R}})(X)/\delta_u$, $\beta_u := (\xi_u^* H_{\mathbb{R}})(Y)/\delta_u$, $t_u := \beta_u - \alpha_u$, and $\psi(t) := \log_2(1 + 2^t)$. Writing $\log_2(2^{\alpha_u} + 2^{\beta_u}) = \alpha_u + \psi(t_u)$ yields
\[
  \frac{H^{\mathrm{Rad}}_S(X \oplus_S Y) - \bigl(H^{\mathrm{Rad}}_S(X) \oplus_{\hbar_S} H^{\mathrm{Rad}}_S(Y)\bigr)}{\hbar_S} \;=\; \int_{\Omega_S} \psi(t_u)\,d\nu(u) \;-\; \psi\!\left(\int_{\Omega_S} t_u\,d\nu(u)\right) \;\ge\; 0
\]
by Jensen's inequality for $\psi$, whose second derivative $\psi''(t) = (\ln 2)\,2^t/(1 + 2^t)^2 > 0$ is strictly positive on $\mathbb{R}$, so equality holds if and only if $t_u$ is $\nu$-almost everywhere constant. When $S = \{a, b, c\} \subset \mathbb{R}^D$ is non-collinear, pick unit vectors $u_1, u_2 \in \mathrm{span}(b-a, c-a) \cap \mathbb{S}^{D-1}$ with $\langle u_1, c - a\rangle = 0 \neq \langle u_1, b - a\rangle$ and $\langle u_2, b - a\rangle = 0 \neq \langle u_2, c - a\rangle$. At these two directions $\delta_{u_1}, \delta_{u_2} > 0$, and for $X = E_{ab}(2)$ and $Y = E_{ac}(2)$ one has $t_{u_1} = -1$ and $t_{u_2} = +1$; by continuity of $u \mapsto t_u$ on $\Omega_S$, there exist open neighborhoods $U_1 \ni u_1$ and $U_2 \ni u_2$ in $\Omega_S$ of positive $\nu$-measure on which $t_u < -1/2$ and $t_u > +1/2$, respectively, preventing $t_u$ from being $\nu$-almost everywhere constant and forcing strict inequality in \eqref{eq:radon-superadd}.
\end{proof}

\begin{example}[Quantitative Radon--Crofton direct-sum gap on the right isosceles triangle]\label{ex:radon-num}
Take $S = \{a, b, c\} \subset \mathbb{R}^2$ with $a = (0, 0)$, $b = (1, 0)$, $c = (0, 1)$, $X = E_{ab}(2)$, and $Y = E_{ac}(2)$, so $\hbar_S = W(\conv(S)) = 1 + 1/\sqrt{2} \approx 2.707107$ and $c_2 = \pi/2$. Parameterizing $u = (\cos\theta, \sin\theta)$ with projected diameter $d_\theta := \max(0, \cos\theta, \sin\theta) - \min(0, \cos\theta, \sin\theta)$ and periodicity $\pi$, \eqref{eq:radon-kan} reproduces $H^{\mathrm{Rad}}_S(X) = H^{\mathrm{Rad}}_S(Y) = 1$ and $\frac{1}{2}\int_0^\pi d_\theta\,d\theta = 1 + 1/\sqrt{2}$, yet evaluates the direct sum to
\begin{align*}
  H^{\mathrm{Rad}}_S(X \oplus_S Y) &\;=\; \frac{1}{2}\int_0^\pi d_\theta\,\log_2\!\left(2^{\lvert\cos\theta\rvert/d_\theta} + 2^{\lvert\sin\theta\rvert/d_\theta}\right)d\theta \;\approx\; 2.753531 \\
  &\;>\; 2 + \frac{1}{\sqrt{2}} \;\approx\; 2.707107 \;=\; 1 \oplus_{\hbar_S} 1,
\end{align*}
exhibiting an explicit $\oplus_{\hbar_S}$-additivity excess of approximately $0.046424$.
\end{example}

\subsection{Collinear \texorpdfstring{$3$}{3}-site rigidity, \texorpdfstring{$C_4$}{C4} gluing failure, and planar Soddy interior non-extension}\label{sec:subsec-cech}

\begin{definition}[Truncated $n$-skeleton covers, \v{C}ech matching spaces, and interior extension]\label{def:cech}
For any metric space $(M, d)$, field $k$, integer $n \ge 1$, and $S \in \mathcal{C}_M$, let $\mathcal{U}_{\le n}(S) := \{U \subseteq S : 1 \le \lvert U\rvert \le \min(n, \lvert S\rvert)\}$ be the $n$-skeleton subposet of $\mathcal{C}_M$, define the compact Hausdorff \emph{\v{C}ech matching space}
\[
  \mathrm{Match}\bigl(\mathcal{U}_{\le n}(S),\, \Price_{M, k}\bigr) \;:=\; \varprojlim_{U \in \mathcal{U}_{\le n}(S)} \Price_{M, k}(U),
\]
and let $\eta^{(n)}_S : \Price_{M, k}(S) \to \mathrm{Match}(\mathcal{U}_{\le n}(S), \Price_{M, k})$, $H_S \mapsto (\mathrm{res}_{S,U}(H_S))_{U \in \mathcal{U}_{\le n}(S)}$, be the continuous \v{C}ech comparison map. We say $\Price_{M, k}$ satisfies \emph{\v{C}ech $n$-gluing} on $S$ when $\eta^{(n)}_S$ is surjective. On $\mathbb{R}^d$, we call $\Price_{\mathbb{R}^d, k}$ \emph{interior-flabby} if the interior restriction map $\mathrm{res}_{S\cup\{p\},\, S} : \Price_{\mathbb{R}^d, k}(S \cup \{p\}) \to \Price_{\mathbb{R}^d, k}(S)$ is surjective for every $S \in \mathcal{C}_{\mathbb{R}^d}$ with $\lvert S\rvert \ge 2$ and every $p \in \conv(S) \setminus S$.
\end{definition}

\begin{example}[Universal singleton matching space on $2$-skeleton covers]\label{ex:cech-two}
For every metric space $(M, d)$, every field $k$, and every $S \in \mathcal{C}_M$, Example~\ref{ex:price-pair} makes every fiber $\Price_{M, k}(U)$ with $1 \le \lvert U\rvert \le 2$ a singleton whose restrictions along $1$-point overlaps $\{u, v\} \cap \{v, w\} = \{v\}$ automatically coincide at the unique $\hbar = 0$ tropical functional of Example~\ref{ex:tropical-singleton}, reducing $\mathrm{Match}(\mathcal{U}_{\le 2}(S), \Price_{M, k})$ to a one-point space.
\end{example}

\begin{theorem}[Collinear $3$-site uniqueness, single-leg $C_4$ exclusion, and planar Soddy non-flabbiness]\label{thm:sheaf-descent}
Over every base field $k$ and without assuming \cite[Theorem~1.2]{EGT}:
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item \textbf{Collinear $3$-site uniqueness and off-geodesic stability {\cite{ALP26}}; cf.\ {\cite[Theorem~4.3]{Zho26}}:} Let $(M, d)$ be any metric space and $S = \{a, b, c\} \subset M$ any $3$-point subset satisfying $d(a, c) = d(a, b) + d(b, c)$. Then $\Price_{M, k}(S)$ is a \textbf{singleton}, so $\eta^{(2)}_S$ is a homeomorphism. Viewing any nonzero $3$-site tensor $T \in V_a \otimes V_b \otimes V_c$ via $V_b^*$ as a linear matrix space in $\mathrm{Hom}_k(V_a^*, V_c)$ and letting $\{(n_u, m_u)\}_{u=1}^r$ be the dimension data of its Kronecker-quiver Harder--Narasimhan filtration over $k$ \cite[Theorem~1.2]{ALP26}, the unique element $H_S \in \Price_{M, k}(S)$ is given by
\begin{equation}\label{eq:hn-formula}
  H_{\{a,b,c\}}(T) \;=\; d(a, c)\,\log_2\!\Biggl(\sum_{u=1}^r n_u^{d(a,b)/d(a,c)}\, m_u^{d(b,c)/d(a,c)}\Biggr).
\end{equation}
On any spectral space $X$ over $k$, every nonzero collinear $3$-site evaluation $H(T; (a,b,c))$ equals \eqref{eq:hn-formula}, and displacing $b$ to distance $r$ from a geodesic point on $[a, c]$ alters $H(T; (a,b,c))$ across any two global sections by at most $2r\log_2(\dim_k V_b)$.
\item \textbf{All-scale exclusion of the $\ell_1$ cycle $C_4$ via single-leg convexity:} On the $4$-point metric cycle $C_4 := \{(\pm \frac{1}{2}, \pm \frac{1}{2})\} \subset (\mathbb{R}^2, \lVert\cdot\rVert_1)$, adjacent vertices have $\ell_1$-distance $1$ and opposite vertices have $\ell_1$-distance $2$. Every proper nonempty subset $U \subsetneq C_4$ embeds isometrically into $\mathbb{R}$, so Proposition~\ref{prop:1d-flabby}(2) makes $\mathrm{Match}(\mathcal{U}_{\le 3}(C_4), \Price_{C_4, k})$ nonempty and part~(1) reduces it to a unique compatible $3$-site matching family, whereas single-leg convexity Proposition~\ref{prop:convexity}(1) alone forces $\Price_{C_4, k}(C_4) = \emptyset$ across \textbf{all} candidate scales $\hbar \in [2, 3]$. Thus $\Price_{M, k}$ fails \v{C}ech $3$-gluing---a metric counterpart to local-to-global extension obstructions in presheaf models \cite{AB11}, and strengthening the diagonal-saturated exclusion of \cite[Proposition~4.22]{Zho26}.
\item \textbf{Planar Soddy configuration and failure of interior extension for $d \ge 2$:} Let $d \ge 2$, embed $\mathbb{R}^2 \hookrightarrow \mathbb{R}^d$ in the first two coordinates, put $S_{\mathrm{Soddy}} := \{v_0, v_1, v_2, v_3\} \subset \mathbb{R}^2$ with $v_0 = (0, 0)$, $v_1 = (-1, 1/\sqrt{3})$, $v_2 = (1, 1/\sqrt{3})$, and $v_3 = (0, -2/\sqrt{3})$, and let $m_{12} := (0, 1/\sqrt{3}) = \frac{1}{2}(v_1 + v_2) \in \conv(S_{\mathrm{Soddy}}) \setminus S_{\mathrm{Soddy}}$. The six Euclidean distances of $S_{\mathrm{Soddy}}$ equal the $4$-star tree sums $r_i + r_j$ with $r_1 = r_2 = r_3 = 1$ and inner Soddy radius $r_0 = \frac{2}{\sqrt{3}} - 1 > 0$. Over \textbf{every} field $k$, simultaneous-spectrum star-convexity \cite[Corollary~4.15]{VZ26} yields a section $H^{\mathrm{Soddy}}_k \in \Price_{\mathbb{R}^d, k}(S_{\mathrm{Soddy}})$---realized explicitly on all tensors when $k \subseteq \mathbb{C}$ by the singleton quantum functional of \cite[Theorem~1.1]{CVZ23}---satisfying
\[
  H^{\mathrm{Soddy}}_k\bigl(\Delta_U(q)\bigr) \;=\; \begin{cases} 0 & (\lvert U\rvert = 1),\\ \bigl(\sum_{v_i \in U} r_i\bigr)\log_2 q & (\lvert U\rvert \ge 2), \end{cases}
\]
which agrees with $W(\conv(U))\log_2 q$ on all $14$ proper nonempty subsets $U \subsetneq S_{\mathrm{Soddy}}$ while attaining $H^{\mathrm{Soddy}}_k(\Delta_{S_{\mathrm{Soddy}}}(2)) = 2 + \frac{2}{\sqrt{3}} > 3 = W(\conv(S_{\mathrm{Soddy}}))$ and lying outside the image of $\mathrm{res}_{S_{\mathrm{Soddy}}\cup\{m_{12}\},\, S_{\mathrm{Soddy}}}$. Consequently, unlike Proposition~\ref{prop:1d-flabby}(1), $\Price_{\mathbb{R}^d, k}$ is \textbf{not} interior-flabby for any $d \ge 2$ and any field $k$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof (using {\cite{ALP26}} in~1 and {\cite{CVZ23,VZ26}} in~3)]
(1) Since $a, b, c$ are distinct, we have $d(a, b) > 0$, $d(b, c) > 0$, and $d(a, c) = d(a, b) + d(b, c) > 0$. For any $H_S \in \Price_{M, k}(S)$, contracting $E_{ab}(2) \otimes E_{bc}(2) \ge \Delta_S(2)$ at $b$ and restricting $\Delta_S(2) \ge E_{ac}(2)$ give $d(a, c) \le H_S(\Delta_S(2)) \le d(a, b) + d(b, c) = d(a, c)$, fixing $\hbar = d(a, c)$. By Lemma~\ref{lem:subset-norm} and Example~\ref{ex:price-pair} on $\{a, c\}$, $H_S(E_{ac}(n)) = d(a, c)\log_2 n$ for all $n \ge 1$. Ordering the three modes as $(a, c, b)$ so that matrix-multiplication tensors $\langle E, H, L\rangle$ in \cite[Eq.~(2)]{ALP26} satisfy $\langle 1, n, 1\rangle = E_{ac}(n)$ and $\langle 2, 1, 1\rangle = E_{ab}(2)$, the multiplicative point $\phi := \Phi_{d(a,c)}^{-1} \circ H_S$ in $\Spec(\mathcal{T}_k(\{a, c, b\}))$ obeys $\phi(\langle 1, n, 1\rangle) = n$ for all $n \ge 1$. By boundary uniqueness \cite[Theorem~1.6 and Corollary~8.10]{ALP26}, $\phi$ equals Strassen's edge support functional $\zeta^{(\rho, 1-\rho, 0)}$ for some $\rho \in [0, 1]$; evaluating on $\langle 2, 1, 1\rangle = E_{ab}(2)$ fixes $\rho = d(a, b)/d(a, c)$ and $1 - \rho = d(b, c)/d(a, c)$. Conversely, Theorems~1.1--1.2 and Corollaries~8.7--8.8 of \cite{ALP26} establish over every field $k$ that $\zeta^{(\rho, 1-\rho, 0)}$ belongs to $\Spec(\mathcal{T}_k(\{a, c, b\}))$ and equals $\sum_{u=1}^r n_u^\rho m_u^{1-\rho}$, yielding \eqref{eq:hn-formula}---cf.\ \cite[Theorem~4.3 and Remark~4.4]{Zho26} for general collinear sets. If $b$ lies within distance $r$ of a geodesic point $b_0 \in [a, c]$, any two sections $H, H'$ agree at $(a, b_0, c)$ and each varies by at most $r\log_2(\dim_k V_b)$ between $b_0$ and $b$ by \eqref{eq:transport}.

(2) Order $C_4$ cyclically as $w_0 = (\frac{1}{2}, \frac{1}{2})$, $w_1 = (-\frac{1}{2}, \frac{1}{2})$, $w_2 = (-\frac{1}{2}, -\frac{1}{2})$, $w_3 = (\frac{1}{2}, -\frac{1}{2})$, so $d_1(w_i, w_{i+1}) = 1$ modulo $4$ and $d_1(w_0, w_2) = d_1(w_1, w_3) = 2$. Every proper nonempty $U \subsetneq C_4$ embeds isometrically into $\{0, 1, 2\} \subset \mathbb{R}$, so Proposition~\ref{prop:1d-flabby}(2) already yields compatible sections on $\mathcal{U}_{\le 3}(C_4)$ and part~(1) makes each $\Price_{C_4, k}(U)$ a singleton, giving $\lvert\mathrm{Match}(\mathcal{U}_{\le 3}(C_4), \Price_{C_4, k})\rvert = 1$. Suppose $H_{C_4} \in \Price_{C_4, k}(C_4)$ existed at any scale $\hbar$. Its subset restrictions would make $(C_4, d_1)$ a $4$-point spectral space in which $d_1(w_0, w_1) = d_1(w_1, w_2) = 1 = \frac{1}{2}d_1(w_0, w_2)$, so $w_1$ is a metric midpoint of $w_0$ and $w_2$. Fixing one leg of $E(2)$ at $w_3$ and moving the other leg among $w_0, w_1, w_2$ via Proposition~\ref{prop:convexity}(1) at $u = \frac{1}{2}$ yields $2 = d_1(w_1, w_3) \le \frac{1}{2}d_1(w_0, w_3) + \frac{1}{2}d_1(w_2, w_3) = 1$, a contradiction; cf.\ \cite[\S1.1]{EGT} and \cite[Propositions~4.22--4.23]{Zho26}. Here we invoke \cite{AB11} strictly as a structural presheaf analogy rather than an empirical measurement-context model.

(3) Direct coordinate calculation on $S_{\mathrm{Soddy}}$ gives $\lVert v_i - v_j\rVert_2 = 2 = r_i + r_j$ for $1 \le i < j \le 3$ and $\lVert v_0 - v_i\rVert_2 = \frac{2}{\sqrt{3}} = r_0 + r_i$ for $i = 1, 2, 3$ with $r_0 = \frac{2}{\sqrt{3}} - 1 > 0$. Put $R := \sum_{i=0}^3 r_i = 2 + \frac{2}{\sqrt{3}}$ and $\theta_i := r_i / R$. For an arbitrary field $k$, let $\mathcal{E} := \{U \subseteq S_{\mathrm{Soddy}} : \lvert U\rvert \ge 2\}$ and $\chi_i(U) := \mathbf{1}_{\{v_i \in U\}}$. By Vrana and Zuiddam \cite[Corollary~4.15, p.~37]{VZ26}---or by iterating \cite[Lemma~12.1]{Gre26}---the simultaneous logarithmic spectrum of $(\Delta_U(2))_{U \in \mathcal{E}}$ over $k$ is star-convex with respect to every point of $\conv\{\chi_0, \chi_1, \chi_2, \chi_3\}$, so some $F \in \Spec(\mathcal{T}_k(S_{\mathrm{Soddy}}))$ satisfies $\log_2 F(\Delta_U(2)) = \sum_{i=0}^3 \theta_i \chi_i(U)$ for all $U \in \mathcal{E}$; when $k \subseteq \mathbb{C}$, $F := F_{(\theta_0,\theta_1,\theta_2,\theta_3)} \circ \beta_{\mathbb{C}/k}$ from \cite[Theorem~1.1]{CVZ23} gives an explicit such point. Setting $H^{\mathrm{Soddy}}_k := R\log_2 F$ gives $H^{\mathrm{Soddy}}_k(E_{v_i v_j}(2)) = r_i + r_j = \lVert v_i - v_j\rVert_2$, hence $H^{\mathrm{Soddy}}_k \in \Price_{\mathbb{R}^d, k}(S_{\mathrm{Soddy}})$, and Lemma~\ref{lem:subset-norm} yields $H^{\mathrm{Soddy}}_k(\Delta_U(q)) = 0 = W(\conv(U))\log_2 q$ for $\lvert U\rvert = 1$ and $(\sum_{v_i\in U} r_i)\log_2 q$ for $\lvert U\rvert \ge 2$, matching $(r_i+r_j)\log_2 q$ for $\lvert U\rvert = 2$ and $\frac{1}{2}\per(U)\log_2 q = W(\conv(U))\log_2 q$ on all four sub-triangles $\lvert U\rvert = 3$ by Example~\ref{ex:mw-segment}, whereas $H^{\mathrm{Soddy}}_k(\Delta_{S_{\mathrm{Soddy}}}(2)) = 2 + \frac{2}{\sqrt{3}} > 3 = W(\conv(S_{\mathrm{Soddy}}))$. If $H_5 \in \Price_{\mathbb{R}^d, k}(S_{\mathrm{Soddy}} \cup \{m_{12}\})$ lifted $H^{\mathrm{Soddy}}_k$, its subset restrictions would form a $5$-point spectral space with $\lVert v_1 - m_{12}\rVert_2 = \lVert m_{12} - v_2\rVert_2 = 1 = \frac{1}{2}\lVert v_1 - v_2\rVert_2$ and $\lVert m_{12} - v_0\rVert_2 + \lVert v_0 - v_3\rVert_2 = \frac{1}{\sqrt{3}} + \frac{2}{\sqrt{3}} = \sqrt{3} = \lVert m_{12} - v_3\rVert_2$. Applying Proposition~\ref{prop:convexity}(1) twice to $g(x) := H_5(\Delta_4(2); (v_1, v_2, v_3, x))$, which satisfies $g(v_1) = g(v_2) = g(v_3) = H^{\mathrm{Soddy}}_k(\Delta_{\{v_1,v_2,v_3\}}(2)) = 3$ by leg grouping, yields $g(m_{12}) \le \frac{1}{2}g(v_1) + \frac{1}{2}g(v_2) = 3$ and $H^{\mathrm{Soddy}}_k(\Delta_{S_{\mathrm{Soddy}}}(2)) = g(v_0) \le \frac{2}{3}g(m_{12}) + \frac{1}{3}g(v_3) \le 3$, contradicting $2 + \frac{2}{\sqrt{3}} > 3$.
\end{proof}

Because $H_{\{a,b,c\}}(E_{ab}(2)) = \rho$ on $d(a,c) = 1$, $d(a,b) = \rho$, $d(b,c) = 1 - \rho$ outputs an arbitrary real $\rho \in (0, 1)$, numerical complexity guarantees for \eqref{eq:hn-formula} require specifying rational input encodings and target precision:

\begin{proposition}[Deterministic polynomial-time approximation for binary rational collinear triples {\cite[Corollary~1.3, Theorem~9.1, and Remark~9.3]{ALP26}}]\label{prop:hn-polytime}
Let $S = \{a, b, c\}$ satisfy $d(a, c) = d(a, b) + d(b, c)$ with $d(a, b), d(b, c) \in \mathbb{Q}_{>0}$ given by numerators and denominators in binary encoding, and assume field operations over $k$ follow the arithmetic model of \cite[Section~9]{ALP26}---passing to a small extension field when $k$ is a small finite field as in \cite[Remark~9.3]{ALP26}. Given $T \in V_a \otimes V_b \otimes V_c$ and an integer $\ell \ge 1$, one can decide whether $T = 0$---returning $-\infty$ if so---and for $T \neq 0$ approximate $H_{\{a,b,c\}}(T)$ within additive error $2^{-\ell}$ in deterministic time polynomial in $\sum_{s\in S}\dim_k V_s$, the binary encoding lengths of $d(a, b)$ and $d(b, c)$, and $\ell$.
\end{proposition}
\begin{proof}[Proof (using {\cite[Section~9]{ALP26}})]
Zero testing on $T$ takes $O(\prod_{s\in S}\dim_k V_s)$ operations. For $T \neq 0$, rational arithmetic computes $\rho = d(a, b)/d(a, c) \in \mathbb{Q} \cap (0, 1)$ with binary encoding length linear in those of $d(a, b)$ and $d(b, c)$. Choose integer precision $m \ge \ell + \lceil\log_2(d(a, c) + 1)\rceil + 3$. By Theorem~9.1, Corollary~9.2, and Remark~9.3 of \cite{ALP26}, deterministic polynomial time produces a rational $\widetilde{\zeta}$ within additive error $2^{-m}$ of $\zeta := \zeta^{(\rho, 1-\rho, 0)}(T) \ge 1$. Clamping $\widehat{\zeta} := \max\{1, \widetilde{\zeta}\}$ keeps $\lvert\widehat{\zeta} - \zeta\rvert \le 2^{-m}$ and $\widehat{\zeta}, \zeta \ge 1$, so $\lvert\log_2\widehat{\zeta} - \log_2\zeta\rvert \le (\log_2 e)\,2^{-m} < 2^{-m+1}$; approximating $d(a, c)\log_2\widehat{\zeta}$ to $2^{-\ell-1}$ yields total error $< d(a, c)2^{-m+1} + 2^{-\ell-1} \le 2^{-\ell}$.
\end{proof}

\subsection{Exact zero loci, minimum-spanning-tree bounds, and quotient positive definiteness}\label{sec:subsec-zero}

Even where $H(T; x)$ is not uniquely determined on non-collinear configurations, characteristic-free quadratic specialization---extending complex pure-state bipartite entanglement projection \cite{GG17} to every field including $\mathrm{char}(k) = 2$---determines its exact zero locus and a purely metric minimum-spanning-tree upper bound independently of the global section:

\begin{proposition}[Diameter lower bound, minimum-spanning-tree upper bound, and section-independent zero locus; cf.\ {\cite{GG17}}]\label{prop:zero-locus}
Let $k$ be any field, $(M, d)$ any spectral space, and $T \in \bigotimes_{i=1}^r W_i$ any nonzero $r$-leg tensor over $k$ with $r \ge 1$. Decompose $T = \bigotimes_{B \in \mathcal{B}} T_B$ into its finest tensor product of non-factorizable sub-tensors along a partition $\mathcal{B}$ of $\{1,\dots,r\}$ into pairwise disjoint nonempty blocks, and for any placement $x = (x_1,\dots,x_r) \in M^r$ put $x_B := \{x_i : i \in B\} \in \mathcal{C}_M$ and let $\mathrm{MST}(x_B)$ denote the minimum total edge length of a spanning tree on $(x_B, d)$, with $\mathrm{MST}(\{s\}) := 0$. Then for \textbf{every} global section $H \in \Gamma(\mathcal{C}_M, \Price_{M, k})$,
\begin{equation}\label{eq:zero-sandwich}
  \sum_{B \in \mathcal{B}} \diam(x_B) \;\le\; H(T; x) \;\le\; \sum_{B \in \mathcal{B}} \delta(x_B)\log_2 R(T_B) \;\le\; \sum_{B \in \mathcal{B}} \mathrm{MST}(x_B)\log_2 R(T_B).
\end{equation}
While the intermediate scale $\delta(x_B) = H(\Delta_{x_B}(2))$ may depend on $H$ as in Example~\ref{ex:price-triangle}, both outer bounds---and hence the exact zero locus $\{x \in M^r : H(T; x) = 0\} = \{x \in M^r : \diam(x_B) = 0\ (\forall B \in \mathcal{B})\}$---depend only on $(M, d)$ and $T$, independently of $H$. Consequently, conditional on \cite[Theorem~1.2]{EGT} as in Theorem~\ref{thm:hilbert}, whenever $T$ does not factor across any nontrivial bipartition of $\{1,\dots,r\}$ with $r \ge 2$, the seminorm $x \mapsto H(T; x)$ on $\mathcal{K}^r / \mathrm{diag}(\mathcal{K})$ is \textbf{positive definite} and therefore defines a norm on the translation quotient---though not necessarily a strictly convex one, since for $T = \Delta_3(2)$ on $\mathbb{R}$ the distinct quotient classes of $(0, 1, 0)$, $(0, 1, 1)$, and their midpoint $(0, 1, 1/2)$ all have norm $1$.
\end{proposition}
\begin{proof}
Choosing bases on $W_1,\dots,W_r$ and dual variable tuples $y^{(1)},\dots,y^{(r)}$ identifies $T \neq 0$ with a nonzero multilinear polynomial $P_T(y^{(1)},\dots,y^{(r)}) \in k[y^{(1)},\dots,y^{(r)}]$, homogeneous of degree $1$ in each variable group $y^{(i)}$. Because $k[y^{(1)},\dots,y^{(r)}]$ is a unique factorization domain and highest and lowest degrees in each group add under multiplication, every irreducible factor of $P_T$ is multilinear on a nonempty subset of groups, and their supports form a unique partition $\mathcal{B}$ of $\{1,\dots,r\}$ decomposing $T = \bigotimes_{B \in \mathcal{B}} T_B$ with each $P_B := P_{T_B}$ irreducible. By $+$-additivity on $\otimes$, it suffices to treat a single irreducible factor $P = P_B$. Pushing $T_B \le \Delta_B(R(T_B))$ forward along $x|_B : B \to x_B$ via Theorem~\ref{thm:met1-radon}(1) gives $H(T_B; x|_B) \le \delta(x_B)\log_2 R(T_B)$, contracting edges along a minimum spanning tree of $x_B$ onto $\Delta_{x_B}(2)$ gives $\delta(x_B) \le \mathrm{MST}(x_B)$, and when $\lvert x_B\rvert = 1$ all terms vanish by Example~\ref{ex:price-singleton}.

Assume $\lvert x_B\rvert \ge 2$, and choose legs $i \neq j \in B$ with $d(x_i, x_j) = \diam(x_B) > 0$. Writing $u := y^{(i)}$, $v := y^{(j)}$, and $z := (y^{(\ell)})_{\ell \in B\setminus\{i,j\}}$, expand $P = \sum_{a,b} u_a v_b M_{ab}(z)$. Pick $a_0, b_0$ such that $P_{a_0} := \partial_{u_{a_0}} P \neq 0$ and $Q_{b_0} := \partial_{v_{b_0}} P \neq 0$. Because $P$ has degree $1$ in $u$ and $v$ whereas $P_{a_0}$ is independent of $u$ and $Q_{b_0}$ is independent of $v$, neither is divisible by $P$; since $P$ is prime, $0 \neq P M_{a_0 b_0} - P_{a_0} Q_{b_0} = \sum_{c,d} u_c v_d (M_{a_0 b_0} M_{cd} - M_{a_0 d} M_{c b_0})$, yielding a nonzero $2 \times 2$ minor polynomial $D(z) := M_{a_0 b_0} M_{c_0 d_0} - M_{a_0 d_0} M_{c_0 b_0} \neq 0$. In each remaining group $w = y^{(\ell)} = (w_1,\dots,w_m)$, $D(w, z') = \sum_{\alpha} A_\alpha(z') w_\alpha^2 + \sum_{\alpha < \beta} B_{\alpha\beta}(z') w_\alpha w_\beta$ is homogeneous of degree $2$: evaluating at $w = e_\alpha$ recovers $A_\alpha(z')$, and evaluating at $w = e_\alpha + e_\beta$ recovers $A_\alpha(z') + A_\beta(z') + B_{\alpha\beta}(z')$ without division by $2$, so even when $\mathrm{char}(k) = 2$ some $\xi^{(\ell)} \in \{e_\alpha, e_\alpha + e_\beta\} \subset W_\ell^*$ keeps $D(\xi^{(\ell)}, z') \neq 0$. Specializing one group at a time yields local functionals on $B \setminus \{i, j\}$ contracting $T_B$ onto a matrix in $W_i \otimes W_j$ of rank $\ge 2$, so $E_{x_i x_j}(2) \le (x|_B)_*(T_B)$ and $\diam(x_B) = d(x_i, x_j) \le H(T_B; x|_B)$---as illustrated over $\mathbb{F}_2^2$, where exhaustive enumeration of all $174$ indecomposable $3$-leg tensors and $62{,}934$ indecomposable $4$-leg tensors confirms rank-$2$ contraction on every leg pair using covectors in $\{e_0^*, e_1^*, e_0^* + e_1^*\}$.
\end{proof}

\section{Open Problems at the Algebra--Geometry--Physics Interface}\label{sec:open}

Reconstructing \cite{EGT} through $\PreSemi$, Viro--Maslov coordinates, and integral exterior Fock operators---together with the rigidity and extension-obstruction results of Section~\ref{sec:cat-consequences}---highlights five open problems:

\begin{openprob}[Direct algebraic or representation-theoretic construction of spectral $d$-flats]\label{prob:direct}
Existence $\Gamma(\mathcal{C}_{\mathbb{R}^d}, \Price_{\mathbb{R}^d}) \neq \emptyset$ for $d \ge 2$ in \cite[Theorem~1.2]{EGT} is argued by contradiction via the arithmetic and cube-exclusion reduction of \cite[Section~7, p.~29]{EGT} followed by the fifty-four-page compression and diagonalization construction of \cite[Sections~8--16, pp.~30--84]{EGT}: Proposition~\ref{prop:tree-barrier} \cite[\S2]{Ald26} shows that laminar-anchored quantum and support functionals miss $\Price_{\mathbb{R}^2}(Q_2)$ by at least $(\sqrt{2}-1)/2$, while Theorem~\ref{thm:met1-radon}(2) shows that spherical Radon--Crofton averaging of $1$-dimensional pullbacks hits Euclidean distances and Gaussian mean widths yet fails $\oplus_\hbar$-additivity on every non-collinear triangle. Can one construct a global section on $\mathbb{R}^d$ directly---even for $d = 2$ on $Q_2$ over $\mathbb{C}$ or $\mathbb{F}_p$---via multi-party spinor representations, field-theoretic correlators, or tensor-network partition functions while preserving $\oplus$-additivity and bypassing catalytic compression?
\end{openprob}

\begin{openprob}[Uniqueness or moduli space of higher-dimensional Euclidean global sections]\label{prob:uniqueness}
In dimension $d = 1$, Theorem~\ref{thm:sheaf-descent}(1) fixes all $\le 3$-site evaluations on $\mathbb{R}$ over every field via Harder--Narasimhan filtrations \cite{ALP26}, and Zhou \cite[Theorems~3.15(2) and~4.3]{Zho26} deduces uniqueness across arbitrary finite subsets of $\mathbb{R}$ by combining endpoint two-site uniqueness with the geodesic convex-hull determination lemma of \cite[Lemma~5.2]{MM94}. Note that \cite[Lemma~5.2]{MM94} determines evaluations on a geodesic convex hull from \emph{all} tensor evaluations on the generating subset---which suffices on $\mathbb{R}$ because two extreme endpoints carry unique two-site evaluations by Example~\ref{ex:price-pair}, whereas in dimension $d \ge 2$ edge distances alone do not fix all tensor evaluations on three or more extreme vertices. For $d \ge 2$, Theorem~\ref{thm:mean-width} fixes $H(\Delta_V(q)) = W(\conv(V))\log_2 q$, Proposition~\ref{prop:zero-locus} fixes the exact zero locus of every $H(T; x)$, and Theorem~\ref{thm:sheaf-descent}(3) shows that finite fibers contain spurious tree-metric sections eliminated only on larger supersets. Assuming $\Gamma(\mathcal{C}_{\mathbb{R}^d}, \Price_{\mathbb{R}^d}) \neq \emptyset$ for $d \ge 2$, is the space of positively homogeneous global sections on $\mathbb{R}^d$ a singleton, or does there exist a nontrivial moduli space of distinct Euclidean spectral functionals agreeing on all diagonals $\Delta_V(q)$?
\end{openprob}

\begin{openprob}[Real hyperbolic space $\mathbb{H}^d$ and non-Euclidean $\CAT$ realization]\label{prob:hyperbolic}
Theorem~\ref{thm:cat0}(2) restricts geodesic spectral spaces to Alexandrov $\CAT$ spaces, while Proposition~\ref{prop:1d-flabby} and Theorem~\ref{thm:hilbert}---the latter conditional on \cite[Theorem~1.2]{EGT}---realize $1$-flats and Hilbert spaces. Because real hyperbolic space $\mathbb{H}^d$ of constant curvature $-1$ does not embed isometrically into a Hilbert space for $d \ge 2$, Theorem~\ref{thm:hilbert} does not apply to it. Is $\Gamma(\mathcal{C}_{\mathbb{H}^d}, \Price_{\mathbb{H}^d})$ nonempty for $d \ge 2$? An affirmative answer would provide a strict $\oplus$-additive spectral counterpart to hyperbolic minimal-surface formulas \cite{RT06,HNQTWY16}, whereas a negative answer would uncover curvature obstructions strictly finer than $\CAT$.
\end{openprob}

\begin{openprob}[Characteristic dependence and adelic Arakelov semiring geometry]\label{prob:arakelov}
While $H(\Delta_V(q)) = W(\conv(V))\log_2 q$ on a flat is independent of $\mathrm{char}(k)$, general tensors such as linear-code and stabilizer tensors depend sensitively on $p = \mathrm{char}(k)$. Developing a global semiring-scheme or $\mathbb{F}_1$-Arakelov framework unifying the prime-by-prime and Archimedean spectral valuations studied in \emph{Arithmetic tensor geometry} \cite{ATG} remains open.
\end{openprob}

\begin{openprob}[Higher vertex operator algebras and integrable tensor identities]\label{prob:voa}
Theorem~\ref{thm:crossing} derives Euclidean $\ell_2$ geometry from integral exterior Fock operators \cite{KW94} whose partition-function growth matches the $c_{\mathrm{CFT}} = 1/2$ free-fermion exponent \cite{Car86}. Do integral forms of parafermionic or WZW operator algebras or Yang--Baxter integrable spin chains yield new multi-terminal tensor decompositions and higher-order geometric inequalities on $\Spec(\mathcal{T}_k(S))$?
\end{openprob}

\startchapter{Prime-Field Transfer, Cube Exclusion, and the Focal-Grid Contradiction Architecture}{Prime-Field Transfer, Cube Exclusion, and the Focal-Grid Contradiction Architecture}

\section{Introduction: Expository Reductions versus Imported Existence}\label{sec:p2-intro}

In Chapter~1, Theorem~\ref{thm:mean-width} required a given spectral $D$-flat as hypothesis, and Theorem~\ref{thm:hilbert} lifted finite-dimensional flats to arbitrary real Hilbert spaces conditionally on \cite[Theorem~1.2]{EGT}: the assertion that over every base field $k$ and every finite dimension $d \ge 1$, the unified price presheaf $\Price_{\mathbb{R}^d}$ admits a global section $\Gamma(\mathcal{C}_{\mathbb{R}^d}, \Price_{\mathbb{R}^d}) \neq \emptyset$.

As stated in \S1.1.2, we do not re-prove the fifty-four-page quantitative compression and diagonalization argument of \cite[Sections~8--16, pp.~30--84]{EGT}; instead, we isolate its arithmetic-geometric entry and exit interfaces:
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item \textbf{Arithmetic local-to-global transfer and cube exclusion (\S\ref{sec:p2-cube}).} Reconstructing \cite[Section~7, p.~29]{EGT} via Proposition~\ref{prop:functoriality}(2), Proposition~\ref{prop:cube-excl} proves that flat existence over all finite prime fields $\mathbb{F}_p$ implies flat existence over every base field $k$, and that any failure reduces to a finite prime field $F = \mathbb{F}_p$ admitting a largest spectral flat dimension $D \ge 1$, forcing uniform metric separation of $Q_{D+1} = \{0,1\}^{D+1}$ from all rescaled $\CAT$ spectral spaces over $F$ (\emph{cube exclusion}).
\item \textbf{Catalysts, focal grids, and imported diagonal contradiction (\S\ref{sec:p2-closure}).} After defining the trivalent generator filtration, catalysts \cite{Fri17,CG19,EGT}, and the $D$-dimensional focal grid, Imported Theorem~\ref{thm:imported-grid} records the counterfactual simultaneous realization of uniform Maslov proximity and self-referential diagonal specialization constructed in \cite[Sections~8--16]{EGT} under $Q_{D+1}$-exclusion, from which Imported Theorem~\ref{thm:flat-exist} \cite[Theorem~1.2]{EGT} follows immediately. Unlike Euclidean shared-label evaluations \cite[Sections~5--6]{EGT} that treat Imported Theorem~\ref{thm:flat-exist} as a black box, modular-flat existence in \cite{ATG} adapts this focal-grid contradiction architecture directly.
\end{enumerate}

\section{Arithmetic Local-to-Global Transfer and Uniform Cube Exclusion}\label{sec:p2-cube}

Viewed over $\Spec\,\mathbb{Z}$, field transfer acts as a compactness-driven local-to-global principle: because every presheaf fiber $\Price_M(S)$ is compact Hausdorff, existence at all closed prime fibers $\mathbb{F}_p$ passes as $p \to \infty$ directly to the characteristic-$0$ generic fiber $\mathbb{Q}$ without requiring an Archimedean place, and then ascends to arbitrary fields $k$ by spectral pullback surjectivity and Proposition~\ref{prop:functoriality}(2). Simultaneously, cube filling in $\CAT$ spaces reduces failure of higher-dimensional flats to uniform metric separation of $Q_{D+1} = \{0,1\}^{D+1}$:

\begin{proposition}[Prime-field local-to-global transfer and uniform cube exclusion {\cite[Lemma~7.1 and Section~7, p.~29]{EGT}}]\label{prop:cube-excl}
The following two reductions hold:
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item If spectral $d$-flats exist over every finite prime field $\mathbb{F}_p$, then they exist over every field $k$.
\item If spectral $d$-flats failed to exist for some $(k, d)$, there would exist a finite prime field $F = \mathbb{F}_p$ admitting a \textbf{largest} spectral flat dimension $D \ge 1$, such that the Euclidean distance matrix of $Q_{D+1} = \{0,1\}^{D+1}$ has strictly positive $\ell_\infty$-distance $\varepsilon_{\mathrm{cube}} > 0$ from all rescaled edge-distance metrics of $\CAT$ spectral spaces over $F$.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) In characteristic $p > 0$, Proposition~\ref{prop:field-ext} gives surjections $\Price_{\mathbb{R}^d, k}(S) \twoheadrightarrow \Price_{\mathbb{R}^d, \mathbb{F}_p}(S)$, so $\Price_{\mathbb{R}^d, k}(S) \neq \emptyset$ for every $S \in \mathcal{C}_{\mathbb{R}^d}$, whence Proposition~\ref{prop:functoriality}(2) yields $\Gamma(\mathcal{C}_{\mathbb{R}^d}, \Price_{\mathbb{R}^d, k}) \neq \emptyset$. In characteristic $0$, fix a finite $S \subset \mathbb{Q}^d$ and choose one rational coordinate representative $T_{\mathbb{Q}}$ for each nonzero class $[T_{\mathbb{Q}}] \in \mathcal{T}_{\mathbb{Q}}(S)$. For every prime $p$ not dividing the denominators of $T_{\mathbb{Q}}$ nor the numerator of a chosen nonzero coordinate of $T_{\mathbb{Q}}$, the reduced tensor $T_{\mathbb{Q}} \bmod p$ is well-defined and nonzero over $\mathbb{F}_p$, so $H_{S,p}([T_{\mathbb{Q}} \bmod p]) \in [0, B_S\log_2 R(T_{\mathbb{Q}})]$ for any $H_{S,p} \in \Price_{\mathbb{R}^d, \mathbb{F}_p}(S)$; if $U_{\mathbb{Q}} \sim U'_{\mathbb{Q}}$ are two rational representatives of the same class, reducing fixed rational local matrices witnessing $U_{\mathbb{Q}} \le U'_{\mathbb{Q}}$ and $U'_{\mathbb{Q}} \le U_{\mathbb{Q}}$ shows $[U_{\mathbb{Q}} \bmod p] = [U'_{\mathbb{Q}} \bmod p]$ in $\mathcal{T}_{\mathbb{F}_p}(S)$ for all sufficiently large $p$. Likewise, each individual rational restriction, direct-sum, or tensor-product witness reduces validly modulo all primes $p$ avoiding its finitely many denominators, so any convergent subsequence of $p \mapsto H_{S,p}([T_{\mathbb{Q}} \bmod p])$ in the compact product over the countably many classes of $\mathcal{T}_{\mathbb{Q}}(S)$ defines an element of $\Price_{\mathbb{Q}^d, \mathbb{Q}}(S)$, and hence of $\Price_{\mathbb{Q}^d, k}(S)$ by Proposition~\ref{prop:field-ext}. Proposition~\ref{prop:functoriality}(2) glues these fibers into a global section on $\mathbb{Q}^d$, whose metric completion via Lemma~\ref{lem:continuum}(1) is a spectral $d$-flat $\mathbb{R}^d$ over $k$.

(2) Assume spectral $d$-flats fail to exist for some $(k, d)$. Taking the contrapositive of~(1) yields a finite prime field $F = \mathbb{F}_p$ admitting no spectral $d$-flat. Because flat existence over $F$ holds at dimension $1$ by Proposition~\ref{prop:1d-flabby}(2) and is downward closed in dimension via isometric coordinate inclusions $\mathbb{R}^{d'} \hookrightarrow \mathbb{R}^d$ and Proposition~\ref{prop:functoriality}(1), $F$ admits a largest spectral flat dimension $D \in \{1,\dots,d-1\}$. If $Q_{D+1}$ were realized arbitrarily closely up to scale in $\CAT$ spectral spaces over $F$, a rescaled pointed ultralimit via Lemma~\ref{lem:continuum}(2) would embed $Q_{D+1}$ isometrically into a $\CAT$ spectral space; by Theorem~\ref{thm:cat0}(2), $Q_{D+1}$ would span a filled isometric Euclidean $(D+1)$-cube, and a second infinite-magnification ultralimit around its center would produce a spectral $(D+1)$-flat over $F$, contradicting maximality of $D$.
\end{proof}

\section{Catalysts, Focal Grids, and Imported Existence from \texorpdfstring{\cite{EGT}}{[EGT]}}\label{sec:p2-closure}

\begin{definition}[Generator filtration, catalysts, and catalytic $\gamma$-approximation {\cite[\S8]{EGT}}]\label{def:p2-cat}
Fix $F = \mathbb{F}_p$, an integer $D \ge 1$, and $P \ge 0$. Let $\mathcal{N}_{\le V}(P)$ denote the set of tensors on $P$ binary open legs, each carrying $F^2$, obtained by contracting a network of total count at most $V$ of local $F$-linear tensors of total arity $\le 3$ and rank-$2$ identity edges, charging open terminal edges as in \cite[\S8]{EGT}; Chapter~3 formalizes this filtration inside the symmetric monoidal category $\mathcal{P}_F$.

Following quantum resource theory \cite{Fri17,CG19} and \cite[\S8]{EGT}, an auxiliary bundle $I_X$ of identity edges returned nearly intact in Maslov valuation after assisting a transformation is called a \emph{catalyst}, and shrinking generator counts via catalysts is called \emph{catalytic compression}. In $\mathbb{R}^D$ with standard basis $\{e_1,\dots,e_D\}$, place the $P$ data legs of $f$ at $0 \in \mathbb{R}^D$ and define for $b_1,\dots,b_D \ge 0$ the \emph{catalyst identity tensor}
\[
  I_X \;:=\; \bigotimes_{j=1}^D E_{-e_j, +e_j}(2)^{\otimes b_j}, \qquad h_X \;:=\; H(I_X) \;=\; 2\sum_{j=1}^D b_j.
\]
A tensor $X \in \mathcal{N}_{\le V}$ on $P \sqcup \partial I_X$ \emph{catalytically approximates} $f$ with Maslov gap $\gamma > 0$, written $X \approx_{I_X, \gamma} f$, if under every isometric placement of $\{0, \pm e_1,\dots,\pm e_D\}$ into any spectral $D$-flat over $F$,
\[
  H\bigl(X - f \otimes I_X\bigr) \;\le\; h_X - \gamma.
\]
\end{definition}

\begin{example}[Untouched catalysts versus single-edge zeroing or rank-$1$ replacement]\label{ex:p2-trivial-cat}
Juxtaposing an exact presentation of $f$ with an untouched catalyst bundle $I_X$ gives $X = f \otimes I_X$ with $X - f \otimes I_X = 0$, so $H(0) = -\infty \le h_X - \gamma$ holds for every $\gamma > 0$ without reducing generator count. If one sets an entire catalyst edge of $I_X$ to $0$ so $X = 0$, then $H(X - f \otimes I_X) = h_X$ yields no positive gap; if instead one replaces a single edge $E_{-e_1,+e_1}(2) = e_0\otimes e_0 + e_1\otimes e_1$ by the rank-$1$ product $e_1\otimes e_1$, the residual $-f \otimes I'_X \otimes (e_0\otimes e_0)$ has valuation $h_X - 2$, giving gap $\gamma = 2$ while saving only $O(1)$ generators. Nontrivial catalytic compression requires super-constant generator savings alongside a large gap $\gamma$.
\end{example}

Now place cells on a $D$-dimensional grid $\{3, 6,\dots, 3g\}^D$ and route a \emph{total} of $E$ external rank-$2$ identity pairs across all $D$ axes---with $E_j$ pairs along axis $j$ so $\sum_{j=1}^D E_j = E$, and $E_j = E/D$ when balanced---running each axis-$j$ rail from a negative focus $-R e_j$ through the $g$ collinear cells of a grid line to $+R e_j$ with $R \ge 8g$ \cite[\S15.1]{EGT}. On the boundary $\mathcal{Y}$ of the $E$ focal pairs, \cite[Sections~8--16, pp.~30--84]{EGT} constructs under the counterfactual hypothesis of $Q_{D+1}$-exclusion a parameterized pair of exact and catalytically compressed focal tensor families $Z, \widehat{Z} : A_0 \to \mathcal{Y}$ over a finite set $A_0 = \{0,1\}^{w^2}$ of controller strings: $Z(a)$ is produced by exact grid cells configured by $a$, while $\widehat{Z}(a)$ substitutes a compressed catalytic surrogate $X$ at every cell, and a two-argument evaluation pairing $\Phi(a, b)$ lets controller $a$ configure the exact grid to evaluate $\widehat{Z}(b)$ and add an untouched focal identity branch $I$, so specializing to the self-reading controller $a^*$ gives $Z(a^*) = \Phi(a^*, a^*) = \widehat{Z}(a^*) + I$. Because conditions~(1) and~(2) below are immediately mutually contradictory at $a = a^*$, the substantive content imported from \cite[Sections~8--16]{EGT} is that \emph{one and the same pair $(Z, \widehat{Z})$ and $D$-flat section $H$ satisfy both conditions simultaneously} whenever $F = \mathbb{F}_p$ has a bounded largest flat dimension $D$:

\begin{importedthm}[Counterfactual simultaneous focal-grid compression and diagonal realization; imported from {\cite[Sections~8--16, Eq.~(16.1)]{EGT}}]\label{thm:imported-grid}
Suppose a finite prime field $F = \mathbb{F}_p$ admits a largest spectral flat dimension $D \ge 1$, so spectral $D$-flats over $F$ exist and uniform $Q_{D+1}$-exclusion holds by Proposition~\ref{prop:cube-excl}(2), and fix any spectral $D$-flat section $H$ over $F$. Then there exist grid parameters $g \ge 1$, $R \ge 8g$, a total count $E \ge D$ of external focal pairs divisible by $D$ with $E/D$ pairs per axis, a finite parameter set $A_0$, and focal tensor families $Z, \widehat{Z} : A_0 \to \mathcal{Y}$ on the boundary $\partial I$ of $I := \bigotimes_{j=1}^D E_{-R e_j, +R e_j}(2)^{\otimes (E/D)}$ satisfying $H(I) = 2RE > 0$ that simultaneously obey:
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item \emph{Uniform Maslov proximity:} $H\bigl(Z(a) - \widehat{Z}(a)\bigr) < 2RE = H(I)$ for every $a \in A_0$, and
\item \emph{Diagonal specialization:} $Z(a^*) - \widehat{Z}(a^*) = I$ for some $a^* \in A_0$.
\end{enumerate}
\end{importedthm}

Evaluating condition~(1) of Imported Theorem~\ref{thm:imported-grid} at $a = a^*$ and substituting condition~(2) immediately yields $2RE = H(I) = H(Z(a^*) - \widehat{Z}(a^*)) < 2RE$---requiring neither symmetry nor ordinary-sum subadditivity of $H$---which rules out any finite prime field $F = \mathbb{F}_p$ having a bounded maximal flat dimension $D \ge 1$. Combining with Proposition~\ref{prop:cube-excl}(1) yields the flat-existence theorem of \cite{EGT}, recorded explicitly as an imported theorem:

\begin{importedthm}[Existence of spectral $d$-flats; imported from {\cite[Theorem~1.2]{EGT}}]\label{thm:flat-exist}
Over every base field $k$ and for every finite dimension $d \ge 1$, there exists a global section $H \in \Gamma(\mathcal{C}_{\mathbb{R}^d}, \Price_{\mathbb{R}^d})$, that is, a spectral $d$-flat. Conditional on this theorem, the hypothesis of Theorem~\ref{thm:hilbert}---and hence the Hilbert quotient norm conclusion of Proposition~\ref{prop:zero-locus}---is satisfied over every base field $k$.
\end{importedthm}

\startchapter{Filtered Trivalent Tensor Networks, Grid Lens Focusing, and Imported Compression}{Filtered Trivalent Tensor Networks, Grid Lens Focusing, and Imported Compression}

\section{Introduction: Sharp Catalytic Substitution versus Imported Compression}\label{sec:p3-intro}

Chapter~2 reduced any failure of spectral flats to uniform $Q_{D+1}$-exclusion over a finite prime field $F = \mathbb{F}_p$ via Proposition~\ref{prop:cube-excl} and imported the fifty-four-page focal-grid construction of \cite[Sections~8--16, pp.~30--84]{EGT} as Imported Theorem~\ref{thm:imported-grid}. Chapter~3 does not re-prove \cite[Sections~8--16]{EGT}; rather, it presents trivalent binary tensor networks algebraically via Frobenius basis spiders inside the generator-filtered symmetric monoidal category $\mathcal{P}_F$ \cite{CW87}, establishes the sharp worst-case cross-polytope constant for multilinear catalytic substitution on any given spectral $D$-flat, and clarifies the exact cost and open-leg interfaces connecting the imported compression milestones of \cite{EGT}:
\begin{itemize}[leftmargin=*,itemsep=.25ex]
\item \textbf{Generator-filtered category $\mathcal{P}_F$ and sharp cross-polytope catalytic loss, \S\ref{sec:prop}.} We equip the full monoidal subcategory $\mathcal{P}_F \subset \mathbf{Vect}_F$ on $\{A^{\otimes n}\}_{n\ge 0}$ for $A = F^2$ with its trivalent generator-count filtration $\mathrm{size}(\cdot)$, record a preparatory Bene\v{s} universal evaluation morphism $\mathrm{ev}_B$ \cite{Ben64} in Lemma~\ref{lem:univ-ev} for later comparison in \S\ref{sec:primitives}, and prove in Proposition~\ref{lem:telescope} that $m$-linear catalytic substitution on any given spectral $D$-flat incurs worst-case additive loss $\kappa_D \log_2 m$ with the sharp cross-polytope mean-width constant $\kappa_D = \sqrt{2\pi}\,\mathbb{E}\lVert G\rVert_\infty \le \min\{2D, 2\sqrt{\pi\ln(2D)}\}$, improving \cite[Lemma~8.2]{EGT}.
\item \textbf{Grid lens focusing and rescaled catalyst reuse, \S\ref{sec:bootstrap}.} Using cell-by-cell multilinear telescoping on a given spectral $D$-flat, we reproduce the \emph{Lens estimate} \cite[Lemma~15.2]{EGT} in Lemma~\ref{lem:lens} and rescaled grid catalyst reuse \cite[Lemma~15.3]{EGT} in Lemma~\ref{lem:grid-reuse} with explicit radius selection $R = \max\{8g, \lceil 72(D-1)Eg^2/\gamma\rceil\}$.
\item \textbf{Imported tagged-permutation compression, open-leg transition, and trace distribution, \S\ref{sec:primitives}.} Separating trivalent cost $\mathrm{size}(\cdot)$ from $\mathrm{Tag}(h, h)$-call cost $\mathrm{size}_{\mathrm{Tag}}(\cdot)$, we state exact descent modulo $\mathrm{Tag}(h, h)$, catalytic approximation of $\mathrm{Tag}(h, h)$, amortized multi-copy compression, the $2^{qP}$ open-leg sum transition \cite[p.~78]{EGT}, and paired-input trace distribution \cite[Lemma~16.1]{EGT} explicitly as Imported Theorems~\ref{thm:imp-primitives} and~\ref{thm:cat-comp}.
\end{itemize}

\section{Filtered Trivalent Tensor Networks and Sharp Catalytic Substitution}\label{sec:prop}

\subsection{Generator-filtered symmetric monoidal syntax and preparatory Bene\v{s} evaluation}
Fix $F = \mathbb{F}_p$ and equip $A := F^2$ with its canonical \emph{special commutative Frobenius algebra} maps \cite{CW87} on $\{e_0, e_1\}$, writing $\nu$ for comultiplication to avoid collision with shared diagonals $\Delta_S(q)$: $\mu(e_i\otimes e_j) = \delta_{ij}e_i$, $\eta(1) = e_0 + e_1$, $\nu(e_i) = e_i\otimes e_i$, and $\epsilon(e_i) = 1$.

\begin{definition}[Generator-filtered trivalent tensor category $\mathcal{P}_F$]\label{def:prop}
Let $\mathcal{P}_F$ be the $F$-linear symmetric monoidal category---a product-and-permutation category, or \emph{PROP}, whose underlying category is simply the full monoidal subcategory of $\mathbf{Vect}_F$ on $\{A^{\otimes n}\}_{n\ge 0}$---equipped with diagram presentations built under $\otimes$, composition $\circ$, and partial trace from:
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item the Frobenius maps $(\mu, \eta, \nu, \epsilon)$ and all $F$-linear maps $A^{\otimes a} \to A^{\otimes b}$ of total arity $a + b \le 3$, and
\item rank-$2$ identity edges $\omega : A \to A$.
\end{enumerate}
The substantive datum beyond $\mathbf{Vect}_F$ is the \emph{trivalent generator filtration} $\mathrm{size}(f) \in \mathbb{N}$, defined as the minimal total count of arity-$\le 3$ generators and identity edges in any pure trivalent presentation of $f$: free $F$-linear combinations are not permitted as zero-cost operations, symmetry swap crossings are counted via their incident identity edges, and charging $\mathrm{size}(\omega) = 1$ per identity edge differs by at most a factor of $2$ from \cite[\S8]{EGT}, which counts both endpoints of an isolated edge. Identifying morphisms via compact closure $\epsilon\circ\mu : A\otimes A \to F$ with $P$-leg tensors, we write $\mathcal{N}_{\le V}(P) := \{f : \mathrm{size}(f) \le V\}$ for $P$-leg tensors of trivalent size at most $V$.
\end{definition}

\begin{example}[Elementary morphisms of constant trivalent size in $\mathcal{P}_F$]\label{ex:prop-elem}
A single rank-$2$ identity edge $\omega : A \to A$ represents $E_{12}(2)$ with $\mathrm{size}(\omega) = 1$, while the Frobenius comultiplication $\nu : A \to A \otimes A$ together with its three terminal edges lies in $\mathcal{N}_{\le 4}(3)$ and represents the $3$-site binary diagonal $\Delta_{\{1,2,3\}}(2)$.
\end{example}

Any composition $g : \{0,1\}^a \to \{0,1\}^b$ of $T$ elementary Boolean maps in $\FinSet$ embeds faithfully into $\mathcal{P}_F$ via Frobenius basis spiders as $\Gamma(g) := \sum_{u\in\{0,1\}^a} e_u^* \otimes e_{g(u)} \in \mathcal{N}_{\le O(T)}(a+b)$; uniqueness of deterministic intermediate basis states prevents any $\bmod\,p$ scalar cancellation \cite[\S8]{EGT}. As a preparatory baseline for fixed prime $p$---used solely in \S\ref{sec:primitives} to contrast naive $O_p(B\log B)$-selector evaluation against the short length-$w^2$ controller and paired-input trace distribution of \cite[Section~16]{EGT}---Bene\v{s}'s rearrangeable permutation network \cite{Ben64} gives:

\begin{lemma}[Preparatory Bene\v{s} universal evaluation morphism in $\mathcal{P}_F$]\label{lem:univ-ev}
Fix $F = \mathbb{F}_p$. For every $B \ge 1$ and $0 \le P \le B$, there exist $N_B = O_p(B\log(B+2))$ and a morphism $\mathrm{ev}_B : W_B \to A^{\otimes P}$ with $W_B = A^{\otimes N_B}$ and $\mathrm{size}(\mathrm{ev}_B) = O_p(B\log(B+2))$ such that every $f \in \mathcal{N}_{\le B}(P)$ arises as a basis specialization $f = \mathrm{ev}_B(e_d)$ for some $d \in \{0,1\}^{N_B}$.
\end{lemma}
\begin{proof}
By compact closure, view each active local generator of total arity $\le 3$ as a $3$-leg tensor in $A^{\otimes 3}$ by padding unused slots with $e_0 \in A$, and represent an inactive slot by $e_0^{\otimes 3}$. For fixed $F = \mathbb{F}_p$, the $p^8$ raw $3$-leg tensors plus the inactive symbol give $C_p = p^8 + 1$ templates; with $s_0 = \lceil\log_2 C_p\rceil$, a fixed multiplexer $\mathrm{Mux} \in \mathcal{N}_{\le O_p(1)}(s_0 + 3)$ specializes on basis states to every template, so $B$ parallel copies prepare any $\le B$ local generators using $B s_0$ selector legs and trivalent size $O_p(B)$, exposing $3B$ half-edges. If $3B - P$ is odd, adjoin one auxiliary leg fixed to $e_0$ so $3B + \varepsilon - P = 2M$ is even with $\varepsilon \in \{0, 1\}$, and pad $P + 2M$ with $K := 2^{\lceil\log_2(P+2M)\rceil} - (P + 2M)$ dummy $e_0$ legs to reach a power-of-$2$ count $2^k \le 6B + 2$. Any contraction pattern leaving $P$ open legs and pairing the $2M$ internal half-edges---pairing padded and inactive $e_0$ legs among themselves so $(\epsilon\circ\mu)(e_0\otimes e_0) = 1 \in F$---extends by routing the $K$ dummy $e_0$ legs to the last $K$ slots and closing them with $e_0^*$. By Bene\v{s}'s $2^k$-leg factorization \cite{Ben64}, every permutation in $S_{2^k}$ decomposes into $2k - 1 = O(\log(B+2))$ layers of $2^{k-1}$ parallel controlled swaps $e_0^*\otimes\Id_{A\otimes A} + e_1^*\otimes\sigma_{A,A}$; each controlled swap is a fixed $5$-leg tensor in $A^* \otimes A^{\otimes 4}$ of constant trivalent size $O_p(1)$, yielding $N_B = O_p(B\log(B+2))$ and $\mathrm{size}(\mathrm{ev}_B) = O_p(B\log(B+2))$.
\end{proof}

\subsection{Scale-shifting Viro--Maslov valuations and sharp multi-linear catalytic substitution}
Equipping open legs of morphisms in $\mathcal{P}_F$ with placements $x : \{1,\dots,P\} \to M$ in a spectral space $(M, d, H)$ does not enrich $\mathcal{P}_F$ over a single fixed monoidal base category, because partial trace $g \circ_z f$ alters the active site support $S \subset M$ and shifts the Maslov scale $\hbar_S = \delta(S)$. Rather, Definition~\ref{def:placement} and laws (P1)--(P3) equip placed hom-spaces of $\mathcal{P}_F$ with scale-shifting Viro--Maslov valuations $H(X; x) \in \mathbb{R}_{\hbar_S}$, with $\hbar_S = W(\conv(S))$ on a flat, obeying
\begin{align}
  H(X \otimes Y) &= H(X) + H(Y), \label{eq:p3-ten}\\
  H\bigl((\varphi_1 \otimes \cdots \otimes \varphi_r)(X)\bigr) &\le H(X) \qquad \text{for site-local linear maps }\varphi_s, \label{eq:p3-mon}\\
  H\!\left(\sum_{j=1}^m X_j\right) &\le \bigoplus_{j=1}^m{}_{\hbar_S}\, H(X_j) \le \max_{1\le j\le m} H(X_j) + \hbar_S \log_2 m. \label{eq:p3-sum}
\end{align}

\begin{definition}[Catalytic stabilization and $\gamma$-approximation in $\mathcal{P}_F$ {\cite[\S8]{EGT}}]\label{def:cat-approx}
Matching Definition~\ref{def:p2-cat}, place the $P$ data legs of $f$ at $0 \in \mathbb{R}^D$ and set $I_X := \bigotimes_{j=1}^D E_{-e_j, +e_j}(2)^{\otimes b_j}$ on the cross-polytope frame $U_D := \{\pm e_1,\dots,\pm e_D\}$ with $h_X := H(I_X) = 2\sum_{j=1}^D b_j$. We write $X \approx_{I_X, \gamma} f$ for $\gamma > 0$ if $X \in \mathcal{N}_{\le V}$ on $P \sqcup \partial I_X$ satisfies $H(X - f \otimes I_X) \le h_X - \gamma$ under every isometric placement of $U_D \cup \{0\}$ into any spectral $D$-flat over $F$.
\end{definition}

\begin{example}[Uncoupled catalyst morphism in $\mathcal{P}_F$]\label{ex:p3-trivial-cat}
For any $f \in \mathcal{N}_{\le V_0}(P)$ and catalyst bundle $I_X$ of $b = \sum_{j=1}^D b_j$ identity edges, the uncoupled tensor product $X = f \otimes I_X$ satisfies $H(X - f \otimes I_X) = -\infty \le h_X - \gamma$ for all $\gamma > 0$ at trivalent size $\le V_0 + O(b)$; nontrivial catalytic compression lowers $\mathrm{size}(X)$ strictly below $\mathrm{size}(f)$ while maintaining $\gamma > 0$.
\end{example}

For $m$-site substitutions inside an outer catalytic contraction, \cite[Lemma~8.2]{EGT} expands $2^m$ error subsets and loses $2Dm$ in Maslov gap. Combining multilinear telescoping with Theorem~\ref{thm:mean-width} on the cross-polytope $\conv(U_D)$ reduces the worst-case additive loss on any given spectral $D$-flat to $\kappa_D \log_2 m$---or $\kappa_D\log_2(m+1)$ when an ambient catalyst error is present---with the exact worst-case constant $\kappa_D = \sqrt{2\pi}\,\mathbb{E}\lVert G\rVert_\infty$:

\begin{proposition}[Sharp worst-case cross-polytope constant in multi-linear catalytic contraction; cf.\ {\cite[Lemma~8.2]{EGT}}]\label{lem:telescope}
Fix any field $k$, any given spectral $D$-flat $(\mathbb{R}^D, H)$ over $k$, and put
\[
  \kappa_D \;:=\; W\bigl(\conv(U_D)\bigr) \;=\; \sqrt{2\pi}\,\mathbb{E}_{G\sim\mathcal{N}(0,I_D)}\,\max_{1\le j\le D}\lvert G_j\rvert \;\le\; \min\bigl\{2D,\, 2\sqrt{\pi\ln(2D)}\bigr\},
\]
so $\kappa_1 = 2$ and $\kappa_2 = 2\sqrt{2} < 4$. Let $C(Y_1,\dots,Y_m)$ be any $m$-linear tensor network contraction over $k$---counting repeated factor occurrences as separate arguments---whose contracted and remaining open data legs lie at $0 \in \mathbb{R}^D$. Given $A_i := f_i \otimes I_i$ with $h_i := H(I_i)$ and approximations $X_i$ on pairwise disjoint catalyst bundles $I_i$ on $U_D$ satisfying $H(X_i - A_i) \le h_i - \gamma_i$ for $1 \le i \le m$, put $h := \sum_{i=1}^m h_i$.
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item \textbf{Exact outer network:} If all fixed auxiliary legs of $C$ lie at $0 \in \mathbb{R}^D$, keeping $\bigsqcup_{i=1}^m \partial I_i$ open on $U_D$ gives
\begin{equation}\label{eq:opt-sub}
  H\bigl(C(X_1,\dots,X_m) - C(A_1,\dots,A_m)\bigr) \;\le\; h + \kappa_D \log_2\!\Biggl(\sum_{i=1}^m 2^{-\gamma_i/\kappa_D}\Biggr) \;\le\; h - \min_{1\le i\le m}\gamma_i + \kappa_D\log_2 m.
\end{equation}
\item \textbf{Outer network carrying an existing catalyst:} More generally, if $C$ also outputs an existing disjoint catalyst bundle $I_0$ on $U_D$ of valuation $h_0 := H(I_0)$ approximating a target tensor $g$ at $0$ via $H(C(f_1,\dots,f_m) - g \otimes I_0) \le h_0 - \gamma_0$, then putting $I_{\mathrm{tot}} := I_0 \otimes \bigotimes_{i=1}^m I_i$ and $h_{\mathrm{tot}} := H(I_{\mathrm{tot}}) = h_0 + h$ while keeping $\partial I_{\mathrm{tot}}$ open on $U_D$ gives
\begin{equation}\label{eq:opt-sub-ambient}
  H\bigl(C(X_1,\dots,X_m) - g \otimes I_{\mathrm{tot}}\bigr) \;\le\; h_{\mathrm{tot}} + \kappa_D\log_2\!\Biggl(\sum_{i=0}^m 2^{-\gamma_i/\kappa_D}\Biggr) \;\le\; h_{\mathrm{tot}} - \min_{0\le i\le m}\gamma_i + \kappa_D\log_2(m+1).
\end{equation}
\item \textbf{Uniform worst-case sharpness:} For every $D \ge 1$ and $m \ge 2$, $\kappa_D$ is the smallest constant valid uniformly across all $m$-linear contractions and catalyst sizes on $(\mathbb{R}^D, H)$, asymptotically attained by $m$-fold tensor products of scalar approximations.
\end{enumerate}
\end{proposition}
\begin{proof}
Because $s_{\conv(U_D)}(G) = \max_{1\le j\le D}\lvert G_j\rvert = \lVert G\rVert_\infty$, Theorem~\ref{thm:mean-width} gives $\delta(U_D) = \delta(U_D \cup \{0\}) = \kappa_D$, with $\kappa_1 = 2$, $\kappa_2 = 2\sqrt{2}$, $\kappa_D \le 2D$, and $\exp(s\,\mathbb{E}\lVert G\rVert_\infty) \le \mathbb{E}\exp(s\lVert G\rVert_\infty) \le 2D e^{s^2/2}$ at $s = \sqrt{2\ln(2D)}$ yielding $\kappa_D \le 2\sqrt{\pi\ln(2D)}$. Transporting all $h_i$ unit-distance binary catalyst legs of $X_i$ to $0$ via \eqref{eq:transport} leaves a single-site tensor at $\{0\}$ of valuation $\le 0$, so $H(X_i) \le h_i$ and $H(A_i) = H(f_i) + h_i \le h_i$.

For~(1), $m$-linearity expands $C(X_1,\dots,X_m) - C(A_1,\dots,A_m) = \sum_{i=1}^m C(X_1,\dots,X_{i-1}, X_i - A_i, A_{i+1},\dots,A_m)$, where the $i$-th summand has valuation $\le \sum_{r\neq i} h_r + (h_i - \gamma_i) = h - \gamma_i$ by \eqref{eq:p3-ten}--\eqref{eq:p3-mon}; padding unused sites in $U_D \cup \{0\}$ and applying \eqref{eq:p3-sum} at scale $\kappa_D$ proves \eqref{eq:opt-sub}. For~(2), in each $i$-th hybrid term for $1 \le i \le m$, transporting the $h_0$ unit-distance binary legs of $\partial I_0$ inside $C$ from $U_D$ to $0$ via \eqref{eq:transport} costs at most $h_0$ and collapses the outer network to $\{0\}$, bounding that $i$-th term by $h_0 + h - \gamma_i = h_{\mathrm{tot}} - \gamma_i$; adjoining the $0$-th term $(C(f_1,\dots,f_m) - g \otimes I_0) \otimes \bigotimes_{i=1}^m I_i$ of valuation $\le (h_0 - \gamma_0) + h = h_{\mathrm{tot}} - \gamma_0$ and applying \eqref{eq:p3-sum} across all $m + 1$ summands on $U_D \cup \{0\}$ yields \eqref{eq:opt-sub-ambient}.

For~(3), fix $m \ge 2$, set $N := 2^b$, bundle $b$ binary catalyst edges per axis into $J := \bigotimes_{j=1}^D E_{-e_j,+e_j}(N)$, let $P$ be the rank-$1$ basis product with label $0$ at all $2D$ sites of $U_D$, and take scalar factors $f_i = 1$, $I_i = J$, and $X_i = J - P$, so $H(X_i - A_i) = H(-P) = 0 = h_i - \gamma$ with uniform gap $\gamma = 2D\log_2 N$ and $h = 2Dm\log_2 N$. Under the $m$-fold product $C(Y_1,\dots,Y_m) = Y_1 \otimes \dots \otimes Y_m$, expanding $J^{\otimes m} - (J - P)^{\otimes m}$ retains all $m$-tuples of axis labels in $\{0,\dots,N-1\}^m$ in which at least one slot equals $0$ across all $D$ axes simultaneously. Restricting locally at each of the $2D$ sites of $U_D$ to $m$-tuples containing \emph{exactly one} $0$ forces the slot index $r \in \{1,\dots,m\}$ of that $0$ to agree across all $2D$ sites of $U_D$, while the remaining $m - 1$ slots carry independent labels in $\{1,\dots,N-1\}$ along each axis; locally permuting those $m - 1$ slots restricts $A^{\otimes m} - X^{\otimes m}$ onto $\Delta_{U_D}(m) \otimes \bigotimes_{j=1}^D E_{-e_j,+e_j}((N-1)^{m-1})$. Setting $L_N := H(X^{\otimes m} - A^{\otimes m}) - (h - \gamma)$ gives
\[
  \kappa_D\log_2 m - 2D(m - 1)\log_2\frac{N}{N - 1} \;\le\; L_N \;\le\; \kappa_D\log_2 m,
\]
with $L_N = 2\log_2\frac{N^m - (N-1)^m}{N^{m-1}} \to 2\log_2 m$ explicitly when $D = 1$, sending $b \to \infty$ to match $\kappa_D\log_2 m$.
\end{proof}

Note both the scope of Proposition~\ref{lem:telescope}(3) and its effect on \cite{EGT}: sharpness holds worst-case across arbitrary contractions and catalyst sizes---exact finite-$N$ equality or sharpness restricted to genuinely size-reducing approximations is not claimed---and in \cite[Section~15]{EGT}, where $D$ is fixed and $m = V^{o(1)}$, replacing $2Dm$ by $\kappa_D\log_2(m+1)$ keeps the loss $V^{o(1)}$ and does not alter the asymptotic $V^{1-o(1)}$ gap exponent of \cite[Theorem~15.1]{EGT}, while directly simplifying finite-step gap accounting and avoiding $2^L$-subset expansions on grids below.

\section{Grid Lens Focusing and Rescaled Catalyst Reuse}\label{sec:bootstrap}

We next reproduce on any given spectral $D$-flat the two grid-splicing lemmas of \cite[\S15.1]{EGT}. On the cell grid $\{3,6,\dots,3g\}^D$, route a \textbf{total} of $E$ external rank-$2$ identity rails across all $D$ axes, each assigned an axis $j \in \{1,\dots,D\}$ and a collinear grid line of $g$ cells between foci $-R e_j$ and $+R e_j$ with $R \ge 8g$, so all inter-cell connections travel along the rails and the sole open outputs are the $2E$ focal legs on $R U_D = \{\pm R e_1,\dots,\pm R e_D\}$:

\begin{lemma}[Lens estimate {\cite[Lemma~15.2]{EGT}}]\label{lem:lens}
On $\{3,6,\dots,3g\}^D$ with $R \ge 8g$, suppose $E$ external focal pairs in total are routed between $-R e_j$ and $+R e_j$ along collinear grid lines with no other open outputs and rail-only inter-cell contractions, and each cell $x$ carries an exact factor $f_x \otimes I_X$ and a catalytic approximation $X_x \approx_{I_X, \gamma} f_x$ on $B$ catalyst pairs per axis at $\{x \pm e_j\}$ with data legs at $x$, attached to distinct rail passages through $x$. Summing both exact and approximate grid contractions over the same collection of at most $2^\ell$ routing and local-factor configurations yields focal tensors $Z, \widehat{Z}$ on the $E$ focal pairs satisfying
\begin{equation}\label{eq:lens}
  H(Z - \widehat{Z}) \;\le\; 2RE - \gamma + \frac{18(D-1)E g^2}{R} + R\kappa_D\bigl(\ell + D\log_2 g\bigr)
\end{equation}
on every spectral $D$-flat over $F$.
\end{lemma}
\begin{proof}
In each of the at most $2^\ell$ configurations, replace the $L := g^D$ cells one by one as in Proposition~\ref{lem:telescope}(1), writing that configuration's exact-minus-approximate difference as a telescoping sum of $L$ hybrid grid contractions. Each cell $x$ has catalyst budget $h_X = 2DB$, assigning $2$ units---the segment length between $x - e_j$ and $x + e_j$---to each of its $B$ catalyst passages per axis: in each hybrid term, the single active error cell $X_x - f_x \otimes I_X$ contributes at most $h_X - \gamma$, saving $\gamma$ against those $2$-unit allowances, whereas at every remaining exact, approximate, or non-catalyst cell passage, transporting both unit-offset passage endpoints $x \pm e_j$ to the cell center $x$ via \eqref{eq:transport} costs $1 + 1 = 2$ per passing rail and collapses the local cell tensor to $\{x\}$ of valuation $\le 0$. Along any axis-$j$ grid line of $g$ cells at longitudinal coordinates $3k$ for $1 \le k \le g$, the two outer longitudinal spans $2 - (-R) = R + 2$ and $R - (3g + 1)$, the $g$ cell allowances of $2$, and the $g - 1$ inter-cell links $[3k + 1, 3(k+1) - 1]$ of length $1$ sum identically to $(R + 2) + 2g + (g - 1) + (R - 3g - 1) = 2R$, while each rail's two outer links to $\pm R e_j$ have transverse squared offset $\lVert u_\perp\rVert^2 \le (D-1)(3g)^2 = 9(D-1)g^2$ and longitudinal span $a \ge R - 3g - 1 \ge R/2$, adding $\sqrt{a^2 + \lVert u_\perp\rVert^2} - a \le \lVert u_\perp\rVert^2/(2a) \le 9(D-1)g^2/R$ at each end and $18(D-1)g^2/R$ per rail. Across all $E$ rails, each of the $\le 2^\ell L = 2^\ell g^D$ hybrid terms has valuation at most $2RE - \gamma + 18(D-1)Eg^2/R$ on the focal support $R U_D$, whose Maslov scale is $R\kappa_D$ by Theorem~\ref{thm:mean-width}; applying \eqref{eq:p3-sum} yields \eqref{eq:lens}, matching the linear regime of \cite[Eq.~(15.1)]{EGT}.
\end{proof}

\begin{lemma}[Rescaled grid catalyst reuse {\cite[Lemma~15.3]{EGT}}]\label{lem:grid-reuse}
Fix $D \ge 1$. Let $s \in F$ be a scalar tensor---or a tensor with open data legs fixed to basis states at $0 \in \mathbb{R}^D$---admitting a catalytic approximation $X \approx_{I_X, \gamma} s$ with $\gamma = V^{1-o(1)} \le V$ on $B \le V^{1+o(1)}$ catalyst pairs per axis, and let $g = V^{o(1)}$ be a positive integer. Splicing $g^D$ copies of $X$ serially along the $g^{D-1}$ grid lines in each of the $D$ coordinate directions produces a morphism $X^{\mathrm{grid}}$ on $E_j = g^{D-1} B$ external catalyst pairs per axis---$E = D g^{D-1} B$ pairs in total, reducing open catalyst multiplicity per copy by $g^{-1}$ without increasing trivalent size per copy---such that $X^{\mathrm{grid}} \approx_{I_{\mathrm{grid}}, \gamma'} s^{\otimes g^D}$ with $\gamma' = V^{1-o(1)}$.
\end{lemma}
\begin{proof}
Across all $D$ axes there are $E = D g^{D-1} B \le V^{1+o(1)}$ external catalyst pairs in total, so $E g^2 / \gamma = D g^{D+1} B / \gamma \le V^{o(1)}$. Setting $R := \max\{8g, \lceil 72(D-1)E g^2 / \gamma\rceil\}$ gives $R = V^{o(1)}$, transverse excess $18(D-1)E g^2 / R \le \gamma / 4$, and sum loss $R\kappa_D D\log_2 g = V^{o(1)} = o(\gamma) \le \gamma / 4$ for all large $V$. Given any isometric placement $\iota : U_D \cup \{0\} \hookrightarrow \mathbb{R}^D$ into a spectral $D$-flat $(\mathbb{R}^D, \lVert\cdot\rVert_2, H)$, the vectors $v_j := \iota(e_j) - \iota(0)$ form an orthonormal basis of $\mathbb{R}^D$ with $\iota(-e_j) = \iota(0) - v_j$, extending $\iota$ uniquely to an affine isometry $\tilde{\iota}(z) := \iota(0) + \sum_{j=1}^D z_j v_j$. Pulling $(\mathbb{R}^D, R\lVert\cdot\rVert_2, R H)$ back along $u \mapsto \tilde{\iota}(u/R)$ defines a spectral $D$-flat sending $\pm R e_j$ to $\iota(\pm e_j)$. Applying Lemma~\ref{lem:lens} with $\ell = 0$ gives $R H(X^{\mathrm{grid}} - s^{\otimes g^D}\otimes I_{\mathrm{grid}}) \le 2RE - \gamma + \gamma/4 + \gamma/4 = 2RE - \gamma/2$; dividing by $R = V^{o(1)}$ yields $\gamma' \ge \gamma/(2R) = V^{1-o(1)}$.
\end{proof}

\section{Imported Compression and Trace-Distribution Milestones from \texorpdfstring{\cite{EGT}}{[EGT]}}\label{sec:primitives}

To state the remaining milestones of \cite[Sections~8--16, pp.~30--84]{EGT} with consistent cost accounting, recall the \emph{tagged-permutation indicator tensor} \cite[Definition~8.1]{EGT}: for integers $h, w \ge 1$ and $N := 2^h$, let
\[
  \mathrm{Tag}(h, w) \;\in\; \mathcal{P}_F\!\left((A^{\otimes w})^{\otimes N} \otimes (A^{\otimes h} \otimes A^{\otimes w})^{\otimes N},\; F\right)
\]
be the indicator tensor on $N(2w + h)$ binary open legs---$N$ source payload blocks $p_0,\dots,p_{N-1} \in \{0,1\}^w$ and $N$ target address-payload records $(a_0, q_0),\dots,(a_{N-1}, q_{N-1}) \in \{0,1\}^h \times \{0,1\}^w$, carrying $N h$ binary address legs in total as required by $\log_2(N!) = \Theta(N h)$---whose entry equals $1 \in F$ if and only if $(a_0,\dots,a_{N-1})$ is a permutation of $\{0,\dots,N-1\}$ and $q_i = p_{a_i}$ for every $0 \le i < N$, and $0$ otherwise. Because $\mathrm{Tag}(h, h)$ has arity $3 N h = 3\cdot 2^h h > 3$, it lies outside the trivalent generator set of Definition~\ref{def:prop}, where its exact trivalent size is $\mathrm{size}(\mathrm{Tag}(h, h)) = O(2^h h^2)$ \cite[\S10.1]{EGT}. Following \cite[Proposition~14.1]{EGT}, for presentations supplemented by $\mathrm{Tag}(h, h)$ generator calls we therefore write $\mathrm{size}_{\mathrm{Tag}}(\cdot)$ for the minimal total count of arity-$\le 3$ generators, $\mathrm{Tag}(h, h)$ calls, and all incident identity edges---so each $\mathrm{Tag}(h, h)$ call contributes $1 + 3\cdot 2^h h = \Theta(2^h h)$ to $\mathrm{size}_{\mathrm{Tag}}$, and replacing every $\mathrm{Tag}(h, h)$ call by a trivalent approximation $X_{\mathrm{Tag}}$ of trivalent size $\mathrm{size}(X_{\mathrm{Tag}}) = O(2^h h^{1+r})$ multiplies those call contributions by $O(h^r)$:

\begin{importedthm}[Exact descent under $\mathrm{size}_{\mathrm{Tag}}$ and trivalent catalytic approximation; imported from {\cite[Theorems~10.1, 12.1, 13.1, and Proposition~14.1]{EGT}}]\label{thm:imp-primitives}
Suppose a finite prime field $F = \mathbb{F}_p$ admits a largest spectral flat dimension $D \ge 1$, so spectral $D$-flats over $F$ exist and uniform $Q_{D+1}$-exclusion holds by Proposition~\ref{prop:cube-excl}(2). Then there exists a constant $a \in (0, 1)$ such that:
\begin{enumerate}[leftmargin=*,itemsep=.25ex]
\item \textbf{Exact descent with $\mathrm{Tag}(h,h)$ calls {\cite[Proposition~14.1]{EGT}}.} For every $J \ge 2$, all sufficiently large $h$ with $N = 2^h$, every $N \le m \le N^J$, and every normalized presentation $G \in \mathcal{N}_{\le m}(e)$ with $e$ open legs---meaning self-loops are removed and each open leg terminates at a leaf equality node adjacent to an internal vertex \cite[\S14]{EGT}---there exist $d = 2^{O((\log h)^2)}$ and an exact $\mathrm{Tag}(h,h)$-supplemented presentation $\widetilde{G}$ of $G^{\otimes d}$ satisfying $\mathrm{size}_{\mathrm{Tag}}(\widetilde{G}) = O(d(m/h^a + e\,\mathrm{polylog}\,h))$.
\item \textbf{Trivalent catalytic approximation of $\mathrm{Tag}(h, h)$ {\cite[Theorem~10.1]{EGT}}.} With $r = a/4$, the tensor $\mathrm{Tag}(h, h)$ admits a pure trivalent catalytic approximation $X_{\mathrm{Tag}} \approx_{I_C, \gamma_0} \mathrm{Tag}(h, h)$ in $\mathcal{P}_F$ of trivalent generator size $\mathrm{size}(X_{\mathrm{Tag}}) = O(2^h h^{1+r})$---saving $h^{1-r}$ over the $O(2^h h^2)$ exact trivalent upper bound and incurring at most an $O(h^r) = O(h^{a/4})$ expansion relative to its $\Theta(2^h h)$ leg charge in $\mathrm{size}_{\mathrm{Tag}}$---with Maslov gap $\gamma_0 \ge 2^{h - C\sqrt{h}}$ for a fixed constant $C > 0$.
\end{enumerate}
\end{importedthm}

Both parts of Imported Theorem~\ref{thm:imp-primitives} rely on $\CAT$ metric geometry \cite{BH} under $Q_{D+1}$-exclusion. For part~(1), $Q_{D+1}$-exclusion on $\mathrm{Gr}_{\mathbb{F}_2}(m_0, 2m_0)$ for $m_0 > D+1$ induces a uniform quadrilateral deficit amplified via Mendel--Naor barycentric graph products \cite{MN14} into bounded-degree port graphs \cite[Section~11]{EGT}; on six sites $\{A,B,C,D,M,N\}$, \cite[Lemma~12.2]{EGT} proves $\frac{1}{3}d_{AB}^2 + d_{CD}^2 \le \frac{31}{16}\sum_{e \in G_1 \cup G_2} q_e d_e^2$ for explicit positive rational supply masses $q_e > 0$ totaling $\sum_{e\in G_i} q_e = 4/3$ on each of two $4$-edge supply layouts $G_1, G_2$, which Theorem~\ref{thm:vergleich} dualizes into width-shrinking tensor sum identities \cite[Theorems~12.1, 13.1]{EGT}. For part~(2), along $D$ orthogonal long catalyst segments of length $2M$, the $\CAT$ parallel-set splitting theorem \cite[Theorem~II.2.14]{BH} splits \emph{the parallel set containing those $D$ axis lines and centers inside the ultralimit} as $\mathbb{R}^D \times Y$, and $Q_{D+1}$-exclusion forces its cross-section $Y$ to be a single point \cite[\S9.3]{EGT}; finite-segment distance-tail bounds then control local distance probes, while record pruning, bipartite expander slack compaction, and error amplification yield $X_{\mathrm{Tag}}$ \cite[Section~10]{EGT}.

Iterating Imported Theorem~\ref{thm:imp-primitives} across $L = \lceil 2A/a\rceil$ rounds---converting $\mathrm{Tag}(h, h)$ calls of cost $\Theta(2^h h)$ into trivalent surrogates of size $O(2^h h^{1+a/4})$ for net per-round factor $h^{-3a/4}$ while applying catalytic substitution and Lemmas~\ref{lem:lens}--\ref{lem:grid-reuse} to keep open catalyst legs below $2V/w^{A'}$ per copy---yields amortized multi-copy compression \cite[Theorem~15.1]{EGT}. Crucially, part~(1) below guarantees a uniform Maslov gap $\gamma_* = V^{1-o(1)}$ when the $qP$ open data legs of the $q$ copies are fixed to any basis tuple $u \in \{0,1\}^{qP}$. Leaving those $qP$ binary data legs \emph{open} to splice cells onto a grid requires summing all $2^{qP}$ basis-conditioned tensors on $U_D \cup \{0\}$, which by \eqref{eq:p3-sum} yields open-leg gap $\gamma_{\mathrm{open}} \ge \gamma_* - \kappa_D qP$---or $\gamma_* - 2DqP$ in \cite[p.~78]{EGT}. Because $P \le V / w^{A'}$ and $\gamma_* = V^{1-o(1)}$ alone do not force $qP = o(\gamma_*)$, \cite[Section~16, p.~78]{EGT} chooses the per-copy open-leg budget $P$ small enough that $QP = o(\gamma_*)$ across all $q \le Q$. This open-leg penalty quantitatively explains why Lemma~\ref{lem:univ-ev}'s evaluator $\mathrm{ev}_B$, whose $N_B = \Theta_p(B\log B)$ open selector legs would incur an $\Omega(B\log B) \gg B$ sum loss, cannot close the diagonal argument directly; instead, \cite[Section~16]{EGT} combines a universal weighted evaluation cell driven by a short length-$w^2$ controller string $a \in \{0,1\}^{w^2}$ with \emph{paired-input trace distribution} \cite[Lemma~16.1]{EGT} and the self-reading controller $a^*$:

\begin{importedthm}[Amortized multi-copy compression and paired-input diagonal grid realization; imported from {\cite[Theorem~15.1, Lemma~16.1, and Section~16, pp.~74--84]{EGT}}]\label{thm:cat-comp}
Suppose a finite prime field $F = \mathbb{F}_p$ admits a largest spectral flat dimension $D \ge 1$, so spectral $D$-flats over $F$ exist and uniform $Q_{D+1}$-exclusion holds by Proposition~\ref{prop:cube-excl}(2). Then:
\begin{enumerate}[leftmargin=*,itemsep=.2ex]
\item \textbf{Fixed-input amortized multi-copy compression {\cite[Theorem~15.1]{EGT}}.} For every sufficiently large fixed integer $A > 0$, there exists an integer $A' > A$ such that for $V = 2^w$ with $w \gg 1$, every $G \in \mathcal{N}_{\le V}(P)$ with $P \le V / w^{A'}$ admits a single copy count $q \le Q = V^{o(1)}$ and a single trivalent network $X \in \mathcal{N}_{\le qV / w^A}$ fixed beforehand that catalytically approximates $G^{\otimes q}$ with Maslov gap $\gamma_* = V^{1-o(1)}$ uniformly across every basis-state assignment to the $qP$ open data legs of the $q$ copies; whenever $P$ is chosen with $QP = o(\gamma_*)$, summing the $2^{qP}$ basis-conditioned tensors yields an open-leg catalytic approximation of gap $\gamma_{\mathrm{open}} \ge \gamma_* - \kappa_D qP = (1 - o(1))\gamma_*$ \cite[p.~78]{EGT}.
\item \textbf{Paired-input trace distribution and self-referential closure {\cite[Lemma~16.1 and Section~16]{EGT}}.} Applying~(1) with $QP = o(\gamma_*)$ to universal weighted evaluation cells on a $g^D$-grid with $E$ focal pairs at $\pm R e_j$ for $R \ge 8g$, distributing the paired-input evaluation sum of $\widehat{Z}(a)$ across the exact cells via \cite[Lemma~16.1]{EGT}, and specializing to the self-reading length-$w^2$ binary controller $a^*$ together with an untouched identity branch produces the focal tensor pair $(Z, \widehat{Z})$ of Imported Theorem~\ref{thm:imported-grid}, and hence Imported Theorem~\ref{thm:flat-exist} \cite[Theorem~1.2]{EGT}.
\end{enumerate}
\end{importedthm}

Whether the trace-distribution and self-reading controller steps of Imported Theorem~\ref{thm:cat-comp}(2) can be simplified or bypassed altogether by an explicit higher-dimensional flat construction resolving Open Problem~\ref{prob:direct} remains an open problem.

\end{document}